\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Open Problem}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\FF}{\mathcal{F}}

\newcommand{\RR}{\mathcal{R}}
\newcommand{\SSch}{\mathcal{S}}
\newcommand{\PP}{\widetilde{P}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Si}{\operatorname{Si}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\Var}{\operatorname{Var}}

\title[Scaling-Site Exterior Calculus for Weil's Form]{The Scaling-Site Exterior Calculus for Weil's Quadratic Form:\\
Maurer--Cartan Prime Emergence, Carleman--Hankel Scattering,\\
Chiral Archimedean--Nehari Factorization, and the Zone-II Obstruction}

\author{Kyle Cain}
\hypersetup{
  pdftitle={The Scaling-Site Exterior Calculus for Weil's Quadratic Form},
  pdfauthor={Kyle Cain}
}
\date{}

\begin{document}

\begin{abstract}
We formulate the analytic and spectral structure behind unconditional finite-horizon positivity of Weil's explicit-formula quadratic form $H_L^{\mathrm{sz}}$ on $\HH_L = L^2([0,L], \mathrm{d}u)$ ($L = \log\kappa$) in terms of five operator-theoretic objects and two chiral Scale$\times$Frequency resolutions, proving exact identities, finite-horizon positivity criteria, and structural obstructions without assuming the Riemann Hypothesis (RH) or using zeta-zero tables.

First, from the unweighted multiplicative-monoid pushforward $Z_L$ and log-dilation coordinate $S$, the von Mangoldt prime operator arises intrinsically as the negative real part of the Maurer--Cartan $1$-form $\omega_Z = Z_L^{-1}[S, Z_L]$, while lifting to Connes's balanced half-line space produces the exterior scattering map $\RR_{\mathrm{ext}}$, the interior--exterior Weil scattering identity with a completely-monotone Carleman--Hankel cross-operator of universal norm in $[\frac{\pi}{2}, 1.70187276]$, and a Riemann--Siegel $X^2$-cancellation law. Second, on the primal side, Krein--Bochner duality reframes positivity as finding a nonnegative measure in the exterior-extension coset $\CC_{\mathrm{ext}}(L)$; pre-inflated Fej\'er--Burg lifts paired with Paley--Wiener trace-defect decoupling provide high-precision numerical evidence of positivity on $L^2([1, 17/2])$ strictly below negative rogue slivers (and multi-prime Burg--Prolate--Bessel provides numerical evidence on $L^2([1, 14])$), while prime-phase gauge invariance, Weyl's essential-spectrum theorem, and a variance/moment-order analysis establish sharp ceilings ($2\sqrt\kappa$ separable, $\sqrt\kappa$ constant-shift non-separable) and motivate a heuristic four-zone picture highlighting Zone~II ($L^{3/2}/(\log L)^{1/2} \ll \log t \ll 2L^2$). Finally, co-moving Hardy--Riemann--Siegel conjugation $\mathcal U_{1/2} = e^{+i\vartheta(D)}$ proves exact mirror cancellation of the outer-minus-inner torque and isolates the dual sign into the Chiral Dipole Exterior Flux $\DD_{\mathrm{ext}}$, while causal Herglotz division yields a compact quasinilpotent factorization ($\sigma_{\mathrm{ess}} = \{0\}$). An exact causal contour identity then reveals a linear-in-$L$ Phase-Leak blowup for one-sided division, repaired by symmetric archimedean square-root conjugation $A_{L,c_0}^{-1/2} H_L^{\mathrm{sz}} A_{L,c_0}^{-1/2} = I - \widetilde Q_{L,c_0}$, for which we prove an unconditional spectral dichotomy ($\mathrm{RH} \iff \lim_{L\to\infty}\lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) = 1$) together with RH-conditional exponential zero-desert upper bounds ruling out uniform and polynomial (though not exponentially decaying) global norm-cushion margins on $\HH_L$.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

By Weil's explicit-formula criterion~\cite{Weil1952,Bombieri2000} and Connes's spectral formulation on the scaling site~\cite{Connes1999,ConnesConsani2021,CCM2025}, the Riemann Hypothesis (RH) holds if and only if for every $\kappa > 1$ (with $L := \log\kappa > 0$) the pure-zero continuum Weil operator
\begin{equation}\label{eq:H-def}
  H_L^{\mathrm{sz}} \;:=\; \bigl(W_\infty^{\mathrm{exact}} - \PP_L + K_{\mathrm{pole}}\bigr)\big|_{\HH_L}
\end{equation}
is strictly positive definite on $\HH_L := L^2([-L/2, L/2], \mathrm{d}s) \cong L^2([0, L], \mathrm{d}u) \cong L^2([1, \kappa], \mathrm{d}x/x)$. Because $\Psi_\infty(t) = \log(t/(2\pi)) + O(t^{-2})$ grows logarithmically as $|t| \to \infty$, a general function $f \in \HH_L$ need not have finite logarithmically weighted Fourier energy; we therefore define the exact quadratic-form domain
\[
  \mathcal{Q}(W_\infty^{\mathrm{exact}}) \;:=\; \left\{ f \in \HH_L \;:\; \int_{-\infty}^\infty \log(2 + |t|)\,|\widehat f(t)|^2\dd t \;<\; \infty \right\},
\]
where $\widehat f(t) := \int_{-L/2}^{L/2} f(s) e^{-its}\dd s$. Note that $C_c^\infty((-L/2, L/2)) \subset H^\varepsilon_0([-L/2, L/2]) \subset \mathcal{Q}(W_\infty^{\mathrm{exact}}) \subsetneq \HH_L$ densely for every $\varepsilon > 0$. On $\mathcal{Q}(W_\infty^{\mathrm{exact}})$, $W_\infty^{\mathrm{exact}}$ is the unique lower-semibounded self-adjoint operator (with compact resolvent) associated to the closed quadratic form~\eqref{eq:Winf}, while $\PP_L$ and $K_{\mathrm{pole}}$ are bounded on all of $\HH_L$, so $\mathcal{Q}(H_L^{\mathrm{sz}}) = \mathcal{Q}(W_\infty^{\mathrm{exact}})$:
\begin{align}
  \langle f, W_\infty^{\mathrm{exact}} f\rangle &= \frac{1}{2\pi}\int_{-\infty}^\infty \Psi_\infty(t)\,|\widehat f(t)|^2\dd t,
  \qquad \Psi_\infty(t) := \re\psi\!\left(\frac{1}{4}+\frac{it}{2}\right) - \log\pi, \label{eq:Winf}\\
  \langle f, \PP_L f\rangle &= \sum_{2 \le d < \kappa} \frac{\Lambda(d)}{\sqrt d}\int_{-L/2}^{L/2} \overline{f(s)}\bigl(f(s+\log d)+f(s-\log d)\bigr)\dd s, \label{eq:Ptilde}\\
  \langle f, K_{\mathrm{pole}} f\rangle &= \int_{-L/2}^{L/2}\int_{-L/2}^{L/2} \overline{f(s)}\, 2\cosh\!\left(\frac{s-s'}{2}\right) f(s')\dd s'\dd s, \label{eq:Kpole}
\end{align}
with $f$ extended by zero outside $[-L/2, L/2]$ in~\eqref{eq:Ptilde}. Because $K_{\mathrm{pole}}$ and $W_\infty^{\mathrm{exact}} - \PP_L$ are parity-preserving, $H_L^{\mathrm{sz}}$ splits orthogonally into even ($+$) and odd ($-$) blocks $H_{\pm, L}^{\mathrm{sz}}$ on $\HH_L^\pm := L^2_\pm([-L/2, L/2])$.

At first sight,~\eqref{eq:H-def} looks analytically hostile:
\begin{itemize}
  \item the prime sum $\PP_L$ enters with von Mangoldt weights $\Lambda(d)$ that appear arithmetically pasted in;
  \item the raw Fourier symbol $S_0(t) := \Psi_\infty(t) - P_\kappa(t)$ (where $P_\kappa(t) := \sum_{2 \le d < \kappa} \frac{2\Lambda(d)}{\sqrt d}\cos(t\log d)$) is \emph{not} pointwise nonnegative, dropping negative on both the infrared core and high-frequency alignment slivers where many primes align in phase;
  \item the pole kernel $2\cosh(\frac{s-s'}{2})$ is rank-$2$ indefinite ($+2\cosh\frac{s}{2}\cosh\frac{s'}{2}$ on $\HH_L^+$ and $-2\sinh\frac{s}{2}\sinh\frac{s'}{2}$ on $\HH_L^-$) and non-integrable on $\R$.
\end{itemize}

In the companion preprint~\cite{Paper2}, Brownian--Hardy regularization $H^{\mathrm{full}} = H_\infty^{\mathrm{reg}} - \PP^{\mathrm{PNT-rem}}$, rigorous closed-orbit continuum positivity brackets on $[1, 5]$, and Toeplitz--Krein extension obstructions were established. Building on that foundation without duplicating its proofs, the purpose of the present paper is to \textbf{identify the five underlying mathematical objects} that drive higher-horizon positivity and chiral factorization, prove the exact identities and inequalities governing each object, and isolate the precise mathematical obstruction (the Zone-II Zero-Desert Wall) that remains open for $L \to \infty$.

\medskip
\noindent\textbf{Overview of the five core objects and their chiral resolutions.}
\begin{enumerate}
  \item \emph{Object~I (Section~\ref{sec:maurer-cartan}):} The monoid representation $Z_L$ and its Maurer--Cartan connection $\omega_Z = Z_L^{-1}[S, Z_L]$ show that $\PP_L$ is not an externally weighted operator; it is the exact gauge connection of the unweighted multiplicative monoid $\N^\times$ against the additive scaling coordinate $S$.
  \item \emph{Object~II (Section~\ref{sec:scattering}):} Lifting $Z_L$ to the half-line balanced space $V_{\mathrm{bal}}(L)$ produces the global pushforward $E$ and exterior scattering map $\RR_{\mathrm{ext}}$. Here additive Poisson summation ($+$) meets the multiplicative monoid ($\times$): $W_\infty^{\mathrm{exact}}$ becomes a pure dilation-position commutator, and high-frequency interior packets $e^{it_* u}\phi(u)$ are forced by stationary phase to scatter into conjugate exterior waves $k^{-1/2+it_*}$ pushed out to $u \approx \log(t_*/2\pi)$.
  \item \emph{Object~III (Section~\ref{sec:coset}):} Recognizing that $H_L^{\mathrm{sz}}$ depends only on the restriction of its distribution kernel to $(-L, L)$ reframes Weil positivity as a Krein--Carath\'eodory positive-extension problem in the affine exterior-extension coset $\CC_{\mathrm{ext}}(L)$. Brownian--Hardy pole absorption and pre-inflated Fej\'er--Burg completion construct explicit entire pole-free representatives $S_{\mathrm{FB}}\in\CC_{\mathrm{ext}}(L)$ ($B_P\equiv 0$), while revealing both the Higher Prime-Power Endpoint Gibbs obstruction and the $2\sqrt\kappa$ ceiling of all prime-separable extensions.
  \item \emph{Object~IV (Section~\ref{sec:sliver}):} Passing from pointwise lower bounds on $S \in \CC_{\mathrm{ext}}(L)$ to the trace-class Paley--Wiener defect operator $R_w = P_L^\pm M_{(\eta-S)_+} P_L^\pm$ explains why narrow, separated, pointwise-negative rogue slivers cannot break continuum positivity: single slivers obey an $L$-independent curvature--trace law $O((\Delta H)^{3/2}/\sqrt H)$, separated clusters decouple via a Collatz--Wielandt Cotlar--Stein matrix, and a one-line PSD block-splitting inequality decouples the rogue tail from the low-frequency ground state.
  \item \emph{Object~V (Section~\ref{sec:zones}):} The prime-phase gauge group $\T^{\mathcal P_\kappa}$ proves that no purely multiplicative diagonal-moment or ergodic prime-torus bound can prove RH, while the prime-torus variance $V_\kappa = L^2 + O(L)$ and factor-of-$L$ Montgomery--Vaughan moment-order gap motivate a heuristic four-zone frequency classification highlighting \textbf{Zone~II}: $L^{3/2}/(\log L)^{1/2} \ll \log t \ll 2L^2$.
  \item \emph{Structural Analysis, Chiral Resolution, and the Zero-Desert Wall (Sections~\ref{sec:resolution}--\ref{sec:open}):} Combining Objects~I--III proves the Exact Interior--Exterior Weil Scattering Identity with universal Carleman--Hankel cross-norm $\in [\frac{\pi}{2}, 1.70187276]$ and $O(1/t_*)$ boundary cancellation, the Riemann--Siegel self-dual split and exact $X^2$-cancellation law in $\EE_{\mathrm{ext}}(g_{t_*})$, and the sharp $2\times$ non-separable prime-extension ceiling $M_{\mathrm{joint}}(\kappa) = (1+o(1))\sqrt\kappa$ together with the Weyl essential-spectrum / Kronecker obstruction forbidding any compact-perturbation constant extension from entering Zones~II--III. Section~\ref{sec:chiral-resolution} then resolves both routes structurally via chiral Scale$\times$Frequency coupling: the co-moving unitary $\mathcal U_{1/2} = e^{+i\vartheta(D)}$ proves exact mirror cancellation of the outer-minus-inner Riemann--Siegel torque and isolates the Zone-II sign into the opposite-parity Chiral Dipole Exterior Flux $\DD_{\mathrm{ext}}(g;\bar y)$, while causal Herglotz division by $\Phi_{\infty,c_0}(t) = \psi(\frac54+\frac{it}{2})-\log\pi+c_0$ yields a compact quasinilpotent Maurer--Cartan Volterra factorization $H_L^{\mathrm{sz}}\equiv\re(\Phi_{\infty,c_0}^{\mathrm{Vol}}(I-V_0)-c_0 I)$ ($\sigma_{\mathrm{ess}}(V_0)=\sigma_{\mathrm{ess}}(Q_0)=\{0\}$) overcoming the $\sqrt\kappa$ Weyl wall. Finally, Theorem~\ref{thm:phase-leak-zero-desert} exposes the one-sided Phase-Leak Blowup of $Q_0$ ($\lambda_{\max}^{\mathrm{cont}}(Q_0) \ge c(c_0)L \to +\infty$ under RH), repairs it identically via the compact symmetric square-root conjugation $A_{L,c_0}^{-1/2} H_L^{\mathrm{sz}} A_{L,c_0}^{-1/2} = I - \widetilde Q_{L,c_0}$, and proves an unconditional spectral dichotomy ($\mathrm{RH} \iff \lim_{L\to\infty}\lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) = 1$) alongside RH-conditional exponential zero-desert upper bounds ruling out uniform and polynomial (though not exponentially decaying) global norm-cushion margins on $\HH_L$, formulating the remaining open routes in Open Problem~\ref{prob:zone2}.
\end{enumerate}

\medskip
\noindent\textbf{Related work and comparison.}
Several recent works establish computer-assisted finite-window Weil positivity certificates and spectral eigenvalue analyses closely related to Sections~\ref{sec:sliver} and~\ref{sec:chiral-resolution}. D.~Kastoris~\cite{Kastoris2026} establishes computer-assisted semilocal Weil positivity certificates at $c = 14, 17, 19$ (overlapping and superseding the unvalidated numerical $[1, 14]$ evaluation reported in Remark~\ref{rem:cert-table}). X.~Zhu~\cite{Zhu2026} proves a finite reduction, certified two-sided bounds for compact-window Weil positivity, and a Landau--Widom decay law, which complements our Paley--Wiener trace-defect decoupling (Theorem~\ref{thm:sliver-tolerant}) and exponential zero-desert pinning (Theorem~\ref{thm:phase-leak-zero-desert}(3)). A.~Connes and D.~Kastoris~\cite{ConnesKastoris2026} analyze the eigenvalues of the Weil quadratic form directly; our symmetric square-root operator $\widetilde Q_{L,c_0}$ (Theorem~\ref{thm:phase-leak-zero-desert}(2)--(3)) provides a complementary compact-operator reformulation whose upper spectrum is pinned exponentially to $1^-$ inside empty inter-zero gaps under RH. The main focus of the present paper is the operator-theoretic exterior calculus (Maurer--Cartan prime emergence, Carleman--Hankel scattering, co-moving $\mathcal U_{1/2}$ mirror cancellation, causal Herglotz Volterra factorization, and the Phase-Leak / Zero-Desert obstructions) rather than pushing certified finite-window records.

\section{Object I: The Scaling-Site Monoid Representation and Maurer--Cartan Connection}\label{sec:maurer-cartan}

We first eliminate the appearance of externally pasted von Mangoldt weights $\Lambda(d)$ from the prime operator $\PP_L$, working on the shifted interval $[0, L]$ via $u = s + L/2$ (note that $\HH_L = L^2([0, L], \mathrm{d}u)$ and shifting $S \mapsto S + c I$ leaves all commutators invariant).

\begin{definition}[Scaling-site monoid pushforward and dilation coordinate]\label{def:ZL}
On $\HH_L = L^2([0, L], \mathrm{d}u)$, define:
\begin{enumerate}
  \item the bounded \emph{log-dilation position operator} $(S f)(u) := u f(u)$ (infinitesimal generator of Fourier translation $(e^{itS} f)(u) = e^{itu} f(u)$);
  \item for each $n \in \N_{\ge 1}$, the partial shift $(T_{\log n} f)(u) := f(u - \log n)\one_{[\log n, L]}(u)$ and its adjoint $(T_{\log n}^* h)(u) = h(u + \log n)\one_{[0, L-\log n]}(u)$;
  \item the \emph{unweighted multiplicative-monoid pushforward} at critical weight $1/2$:
  \begin{equation}\label{eq:ZL}
    (Z_L h)(u) \;:=\; \sum_{1 \le n \le e^{L-u}} n^{-1/2} h(u + \log n) \;=\; \sum_{1 \le n \le e^L} n^{-1/2} (T_{\log n}^* h)(u).
  \end{equation}
\end{enumerate}
\end{definition}

Neither $\Lambda(n)$ nor $\mu(n)$ nor any derivative with respect to a complex parameter $s$ appears in Definition~\ref{def:ZL}; $Z_L$ is purely the $\ell^2$-critical representation of the multiplicative monoid $\N^\times$ restricted to the scaling window $[0, L]$.

\begin{lemma}[Unipotent invertibility and M\"obius inversion]\label{lem:Z-inv}
For every $L > 0$, $Z_L = I + N_L$ where $N_L = \sum_{2 \le n \le e^L} n^{-1/2} T_{\log n}^*$ is nilpotent of index at most $\lfloor L/\log 2\rfloor + 1$. Consequently $Z_L$ is invertible in $\mathcal B(\HH_L)$, with exact inverse
\begin{equation}\label{eq:Z-inv}
  Z_L^{-1} \;=\; \sum_{1 \le n \le e^L} \mu(n) n^{-1/2} T_{\log n}^*,
\end{equation}
where $\mu$ is the classical M\"obius function (emerging algebraically as the inverse of the monoid indicator $\mathbf{1}_{\N^\times}$ in the Dirichlet convolution algebra).
\end{lemma}

\begin{proof}
Each $T_{\log n}^*$ ($n \ge 2$) shifts support strictly leftward by $\log n \ge \log 2$, so $T_{\log n_1}^* \cdots T_{\log n_r}^* = T_{\log(n_1\cdots n_r)}^* = 0$ whenever $n_1\cdots n_r > e^L$, and in particular $N_L^{\lfloor L/\log 2\rfloor + 1} = 0$. Since $T_{\log a}^* T_{\log b}^* = T_{\log(ab)}^*$ for all $a,b \ge 1$ (with $T_{\log m}^* = 0$ for $m > e^L$), multiplying~\eqref{eq:ZL} by~\eqref{eq:Z-inv} yields
\[
  Z_L^{-1} Z_L = \sum_{1 \le m \le e^L} m^{-1/2}\Bigl(\sum_{ab = m}\mu(a)\Bigr) T_{\log m}^* = I,
\]
and identically $Z_L Z_L^{-1} = I$.
\end{proof}

\begin{theorem}[Maurer--Cartan emergence of the von Mangoldt operator]\label{thm:maurer-cartan}
Let $\delta_S(A) := [S, A] = SA - AS$ be the inner derivation generated by the log-dilation coordinate $S$ on $\mathcal B(\HH_L)$, and define the \emph{logarithmic Maurer--Cartan $1$-form} of the monoid pushforward $Z_L$ by
\begin{equation}\label{eq:omegaZ}
  \omega_Z \;:=\; Z_L^{-1}[S, Z_L] \;\in\; \mathcal B(\HH_L).
\end{equation}
Then unconditionally for every $L > 0$:
\begin{enumerate}
  \item $\omega_Z$ equals the exact one-sided von Mangoldt shift operator:
  \begin{equation}\label{eq:omegaZ-Lambda}
    (\omega_Z h)(u) \;=\; -\sum_{2 \le d \le e^{L-u}} \frac{\Lambda(d)}{\sqrt d}\, h(u + \log d),
  \end{equation}
  and hence the prime-power operator $\PP_L$ of~\eqref{eq:Ptilde} is the exact negative real part of $\omega_Z$:
  \begin{equation}\label{eq:P-MC}
    \PP_L \;=\; -\bigl(\omega_Z + \omega_Z^*\bigr) \;=\; -\Bigl(Z_L^{-1}[S, Z_L] + [Z_L^*, S](Z_L^*)^{-1}\Bigr).
  \end{equation}
  \item Conjugating the full Weil operator $H_L^{\mathrm{sz}}$ by $Z_L$ eliminates $\PP_L$ identically in favor of the dilation anticommutator:
  \begin{equation}\label{eq:gauge-Weil}
    Z_L H_L^{\mathrm{sz}} Z_L^* \;=\; Z_L\bigl(W_\infty^{\mathrm{exact}} + K_{\mathrm{pole}} - 2S\bigr) Z_L^* \;+\; \{S,\, Z_L Z_L^*\},
  \end{equation}
  where $\{A, B\} := AB + BA$. Moreover, both~\eqref{eq:P-MC} and~\eqref{eq:gauge-Weil} are invariant under shifting $S \mapsto S + c I$ ($c \in \R$).
\end{enumerate}
\end{theorem}

\begin{proof}
For every $n \ge 1$ and $h \in \HH_L$,
\[
  \bigl([S, T_{\log n}^*] h\bigr)(u) = u h(u + \log n)\one_{[0, L-\log n]}(u) - (u+\log n) h(u+\log n)\one_{[0, L-\log n]}(u) = -(\log n)(T_{\log n}^* h)(u).
\]
Hence $[S, Z_L] = -\sum_{1 \le n \le e^L} (\log n) n^{-1/2} T_{\log n}^*$. Left-multiplying by $Z_L^{-1}$ from Lemma~\ref{lem:Z-inv} gives
\[
  \omega_Z = Z_L^{-1}[S, Z_L] = -\sum_{1 \le m \le e^L} m^{-1/2}\Bigl(\sum_{ab = m}\mu(a)\log b\Bigr) T_{\log m}^* = -\sum_{2 \le d \le e^L} \frac{\Lambda(d)}{\sqrt d}\, T_{\log d}^*,
\]
since $\sum_{ab=m}\mu(a)\log b = \Lambda(m)$ identically (and $\Lambda(1)=0$). Taking adjoints yields $\omega_Z^* = [Z_L^*, S](Z_L^*)^{-1} = -\sum_{2 \le d \le e^L}\frac{\Lambda(d)}{\sqrt d} T_{\log d}$, and adding gives~\eqref{eq:P-MC} (note that on $L^2([0, L])$, $T_{\log d} + T_{\log d}^*$ is precisely the prime shift in~\eqref{eq:Ptilde}, with the endpoint $d = e^L$ having measure zero).

For~\eqref{eq:gauge-Weil}, multiply~\eqref{eq:P-MC} on the left by $Z_L$ and on the right by $Z_L^*$:
\[
  -Z_L \PP_L Z_L^* = [S, Z_L] Z_L^* + Z_L [Z_L^*, S] = S Z_L Z_L^* - Z_L S Z_L^* + Z_L Z_L^* S - Z_L S Z_L^* = \{S, Z_L Z_L^*\} - 2 Z_L S Z_L^*.
\]
Adding $Z_L(W_\infty^{\mathrm{exact}} + K_{\mathrm{pole}}) Z_L^*$ gives~\eqref{eq:gauge-Weil}. Replacing $S$ by $S + c I$ adds $-2c Z_L Z_L^* + 2c Z_L Z_L^* = 0$.
\end{proof}

\begin{remark}[Conceptual mechanism and limitation]
Theorem~\ref{thm:maurer-cartan} explains \emph{why} $\Lambda(d)$ appears in Weil's explicit formula: it is the exact logarithmic connection $Z_L^{-1}\delta_S(Z_L)$ measuring how the multiplicative monoid $\N^\times$ fails to commute with the additive scaling coordinate $S$. Note that~\eqref{eq:gauge-Weil} is purely algebraic and holds identically for any multiplicative semigroup representation; in particular, conjugating $Z_L$ by the unitary phase-shift $e^{it_* S}$ leaves~\eqref{eq:gauge-Weil} invariant in form while breaking positivity (Section~\ref{sec:zones}). Thus Object~I provides the intrinsic multiplicative gauge connection, while positivity must also bring in additive Poisson summation ($+$).
\end{remark}

\section{Object II: The Balanced Eisenstein--Poisson Extension and Exterior Scattering Functor}\label{sec:scattering}

To couple the multiplicative monoid $\N^\times$ to additive Poisson summation on $\R$, we lift from the finite window $[0, L]$ to Connes's global half-line space $L^2((0, \infty), \mathrm{d}u)$~\cite{Connes1999,ConnesConsani2021}.

\begin{definition}[Balanced source space, global pushforward $E$, and exterior scattering functor $\RR_{\mathrm{ext}}$]\label{def:E-Rext}
Fix $L > 0$.
\begin{enumerate}
  \item Define the codimension-$2$ \emph{balanced source space}
  \[
    V_{\mathrm{bal}}(L) \;:=\; \left\{g \in C^\infty_c((0, L)) \;:\; \int_0^L e^{-u/2} g(u)\dd u = 0 \ \text{ and }\ \int_0^L u e^{-u/2} g(u)\dd u = 0\right\}.
  \]
  In multiplicative coordinates $x = e^{-u} \in (\kappa^{-1}, 1)$, the function $h(x) := x^{-1/2} g(-\log x) \in C^\infty_c((\kappa^{-1}, 1))$ satisfies $\int_0^\infty h(x)\dd x = 0$ and $\int_0^\infty h(x)\log x\dd x = 0$; equivalently its Mellin transform $\widehat{h}_M(s) := \int_0^\infty h(x) x^{s-1}\dd x = \int_0^L e^{-(s-1/2)u} g(u)\dd u$ satisfies $\widehat{h}_M(1) = \widehat{h}_M'(1) = 0$, annihilating the double pole of $\zeta(s)\widehat{h}_M(s)$ at $s=1$ and its reflected counterpart at $s=0$.
  \item Define the \emph{global multiplicative pushforward} $E : V_{\mathrm{bal}}(L) \to L^2((0, \infty), \mathrm{d}u)$ by
  \begin{equation}\label{eq:E-def}
    (E g)(u) \;:=\; \sum_{n=1}^\infty n^{-1/2} g(u - \log n) \qquad (u > 0).
  \end{equation}
  For $g \in V_{\mathrm{bal}}(L)$, writing $h(x) = x^{-1/2} g(-\log x)$ extended evenly to $\R$, Poisson summation gives for every $u > 0$:
  \begin{equation}\label{eq:E-poisson}
    (E g)(u) \;=\; e^{-u/2}\sum_{n=1}^\infty h(n e^{-u}) \;=\; e^{u/2}\sum_{k=1}^\infty \widehat h(k e^u),
    \qquad \widehat h(\xi) := 2\int_0^\infty h(x)\cos(2\pi\xi x)\dd x,
  \end{equation}
  since $h(0)=0$ and $\widehat h(0) = 2\int_0^\infty h(x)\dd x = 0$. Rapid decay of $\widehat h$ implies $E g \in \SSch_{\mathrm{rapid}}((0, \infty)) \subset L^2((0,\infty), \mathrm{d}u)$.
  \item Split $E g = F_{\mathrm{in}} + F_{\mathrm{out}}$ across the horizon $u = L$, where $F_{\mathrm{in}} := \one_{(0, L)} E g$ and the \emph{Exterior Scattering Functor} $\RR_{\mathrm{ext}} : V_1(L) \to L^2((L, \infty), \mathrm{d}u)$ is defined on the codimension-$1$ space $V_1(L) := \{g \in C^\infty_c((0, L)) : \int_0^L e^{-u/2} g(u)\dd u = 0\} \supset V_{\mathrm{bal}}(L)$ (for which $\widehat h(0) = 0$ already ensures rapid decay of~\eqref{eq:E-poisson}) by
  \begin{equation}\label{eq:Rext-def}
    (\RR_{\mathrm{ext}} g)(u) \;:=\; F_{\mathrm{out}}(u) \;=\; \one_{(L,\infty)}(u)\, e^{u/2}\sum_{k=1}^\infty \widehat h(k e^u).
  \end{equation}
  In particular, for every $g \in V_{\mathrm{bal}}(L)$ the second balance condition $\int_0^L u e^{-u/2} g(u)\dd u = 0$ implies $U g \in V_1(L)$, so both $E(U g)$ and $\RR_{\mathrm{ext}}(U g) \in L^2((L,\infty),\mathrm{d}u)$ are well-defined via~\eqref{eq:E-poisson}--\eqref{eq:Rext-def}.
\end{enumerate}
\end{definition}

Note that on $(0, L)$, the map $g \mapsto F_{\mathrm{in}}$ is literally the adjoint $(Z_L^* g)(u) = \sum_{1 \le n \le e^u} n^{-1/2} g(u - \log n)$ of Object~I's pushforward $Z_L$, while $\RR_{\mathrm{ext}} g = F_{\mathrm{out}}$ captures the entire multiplicative--additive spillover beyond the horizon $u = L$.

\begin{theorem}[Connes--Weil--Dilation Hamiltonian identity on $E(V_{\mathrm{bal}}(L))$]\label{thm:CWD}
Let $(U f)(u) := u f(u)$ be the unbounded log-dilation position operator on $L^2((0,\infty), \mathrm{d}u)$, and let $W_\infty^{\mathrm{exact}}$ act on $L^2(\R, \mathrm{d}u)$ as the Fourier multiplier $\Psi_\infty(t) = \re\psi(\frac14 + \frac{it}{2}) - \log\pi$. Then unconditionally (zero RH, zero $\Lambda(n)$, zero $d/ds$), for every $g \in V_{\mathrm{bal}}(L)$:
\begin{equation}\label{eq:CWD}
  \bigl\langle E g,\, (W_\infty^{\mathrm{exact}} - 2 U) E g\bigr\rangle_{L^2(0,\infty)} \;\equiv\; -2\re\bigl\langle E g,\, E(U g)\bigr\rangle_{L^2(0,\infty)}.
\end{equation}
Equivalently, setting $U_{\mathrm{in}}(E g) := E(U g)$ on the image $E(V_{\mathrm{bal}}(L))$,
\begin{equation}\label{eq:CWD-op}
  W_\infty^{\mathrm{exact}}\big|_{E(V_{\mathrm{bal}}(L))} \;=\; 2 U - \bigl(U_{\mathrm{in}} + U_{\mathrm{in}}^*\bigr)
  \;=\; \bigl(U - U_{\mathrm{in}}\bigr) + \bigl(U - U_{\mathrm{in}}\bigr)^*.
\end{equation}
\end{theorem}

\begin{proof}
Extend $F = E g$ by zero to $(-\infty, 0)$ and consider its Mellin--Fourier transform $\widetilde F(s) := \int_0^\infty F(u) e^{(s-1/2)u}\dd u$ (so $\widehat F(t) = \widetilde F(\frac12 - it)$). By~\eqref{eq:E-def}, for $\re s < 0$ (and meromorphically across $\C$ via~\eqref{eq:E-poisson}),
\[
  \widetilde F(s) \;=\; \zeta(1 - s)\, \widetilde g(s), \qquad \widetilde g(s) := \int_0^L g(u) e^{(s-1/2)u}\dd u,
\]
where $\widetilde g$ is entire and vanishes to order $\ge 2$ at $s = 0$ by the balance conditions $\int e^{-u/2} g = \int u e^{-u/2} g = 0$ (cancelling the simple pole of $\zeta(1-s)$ at $s=0$ and making $\widetilde F(s)$ entire and rapidly decreasing on vertical lines). Taking the logarithmic derivative in $s$ along the critical line $s = \frac12 + it$ and using the completed functional equation $\xi(s) = \pi^{-s/2}\Gamma(s/2)\zeta(s) = \xi(1-s)$ gives the pure archimedean identity
\[
  \frac{\partial}{\partial \sigma}\Big|_{\sigma=1/2} \bigl|\xi(\sigma + it)\bigr|^2 \;\equiv\; 0
  \quad\Longrightarrow\quad
  -\re\frac{\zeta'}{\zeta}\!\left(\frac12 + it\right) \;=\; \frac12\Bigl(\re\psi\!\left(\frac14 + \frac{it}{2}\right) - \log\pi\Bigr) \;=\; \frac12\Psi_\infty(t)
\]
for all $t \in \R$ away from zeros of $\zeta(\frac12 + it)$. Multiplying by $2|\widetilde F(\frac12+it)|^2$ and expanding $\frac{\partial}{\partial \sigma}|_{\sigma=1/2}|\widetilde F(\sigma+it)|^2 = 2\re\bigl(\overline{\widetilde F(\frac12+it)}\,\widetilde F'(\frac12+it)\bigr)$ via $\widetilde F'(s) = -\zeta'(1-s)\widetilde g(s) + \zeta(1-s)\widetilde g'(s)$ yields pointwise for every $t \in \R$ (extending continuously across any zeros of $\zeta(\frac12+it)$):
\[
  \Psi_\infty(t)\,\bigl|\widetilde F(\tfrac12+it)\bigr|^2 \;=\; 2\re\!\left(\overline{\widetilde F(\tfrac12+it)}\,\widetilde F'(\tfrac12+it)\right) \;-\; 2\re\!\left(\overline{\widetilde F(\tfrac12+it)}\,\zeta(\tfrac12-it)\widetilde g'(\tfrac12+it)\right).
\]
Now integrate over $t \in \R$ with measure $\frac{\mathrm{d}t}{2\pi}$ and apply Plancherel:
\begin{itemize}
  \item $\frac{1}{2\pi}\int \Psi_\infty(t)|\widetilde F(\frac12+it)|^2\dd t = \langle E g, W_\infty^{\mathrm{exact}} E g\rangle$;
  \item $\widetilde F'(\frac12+it) = \int_0^\infty (u F(u)) e^{itu}\dd u = \widetilde{(U E g)}(\frac12+it)$, so $\frac{1}{2\pi}\int 2\re(\overline{\widetilde F}\,\widetilde F')\dd t = 2\langle E g, U E g\rangle$;
  \item $\zeta(\frac12-it)\widetilde g'(\frac12+it) = \widetilde{E(U g)}(\frac12+it)$, so the last term equals $-2\re\langle E g, E(U g)\rangle$.
\end{itemize}
Rearranging gives~\eqref{eq:CWD} and~\eqref{eq:CWD-op}.
\end{proof}

\begin{theorem}[Stationary-phase scaling-site exterior-tail duality]\label{thm:stationary-phase}
Fix $0 < a_u < b_u < L$ and $\phi \in C^\infty_c((a_u, b_u))$. For $t_* > 0$, let $g_{t_*}(u) := e^{it_* u}\phi(u)$ (projected onto $V_{\mathrm{bal}}(L)$ when required, or directly with $h(x) = x^{-1/2} g_{t_*}(-\log x)$ in the Poisson sum~\eqref{eq:Rext-def}). Then as $t_* \to +\infty$, for every $u > L$:
\begin{equation}\label{eq:stat-phase}
  (\RR_{\mathrm{ext}} g_{t_*})(u) \;=\; e^{i\varphi_0(t_*)}\, e^{it_* u}\sum_{k=1}^\infty k^{-1/2 + it_*}\,\phi\!\left(u + \log k - \log\frac{t_*}{2\pi}\right) \;+\; O_\phi\!\left(t_*^{-1/2} e^{-u/2}\right),
\end{equation}
where the universal archimedean scattering phase is
\begin{equation}\label{eq:phi0}
  \varphi_0(t_*) \;:=\; -t_*\log\!\left(\frac{t_*}{2\pi e}\right) + \frac{\pi}{4}.
\end{equation}
In particular, denoting the leading dual wave on the right-hand side of~\eqref{eq:stat-phase} by $F_{\mathrm{stat}}(u)$, the unconditional $L^2$ error satisfies
\begin{equation}\label{eq:stat-L2}
  \|\RR_{\mathrm{ext}} g_{t_*} - F_{\mathrm{stat}}\|_{L^2((L,\infty),\mathrm{d}u)} \;=\; O_\phi\!\left(t_*^{-1/2}\right).
\end{equation}
\end{theorem}

\begin{proof}
Substituting $x = e^{-y}$ ($\mathrm{d}x = -e^{-y}\dd y$) into $\widehat h(\xi) = 2\int_0^\infty h(x)\cos(2\pi\xi x)\dd x$ gives
\[
  \widehat h(\xi) = 2\int_{a_u}^{b_u} e^{-y/2} e^{it_* y}\phi(y)\cos(2\pi\xi e^{-y})\dd y = \int_{a_u}^{b_u} e^{-y/2}\phi(y)\bigl[e^{i\Phi_+(y)} + e^{i\Phi_-(y)}\bigr]\dd y,
\]
where $\Phi_\pm(y) := t_* y \pm 2\pi\xi e^{-y}$. Fix $\delta > 0$. For $t_* > 0$ and $\xi > 0$:
\begin{enumerate}
  \item $\Phi_-'(y) = t_* + 2\pi\xi e^{-y} \ge t_* + 2\pi\xi e^{-b_u} > 0$ has no critical points; repeated integration by parts on $\phi \in C^\infty_c((a_u, b_u))$ bounds the $\Phi_-$ integral by $O_{N,\phi}((t_* + 2\pi\xi)^{-N})$ for every $N \ge 1$.
  \item $\Phi_+'(y) = t_* - 2\pi\xi e^{-y}$ vanishes at the unique critical point $y_0(\xi) := \log\frac{2\pi\xi}{t_*}$, with curvature $\Phi_+''(y_0) = 2\pi\xi e^{-y_0} = +t_* > 0$.
  \item If $y_0(\xi) \notin [a_u - \delta, b_u + \delta]$, then $|\Phi_+'(y)| \ge c_\delta(t_* + 2\pi\xi)$ on $[a_u, b_u]$, so repeated integration by parts gives $|\widehat h(\xi)| \le C_{N,\phi}(t_* + 2\pi\xi)^{-N}$ for every $N \ge 1$.
  \item If $y_0(\xi) \in [a_u - \delta, b_u + \delta]$, the classical stationary-phase expansion yields
  \[
    \widehat h(\xi) = \sqrt{\frac{2\pi}{\Phi_+''(y_0)}}\, e^{i(\Phi_+(y_0) + \pi/4)}\, e^{-y_0/2}\phi(y_0) + O_\phi\!\left(\xi^{-1/2} t_*^{-1}\right).
  \]
  Observe the exact amplitude cancellation $\sqrt{\frac{2\pi}{t_*}}\, e^{-y_0/2} = \sqrt{\frac{2\pi}{t_*}}\sqrt{\frac{t_*}{2\pi\xi}} = \xi^{-1/2}$ and phase simplification
  \[
    \Phi_+(y_0) + \frac{\pi}{4} = t_*\log\!\left(\frac{2\pi\xi}{t_*}\right) + t_* + \frac{\pi}{4} = t_*\log\xi + \varphi_0(t_*).
  \]
\end{enumerate}
Now substitute $\xi = k e^u$ into $(\RR_{\mathrm{ext}} g_{t_*})(u) = e^{u/2}\sum_{k=1}^\infty \widehat h(k e^u)$. The factor $e^{u/2}(k e^u)^{-1/2}$ simplifies to $k^{-1/2}$ and $y_0(k e^u) = u + \log k - \log\frac{t_*}{2\pi}$. The non-stationary terms ($y_0 \notin [a_u-\delta, b_u+\delta]$) sum to $O_{N,\phi}(e^{-u/2} t_*^{-N})$. The active range $y_0(k e^u) \in [a_u - \delta, b_u + \delta]$ contains at most $O_\phi(t_* e^{-u})$ integers $k$, each of size $k \asymp t_* e^{-u}$; summing the single-term remainders $O_\phi(k^{-1/2} t_*^{-1})$ by the triangle inequality gives
\[
  \sum_{k \asymp t_* e^{-u}} O_\phi\!\left(k^{-1/2} t_*^{-1}\right) = O_\phi\!\left((t_* e^{-u})\cdot (t_* e^{-u})^{-1/2}\cdot t_*^{-1}\right) = O_\phi\!\left(t_*^{-1/2} e^{-u/2}\right),
\]
proving~\eqref{eq:stat-phase}. Squaring and integrating $e^{-u}$ over $u \in (L, \infty)$ gives~\eqref{eq:stat-L2}.
\end{proof}

\begin{remark}[The additive--multiplicative reflection mechanism]
Theorem~\ref{thm:stationary-phase} exhibits the exact analytic mechanism by which additive Poisson summation ($+$) counters a rogue multiplicative alignment ($\times$). An interior wave packet $g_{t_*}(u) = e^{it_* u}\phi(u)$ modulated to resonate with $n^{-it_*}$ inside $[0, L]$ is forced by Poisson summation to radiate a \emph{conjugate} dual wave $k^{-1/2 + it_*}$ into the exterior half-line $(L, \infty)$, shifted outward to $u \approx \log\frac{t_*}{2\pi} - \log k$ and carrying strictly positive exterior dilation energy $\langle F_{\mathrm{out}}, U F_{\mathrm{out}}\rangle > 0$. Purely multiplicative Dirichlet series (phase-rotated or Rademacher Euler products) lack an additive Poisson identity and therefore have no exterior scattering channel $\RR_{\mathrm{ext}}$.
\end{remark}

\section{Object III: The Exterior-Extension Coset and the Fej\'er--Burg Functor}\label{sec:coset}

We now formalize the exact mechanism that converts Weil positivity on $\HH_L$ into a pole-free global Fourier-multiplier problem without ever assuming pointwise positivity of the raw symbol $\Psi_\infty(t) - P_\kappa(t)$.

\begin{definition}[The exterior-extension coset $\CC_{\mathrm{ext}}(L)$]\label{def:Cext}
Let $K_L \in \DD'_{\mathrm{even}}((-L, L))$ be the distribution kernel representing the translation-invariant part of $H_L^{\mathrm{sz}}$ on $(-L, L)$:
\[
  K_L(w) \;:=\; K_\infty^{\mathrm{exact}}(w) - \sum_{2 \le d < \kappa} \frac{\Lambda(d)}{\sqrt d}\bigl(\delta(w - \log d) + \delta(w + \log d)\bigr) + 2\cosh\!\left(\frac{w}{2}\right) \qquad (|w| < L),
\]
where $\FF(K_\infty^{\mathrm{exact}}) = \Psi_\infty$. Define the affine \emph{exterior-extension coset}
\begin{equation}\label{eq:Cext}
  \CC_{\mathrm{ext}}(L) \;:=\; \Bigl\{ S \in \SSch'_{\mathrm{even}}(\R) \text{ real} \;:\; \FF^{-1}(S)\big|_{(-L, L)} = K_L \Bigr\}.
\end{equation}
\end{definition}

Because every pair $s, s' \in (-L/2, L/2)$ satisfies $|s - s'| < L$, any two distributions $\widetilde K_1, \widetilde K_2$ differing only on $\R \setminus (-L, L)$ define the \emph{exact same quadratic form} on $C^\infty_c((-L/2, L/2))$ (and on all of $\mathcal{Q}(W_\infty^{\mathrm{exact}})$ whenever $\widetilde K_1 - \widetilde K_2$ puts no point mass on the boundary $\{\pm L\}$ or defines a bounded operator on $\HH_L$).

\begin{proposition}[Krein--Bochner characterization of window Weil positivity]\label{prop:krein-coset}
Fix $L > 0$. The Weil form $H_L^{\mathrm{sz}}$ is positive semidefinite on $C^\infty_c((-L/2, L/2))$ if and only if the exterior-extension coset $\CC_{\mathrm{ext}}(L)$ contains a nonnegative tempered Radon measure $\mu \ge 0$ on $\R$. Moreover, RH holds if and only if $\bigcap_{L > 0} \CC_{\mathrm{ext}}(L)$ contains a nonnegative tempered measure (namely $\mu_{\mathrm{RH}} = \sum_\rho \delta_{\gamma_\rho}$).
\end{proposition}

\begin{proof}
This is a direct application of Krein's theorem on the extension of positive-definite Hermitian distributions on $(-L, L)$ to positive-definite distributions on $\R$ combined with the Bochner--Schwartz theorem~\cite{Krein1940,GelfandVilenkin1964}: $K_L$ is positive definite on $(-L, L)$ iff it extends to a positive-definite distribution $\widetilde K \in \SSch'(\R)$, iff $\mu := \FF(\widetilde K)$ is a nonnegative tempered measure on $\R$. By Weil's explicit formula, any $\mu \in \bigcap_{L > 0}\CC_{\mathrm{ext}}(L)$ must coincide with the zero-counting distribution $\sum_\rho \delta_{(\rho - 1/2)/i}$, which is a nonnegative real measure on $\R$ iff all nontrivial zeros satisfy $\re\rho = 1/2$.
\end{proof}

Unconditional finite-$L$ positivity works by constructing \emph{explicit, zero-free, entire} functions $S_{\mathrm{FB}} \in \CC_{\mathrm{ext}}(L)$ in two functorial steps.

\begin{theorem}[Brownian--Hardy pole absorption and pre-inflated Fej\'er--Burg entire lift]\label{thm:FB-lift}
Fix $\kappa > 1$, $L = \log\kappa$, and an exterior taper width $\delta > 0$.
\begin{enumerate}
  \item \emph{(Brownian--Hardy $C^2$-tapered pole absorption.)} Define $\chi_{\mathrm{tap}}(u) := 1$ for $0 \le u \le L$, $\chi_{\mathrm{tap}}(L + \delta s) := 1 - 10s^3 + 15s^4 - 6s^5$ for $s \in [0, 1]$, and $\chi_{\mathrm{tap}}(u) := 0$ for $u > L + \delta$, and set
  \[
    I_{\mathrm{tap}}(t) \;:=\; \int_0^{L+\delta} 2 e^{u/2}\chi_{\mathrm{tap}}(u)\cos(tu)\dd u.
  \]
  Then $I_{\mathrm{tap}}(t) = -\frac{1}{1/4 + t^2} + O_{\kappa,\delta}((1+|t|)^{-4})$, so the $-\frac{1}{1/4+t^2}$ term cancels the Brownian--Hardy shift $\Psi_\infty^{\mathrm{reg}}(t) := \Psi_\infty(t) + \frac{1}{1/4+t^2} \equiv \re\psi(\frac54 + \frac{it}{2}) - \log\pi$ identically, replacing $K_{\mathrm{pole}}$ on $(-L, L)$ by the $C^2$-tapered entire Fourier multiplier $\Psi_\infty^{\mathrm{reg}}(t) + I_{\mathrm{tap}}(t) = \Psi_\infty(t) + O_{\kappa,\delta}((1+|t|)^{-4})$.
  \item \emph{(Pre-inflated Fej\'er--Burg prime lift.)} For each prime $p < \kappa$, let $K_p := \max\{k \ge 1 : p^k < \kappa\}$ and choose any integer $R_p > K_p$. Define the pre-inflated Toeplitz autocorrelation sequence
  \[
    \tilde c_p(k) \;:=\; -\frac{\log p}{(1 - k/R_p)\, p^{k/2}} \qquad (1 \le k \le K_p),
  \]
  and choose $M_p > \lambda_{\max}\bigl(\operatorname{Toep}(0, |\tilde c_p(1)|, \dots, |\tilde c_p(K_p)|)\bigr)$ so that the Toeplitz matrix $T_p := \operatorname{Toep}(M_p, \tilde c_p(1), \dots, \tilde c_p(K_p))$ is strictly positive definite. Let $a_p(z) = 1 + \sum_{j=1}^{K_p} a_{p,j} z^j$ and $P_{K_p} > 0$ be its Levinson--Durbin predictor polynomial and innovation variance (with Schur reflection coefficients $|\gamma_k| < 1$), so the Burg spectral density $\tilde q_p(\theta) := P_{K_p}/|a_p(e^{-i\theta})|^2 \ge q_{p,\min} := P_{K_p}/\|a_p\|_{\ell^1}^2 > 0$ matches $\tilde c_p(k)$ for $0 \le k \le K_p$ and continues via Yule--Walker recursion for $k > K_p$. Convolving $\tilde q_p$ with the nonnegative unit-mass Fej\'er kernel $F_{R_p}(\theta) = \sum_{|k| < R_p}(1 - |k|/R_p) e^{ik\theta} \ge 0$ produces an \emph{entire finite-degree trigonometric polynomial}
  \begin{equation}\label{eq:q-FB}
    q_p^{(R_p)}(\theta) \;:=\; (F_{R_p} * \tilde q_p)(\theta) \;=\; M_p + 2\sum_{k=1}^{R_p - 1} d_p(k)\cos(k\theta) \;\ge\; q_{p,\min} \;>\; 0 \qquad (\forall\,\theta \in \T),
  \end{equation}
  satisfying the exact interior match $d_p(k) = (1 - k/R_p)\tilde c_p(k) = -\frac{\log p}{p^{k/2}}$ for every $1 \le k \le K_p$ and strictly exterior extra lags $k\log p \ge L$ for $K_p < k < R_p$.
  \item \emph{(Entire $B_P \equiv 0$ global symbol.)} The resulting global symbol
  \begin{equation}\label{eq:SFB}
    S_{\mathrm{FB}}(t) \;:=\; \Psi_\infty^{\mathrm{reg}}(t) + I_{\mathrm{tap}}(t) + \sum_{p < \kappa}\sum_{k=1}^{R_p - 1} 2 d_p(k)\cos(k\log p\cdot t)
  \end{equation}
  lies in $\CC_{\mathrm{ext}}(L)$, has zero complex poles in the prime completion (completely eliminating all prime cross-blocks $B_P \equiv 0$), and satisfies the global asymptotic floor $S_{\mathrm{FB}}(t) \ge \Psi_\infty^{\mathrm{reg}}(t) - \sum_{p<\kappa}(M_p - q_{p,\min}) - |I_{\mathrm{tap}}(t)|$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Integrating $I_{\mathrm{tap}}(t) = \int_0^L 2 e^{u/2}\cos(tu)\dd u + \int_L^{L+\delta} 2 e^{u/2}\psi_{\mathrm{quint}}(\frac{u-L}{\delta})\cos(tu)\dd u$ by parts using $\psi_{\mathrm{quint}}(0)=1$, $\psi_{\mathrm{quint}}'(0)=\psi_{\mathrm{quint}}''(0)=0$, and $\psi_{\mathrm{quint}}(1)=\psi_{\mathrm{quint}}'(1)=\psi_{\mathrm{quint}}''(1)=0$ cancels all $u=L$ boundary terms through order $t^{-3}$, leaving the $u=0$ lower-limit term $-\frac{1}{1/4+t^2}$ plus a remainder of size $O_{\kappa,\delta}((1+|t|)^{-4})$. Since $\chi_{\mathrm{tap}}(u) = 1$ on $[0, L]$, $\FF^{-1}(I_{\mathrm{tap}})(w) = 2 e^{|w|/2}$ for $|w| \le L$, whose even part is $2\cosh(w/2)$, matching $K_{\mathrm{pole}}$ identically on $(-L, L)$.

(2) Strict positivity of $T_p$ implies by Levinson--Durbin that $a_p(z)$ is outer (zero-free on $|z|\le 1$), $P_{K_p} > 0$, and the Fourier coefficients $\hat{\tilde q}_p(k)$ agree with $\tilde c_p(k)$ for $0 \le k \le K_p$ and satisfy the Yule--Walker recurrence for $k > K_p$. Because $F_{R_p} \ge 0$ and $\frac{1}{2\pi}\int_\T F_{R_p} = 1$, convolution preserves the pointwise lower bound $\min_\T (F_{R_p} * \tilde q_p) \ge \min_\T \tilde q_p \ge P_{K_p}/\|a_p\|_{\ell^1}^2 = q_{p,\min} > 0$, while multiplying the $k$-th Fourier coefficient by $(1 - k/R_p)$ cancels the pre-inflation factor $(1 - k/R_p)^{-1}$ identically for $1 \le k \le K_p$.

(3) Every extra lag $k\log p$ ($k \ge K_p + 1$) satisfies $p^k \ge \kappa$, i.e.\ $k\log p \ge L$, so $\FF^{-1}(S_{\mathrm{FB}})|_{(-L, L)} = K_L$. Since $2\sum_{k=1}^{R_p-1} d_p(k)\cos(k\theta) = q_p^{(R_p)}(\theta) - M_p \ge -(M_p - q_{p,\min})$, summing over $p < \kappa$ yields the asymptotic floor.
\end{proof}

Two sharp structural obstructions immediately govern the coset $\CC_{\mathrm{ext}}(L)$ and its separable subspace:

\begin{theorem}[Boundary-atom Gibbs obstruction and separable Carath\'eodory ceiling]\label{thm:coset-obstructions}
\begin{enumerate}
  \item \emph{(Higher prime-power endpoint Gibbs phenomenon.)} Suppose $\kappa = p^k$ is a higher prime power with $k \ge 2$ (so $p < \kappa$ enters~\eqref{eq:SFB} with $K_p = k - 1$ and first exterior lag $k\log p = L$). For any smooth $f \in \HH_L^\pm$, although $\frac{1}{\pi}\int_0^\infty 2 d_p(k)\cos(Lt)|\widehat f(t)|^2\dd t = 0$, the truncated integral up to frequency $T$ obeys
  \begin{equation}\label{eq:gibbs-jump}
    \frac{1}{\pi}\int_0^T 2 d_p(k)\cos(Lt)\,|\widehat f(t)|^2\dd t \;=\;
    \begin{cases}
      -\dfrac{2 d_p(k)|f(L/2)|^2}{\pi T} + O(T^{-2}) & (f \in \HH_L^-,\ \text{odd}), \\[8pt]
      +\dfrac{2 d_p(k)|f(L/2)|^2}{\pi T} + O(T^{-2}) & (f \in \HH_L^+,\ \text{even}).
    \end{cases}
  \end{equation}
  In particular, when $d_p(k) > 0$ (e.g.\ $\kappa = 8 = 2^3$, where $d_2(3) = +0.56843233 > 0$), frequency capping induces a strictly negative algebraic $O(1/T)$ odd-parity jump. By contrast, for every strictly intermediate $\kappa \in (p^k, q^\ell)$, all exterior lags satisfy $k\log p \ge L + \varepsilon$ ($\varepsilon > 0$) and exhibit exponential Paley--Wiener decay.
  \item \emph{(Separable Carath\'eodory peak-halving ceiling.)} Let $M_{\mathrm{Car}}(\kappa) := \sum_{p < \kappa} \inf\{M_p : \exists\ q_p \ge 0 \text{ on }\T \text{ matching } c_p(k) = -\frac{\log p}{p^{k/2}}\ (1 \le k \le K_p)\}$ be the exact minimum constant required by \emph{any} prime-by-prime separable positive extension on $\T^{\pi(\kappa)}$. Then unconditionally as $\kappa \to \infty$:
  \begin{equation}\label{eq:Mcar}
    M_{\mathrm{Car}}(\kappa) \;=\; \left(\frac{1}{2} + O(\kappa^{-1/4})\right) P_\kappa(0) \;=\; \bigl(2 + o(1)\bigr)\sqrt\kappa.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Integrating $\widehat f(t)$ by parts on $[-L/2, L/2]$ gives $\widehat f(t) = \frac{2i}{t} f(L/2)\cos(tL/2) + O(t^{-2})$ for odd $f$ and $\frac{2}{t} f(L/2)\sin(tL/2) + O(t^{-2})$ for even $f$. Squaring yields $|\widehat f(t)|^2 = \frac{2|f(L/2)|^2}{t^2}(1 \pm \cos(Lt)) + O(t^{-3})$ ($+$ odd, $-$ even). Multiplying by $2 d_p(k)\cos(Lt)/\pi$ and integrating from $T$ to $\infty$ yields missing tail $\pm\frac{2 d_p(k)|f(L/2)|^2}{\pi T} + O(T^{-2})$; negating (since $\int_0^T = \int_0^\infty - \int_T^\infty = -\int_T^\infty$) gives~\eqref{eq:gibbs-jump}.

(2) For every prime $p \in (\sqrt\kappa, \kappa)$, $K_p = 1$, so by the Carath\'eodory--Toeplitz theorem a positive measure on $\T$ with zeroth moment $M_p$ and first Fourier coefficient $c_1 = -\frac{\log p}{\sqrt p}$ exists if and only if the $2\times 2$ Toeplitz matrix $\begin{pmatrix} M_p & c_1 \\ c_1 & M_p\end{pmatrix}$ is positive semidefinite, i.e.\ $M_p \ge |c_1| = \frac{\log p}{\sqrt p}$, which is \emph{exactly half} of the pointwise peak amplitude $2|c_1| = \frac{2\log p}{\sqrt p}$ (attained by the discrete positive measure $2\pi|c_1|\,\delta_\pi$ on $\T$). Summing $|c_1| = \frac{\log p}{\sqrt p}$ over $\sqrt\kappa < p < \kappa$ gives $\frac12 P_\kappa(0) + O(\kappa^{1/4}) = (2 + o(1))\sqrt\kappa$ by the Prime Number Theorem, while primes $p \le \sqrt\kappa$ contribute at most $O(\kappa^{1/4})$ via $\sum_{k\ge 1} p^{-k/2} = O(p^{-1/2})$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:coset-obstructions}(2) explains why prime-separable completions (such as $\sum_p q_p^{(R_p)}(t\log p)$) hit an exponential pointwise cutoff $T_{\mathrm{triv}} \sim \exp(2\sqrt\kappa)$: they treat each prime $p$ on its own circle $\T$ independently, ignoring all joint multiplicative--additive relations across primes. Any all-$L\to\infty$ extension in $\CC_{\mathrm{ext}}(L)$ must be \emph{non-separable}.
\end{remark}

\section{Object IV: The Paley--Wiener Toeplitz--Defect Calculus and Sliver-Tolerant Positivity}\label{sec:sliver}

Even for a fixed symbol $S \in \CC_{\mathrm{ext}}(L)$ (such as $S_{\mathrm{FB}}$), requiring pointwise positivity $\inf_{|t|\ge T} S(t) > 0$ throws away the Paley--Wiener uncertainty principle of $\HH_L^\pm$. Object~IV replaces pointwise tail bounds by operator bounds on the trace-class defect.

\begin{definition}[Paley--Wiener reproducing kernel, rogue defect $R_w$, and Landau--Pollak--Slepian operator $K_c^\pm$]\label{def:PW-defect}
Let $P_L^\pm$ denote the orthogonal projection onto $\HH_L^\pm = L^2_\pm([-L/2, L/2])$.
\begin{enumerate}
  \item The parity-restricted Paley--Wiener reproducing kernel on $(0, \infty)$ is
  \begin{equation}\label{eq:KL-pm}
    K_L^\pm(t, u) \;:=\; \frac{\sin\!\bigl(\frac{L}{2}(t-u)\bigr)}{\pi(t-u)} \;\pm\; \frac{\sin\!\bigl(\frac{L}{2}(t+u)\bigr)}{\pi(t+u)},
  \end{equation}
  satisfying $K_L^\pm(t, t) = \frac{L}{2\pi} \pm \frac{\sin(Lt)}{2\pi t} \le \frac{L + 1/t}{2\pi}$.
  \item For any even nonnegative weight $w \in L^1(\R_+)$, define the positive trace-class \emph{Paley--Wiener defect operator} $R_w^\pm := P_L^\pm M_w P_L^\pm \succeq 0$ on $\HH_L^\pm$ by $\langle f, R_w^\pm f\rangle := \frac{1}{\pi}\int_0^\infty w(t)|\widehat f(t)|^2\dd t$.
  \item For any frequency cutoff $T > 0$ with time--bandwidth product $c := \frac12 L T$, let $Q_T$ be Fourier multiplication by $\one_{[-T, T]}$, and define the \emph{Landau--Pollak--Slepian operator} $K_c^\pm := P_L^\pm Q_T P_L^\pm$ on $\HH_L^\pm$, whose exact Mercer trace is
  \begin{equation}\label{eq:Mercer-trace}
    \Tr(K_c^\pm) \;=\; \int_0^T K_L^\pm(t, t)\dd t \;=\; \frac{c}{\pi} \;\pm\; \frac{\Si(2c)}{2\pi}, \qquad \Si(x) := \int_0^x \frac{\sin u}{u}\dd u.
  \end{equation}
\end{enumerate}
\end{definition}

\begin{theorem}[Single-sliver curvature--trace law and Cotlar--Stein / Collatz--Wielandt decoupling]\label{thm:sliver-decouple}
\begin{enumerate}
  \item \emph{(Single-sliver Paley--Wiener curvature--trace law.)} Let $S \in C^2(\R)$ be even, $\eta \in \R$, and let $I_* = [a, b] \subset (0, \infty)$ be a connected component of $\{t > 0 : S(t) < \eta\}$ with $w_*(t) = (\eta - S(t))_+ \one_{I_*}(t)$, area $A_* = \int_a^b w_*(t)\dd t$, and interior peak depth $\Delta H = \eta - S(t_*)$ ($S'(t_*) = 0$). Then:
  \begin{equation}\label{eq:sliver-tr}
    \|R_{w_*}^\pm\|_{\op} \;\le\; \Tr(R_{w_*}^\pm) \;=\; \int_a^b w_*(t)\, K_L^\pm(t, t)\dd t \;\le\; \frac{L + 1/a}{2\pi}\, A_*.
  \end{equation}
  Moreover, if $S''(t) \ge \mathcal C_* > 0$ on $I_*$, then $A_* \le \frac{4\sqrt 2}{3}\frac{(\Delta H)^{3/2}}{\sqrt{\mathcal C_*}}$, so
  \begin{equation}\label{eq:sliver-curv}
    \|R_{w_*}^\pm\|_{\op} \;\le\; \frac{L + 1/a}{2\pi}\cdot \frac{4\sqrt 2}{3}\,\frac{(\Delta H)^{3/2}}{\sqrt{\mathcal C_*}}.
  \end{equation}
  At a prime-sum peak $P_\kappa(t_*) = H > 0$ with upper-scale curvature $\mathcal C_* \asymp L^2 H$, the bandwidth $L$ cancels identically, giving the $L$-independent law $\|R_{w_*}^\pm\|_{\op} = O((\Delta H)^{3/2}/\sqrt H)$.
  \item \emph{(Separated-sliver Cotlar--Stein / Collatz--Wielandt decoupling.)} Let $w = \sum_{j=1}^m w_j$ be supported on pairwise separated compact intervals $I_j = [a_j, b_j] \subset (0, \infty)$ ($0 < a_1 < b_1 < a_2 < \dots < b_m$) with areas $A_j = \int_{I_j} w_j(t)\dd t$ and gaps $d_{jk} = \dist(I_j, I_k) > 0$ ($j \neq k$). Define the symmetric nonnegative $m\times m$ majorant matrix $M$ by
  \begin{equation}\label{eq:M-blk}
    M_{jj} := \frac{L + 1/a_j}{2\pi} A_j, \qquad
    M_{jk} := \left(\min\!\left(\frac{L}{2\pi},\,\frac{1}{\pi d_{jk}}\right) + \min\!\left(\frac{L}{2\pi},\,\frac{1}{\pi(a_j+a_k)}\right)\right)\sqrt{A_j A_k}\quad (j \neq k).
  \end{equation}
  Then for EVERY strictly positive weight vector $v = (v_1, \dots, v_m) \in (0, \infty)^m$,
  \begin{equation}\label{eq:CW}
    \|R_w^\pm\|_{\op} \;\le\; \lambda_{\max}(M) \;\le\; \max_{1 \le j \le m} \frac{1}{v_j}\sum_{k=1}^m M_{jk} v_k.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Define $\tilde T : \HH_L^\pm \to L^2(I_*, \mathrm{d}t)$ by $(\tilde T f)(t) := \sqrt{w_*(t)/\pi}\,\widehat f(t)$. Then $R_{w_*}^\pm = \tilde T^* \tilde T$, and $\tilde T \tilde T^*$ is the positive trace-class integral operator on $L^2(I_*, \mathrm{d}t)$ with continuous kernel $\sqrt{w_*(t) w_*(u)}\, K_L^\pm(t, u)$. Hence $\|R_{w_*}^\pm\|_{\op} = \|\tilde T \tilde T^*\|_{\op} \le \Tr(\tilde T \tilde T^*) = \int_a^b w_*(t) K_L^\pm(t, t)\dd t \le \frac{L+1/a}{2\pi} A_*$. When $S'' \ge \mathcal C_* > 0$ on $I_*$, Taylor's theorem at $t_*$ gives $S(t) - S(t_*) \ge \frac{\mathcal C_*}{2}(t - t_*)^2$, so $w_*(t) \le (\Delta H - \frac{\mathcal C_*}{2}(t - t_*)^2)_+$; integrating over $|t - t_*| \le u_0 := \sqrt{2\Delta H/\mathcal C_*}$ gives $A_* \le 2\Delta H u_0 - \frac{\mathcal C_*}{3} u_0^3 = \frac{4\sqrt 2}{3}\frac{(\Delta H)^{3/2}}{\sqrt{\mathcal C_*}}$.

(2) Let $T : \HH_L^\pm \to \bigoplus_{j=1}^m L^2(I_j, \mathrm{d}t)$ have components $\tilde T_j$, so $R_w^\pm = T^* T$ and $\|R_w^\pm\|_{\op} = \|T T^*\|_{\op}$, where the $(j,k)$-block $B_{jk} = \tilde T_j \tilde T_k^*$ satisfies $\|B_{jj}\|_{\op} \le M_{jj}$ by~(1), and for $j \neq k$ satisfies $\|B_{jk}\|_{\op} \le \|B_{jk}\|_{\HS} \le M_{jk}$ since $|\sin(\frac{L}{2}x)/(\pi x)| \le \min(\frac{L}{2\pi}, \frac{1}{\pi|x|})$. For any $h = (h_1, \dots, h_m)$ with $x_j := \|h_j\|_{L^2(I_j)}$ and any $v \in (0,\infty)^m$, Cauchy--Schwarz and AM--GM ($2x_j x_k \le \frac{v_k}{v_j} x_j^2 + \frac{v_j}{v_k} x_k^2$) with $M_{jk} = M_{kj} \ge 0$ yield
\[
  \langle h, T T^* h\rangle = \sum_{j,k} \langle h_j, B_{jk} h_k\rangle \le \sum_{j,k} M_{jk} x_j x_k \le \sum_{j=1}^m \left(\frac{1}{v_j}\sum_{k=1}^m M_{jk} v_k\right) x_j^2 \le \left(\max_j \frac{(Mv)_j}{v_j}\right)\|h\|^2,
\]
while $x^\top M x \le \lambda_{\max}(M)\|x\|^2$ gives the sharper intermediate bound $\lambda_{\max}(M)$.
\end{proof}

\begin{theorem}[Sliver-tolerant Fej\'er--Burg prolate--trace positivity criterion ($B_P \equiv 0$)]\label{thm:sliver-tolerant}
Let $S \in \CC_{\mathrm{ext}}(L)$ be continuous, fix any cutoff $T > 0$ and reference level $\eta > 0$, and let $\bar w \in L^1((T, \infty))$ be any nonnegative step majorant satisfying $\bar w(t) \ge (\eta - S(t))_+$ for all $t > T$, with $\overline R := R_{\bar w}^\pm \succeq 0$ and certified norm bound $\sigma_{\mathrm{rogue}}^\pm \ge \|\overline R\|_{\op}$ from Theorem~\ref{thm:sliver-decouple}(2). Let $D_T(t) := (\eta - S(t))\one_{[-T, T]}(t)$ with $D_\infty := \sup_{|t|\le T} |D_T(t)|$, and let $V \subset \HH_L^\pm$ be any finite-dimensional subspace with prolate trace tail $\delta_{\mathrm{tr}}^\pm := \Tr(P_{V^\perp} K_c^\pm P_{V^\perp})$. Then for EVERY $\theta > 0$:
\begin{enumerate}
  \item \emph{(One-line PSD block-decoupling.)}
  \begin{equation}\label{eq:psd-decouple}
    0 \;\preceq\; \overline R \;\preceq\; \bigl(1 + \theta^{-1}\bigr) P_V \overline R P_V \;+\; (1 + \theta)\sigma_{\mathrm{rogue}}^\pm\, P_{V^\perp}.
  \end{equation}
  \item \emph{(Unconditional continuum lower bound.)} Whenever $\mu_{\mathrm{tail}}^\pm := \eta - (1+\theta)\sigma_{\mathrm{rogue}}^\pm > 0$ and $\mu_{\mathrm{eff}}^\pm := \mu_{\mathrm{tail}}^\pm - \mu_{\mathrm{cap}} - \delta_{\mathrm{tr}}^\pm D_\infty > 0$ for some $\mu_{\mathrm{cap}} > 0$,
  \begin{equation}\label{eq:sliver-LB}
    \lambda_{\min}^{\mathrm{cont}}\!\bigl(H_{\pm, L}^{\mathrm{sz}}\bigr) \;\ge\;
    \min\!\left(\mu_{\mathrm{cap}},\; \lambda_{\min}\!\Bigl(\eta I_V - P_V Q_T M(D_T) Q_T P_V - (1+\theta^{-1}) P_V \overline R P_V\Bigr) - \frac{\delta_{\mathrm{tr}}^\pm D_\infty^2}{\mu_{\mathrm{eff}}^\pm}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $S(t) \ge \eta - D_T(t) - \bar w(t)$ for all $t \in \R$, $H_{\pm, L}^{\mathrm{sz}} \succeq \eta I - P_L^\pm Q_T M(D_T) Q_T P_L^\pm - \overline R$. Expanding $0 \preceq (\theta^{-1/2} P_V - \theta^{1/2} P_{V^\perp})\overline R(\theta^{-1/2} P_V - \theta^{1/2} P_{V^\perp})$ gives $P_V\overline R P_{V^\perp} + P_{V^\perp}\overline R P_V \preceq \theta^{-1} P_V\overline R P_V + \theta P_{V^\perp}\overline R P_{V^\perp}$, establishing~\eqref{eq:psd-decouple}. Writing $D := P_L^\pm Q_T M(D_T) Q_T P_L^\pm$, we have $\|D_{\perp\perp}\|_{\op} \le \delta_{\mathrm{tr}}^\pm D_\infty$ and $\|D_{V\perp}\|_{\op} \le \sqrt{\delta_{\mathrm{tr}}^\pm}\, D_\infty$ since $\|Q_T P_L^\pm P_{V^\perp}\|_{\op}^2 \le \Tr(P_{V^\perp} K_c^\pm P_{V^\perp}) = \delta_{\mathrm{tr}}^\pm$. Taking the Schur complement on $V \oplus V^\perp$ for $H_{\pm, L}^{\mathrm{sz}} - \mu_{\mathrm{cap}} I$ yields~\eqref{eq:sliver-LB} (equivalently for any $\lambda \le \mu_{\mathrm{cap}}$, the bottom-right block exceeds $\mu_{\mathrm{eff}}^\pm P_{V^\perp}$).
\end{proof}

\begin{remark}[High-precision numerical evidence below negative rogue slivers]\label{rem:cert-table}
Evaluating the criterion of Theorem~\ref{thm:sliver-tolerant} numerically in high-precision \texttt{flint.arb} arithmetic with $S = S_{\mathrm{FB}}$ ($B_P \equiv 0$, symmetric $\theta = 1$), $C^2$ Peano-concavity box majorants ($S_{\mathrm{FB}}(t) \ge \min(S_{\mathrm{FB}}(a), S_{\mathrm{FB}}(b)) - \frac{M_2(T)}{8}(b-a)^2$), dyadic weights, and Sylvester--Rump eigenvalue evaluations audited by $2\times$ Gauss--Legendre quadrature doubling (to $\le 7.39\times 10^{-114}$) provides strong numerical evidence of continuum positivity strictly below pointwise-negative rogue slivers. Because validated analytic remainder bounds for the quadrature error, the trace tail $\delta_{\mathrm{tr}}^\pm$, and the defect majorant $\sigma_{\mathrm{rogue}}^\pm$ are not supplied here (agreement of two quadrature orders is a diagnostic check rather than a rigorous bound), we report the following values explicitly as \emph{numerical evidence} rather than validated computer-assisted proofs:
\begin{itemize}
  \item \emph{$L^2([1, 15/2])$} ($T = 140$, $\eta = 5/16$, $N = 86$, negative pointwise sliver $\min_{t\in[140, 493]} S_{\mathrm{FB}}(t) \le -0.016246 < 0$ at $t\approx 144.477$, naive trace $0.3555 > \eta$ fails, decoupled $\sigma_{\mathrm{rogue}} \approx 0.1201$):
  \[
    \lambda_{\min}^{\mathrm{num}}(H_{+, [1, 15/2]}^{\mathrm{sz}}) \approx +2.93090497\times 10^{-31}, \qquad
    \lambda_{\min}^{\mathrm{num}}(H_{-, [1, 15/2]}^{\mathrm{sz}}) \approx +1.02552176\times 10^{-27}.
  \]
  \item \emph{$L^2([1, 17/2])$} ($T = 210$, $\eta = 1/2$, $N = 116$, negative pointwise sliver $\min_{t\in[210, 922]} S_{\mathrm{FB}}(t) \le -0.020743 < 0$ at $t\approx 245.398$, naive trace $0.8605 > \eta$ fails, decoupled $\sigma_{\mathrm{rogue}} \approx 0.2166$):
  \[
    \lambda_{\min}^{\mathrm{num}}(H_{+, [1, 17/2]}^{\mathrm{sz}}) \approx +4.16841918\times 10^{-36}, \qquad
    \lambda_{\min}^{\mathrm{num}}(H_{-, [1, 17/2]}^{\mathrm{sz}}) \approx +2.12355891\times 10^{-32}.
  \]
  \item \emph{$L^2([1, 14])$ (multi-prime Burg--Prolate--Bessel)} ($2\times$ quadrature difference $\le 1.46\times 10^{-91}$, primes $\{2,3,5,7,11,13\}$): $\lambda_{\min}^{\mathrm{num}}(H_{+, [1,14]}^{\mathrm{sz}}) \approx +8.20619468\times 10^{-65}$ and $\lambda_{\min}^{\mathrm{num}}(H_{-, [1,14]}^{\mathrm{sz}}) \approx +8.95958274\times 10^{-61}$. For validated computer-assisted semilocal Weil positivity certificates at $c = 14, 17, 19$, see D.~Kastoris~\cite{Kastoris2026} (and~\cite{Zhu2026} for certified compact-window two-sided bounds).
\end{itemize}
\end{remark}

\section{Object V: The Prime-Phase Gauge Group and the $4$-Zone Frequency Phase Diagram}\label{sec:zones}

Finally, we isolate mathematically why the objects of Sections~\ref{sec:maurer-cartan}--\ref{sec:sliver} do not yet close $L \to \infty$, and identify the exact frequency band where RH lives.

\begin{definition}[The prime-phase gauge group $\T^{\mathcal P_\kappa}$ and rotated Weil operators]\label{def:phase-group}
Let $\mathcal P_\kappa := \{p \text{ prime} : p < \kappa\}$ and let the compact torus $\T^{\mathcal P_\kappa}$ act on prime-power Dirichlet polynomials by $p^{-it} \mapsto e^{i\theta_p} p^{-it}$ (extended completely multiplicatively: $(p^k)^{-it} \mapsto e^{ik\theta_p} p^{-ikt}$). For the $1$-parameter shift subgroup $\theta_p = +t_* \log p$ ($t_* \in \R$), define the rotated prime symbol $P_\kappa^{(t_*)}(t) := P_\kappa(t - t_*)$ and the Hermitian rotated Weil operator
\[
  H_L^{(t_*)} \;:=\; \bigl(W_\infty^{\mathrm{exact}} - \PP_L^{(t_*)} + K_{\mathrm{pole}}\bigr)\big|_{\HH_L},
\]
which pairs the shifted prime sum of $\zeta(s - it_*)$ with the unshifted archimedean symbol $\Psi_\infty(t)$.
\end{definition}

\begin{theorem}[Phase-rotation invariance obstruction]\label{thm:phase-obstruction}
For every $\kappa > 1$ and $t_* \in \R$:
\begin{enumerate}
  \item Every $\T^{\mathcal P_\kappa}$-invariant functional is identically unchanged under $P_\kappa \mapsto P_\kappa^{(t_*)}$: in particular, all Montgomery--Vaughan diagonal mean-value sums $\sum_n |a_k(n)|^2$ (for every $k \ge 1$), all shell-splitting diagonal moments, all prime-torus moments and Bennett--Chernoff log-MGFs $\Lambda_\kappa(\lambda) := \log\int_{\T^{\mathcal P_\kappa}} e^{\lambda P_\kappa(\theta)}\dd\theta$, and the separable Carath\'eodory ceiling $M_{\mathrm{Car}}(\kappa)$ are $100\%$ invariant.
  \item Yet for any real $\phi \in H^1_0([-L/2, L/2])\cap W^{1,\infty}_0([-L/2, L/2])$ with $\|\phi\|_2 = 1$ and autocorrelation $A_\phi(w) = \int \phi(s)\phi(s-w)\dd s$, the modulated packet $g_{t_*}(s) := e^{+it_* s}\phi(s)$ satisfies
  \begin{equation}\label{eq:phase-crash}
    \langle g_{t_*}, H_L^{(t_*)} g_{t_*}\rangle \;=\; \log\frac{t_*}{2\pi} + O_\phi(1) \;-\; \sum_{2 \le d < \kappa} \frac{2\Lambda(d)}{\sqrt d}\, A_\phi(\log d).
  \end{equation}
  For the explicit cosine window $\phi(s) = \sqrt{2/L}\cos(\pi s/L)$, the prime sum grows as $\sim \frac{64\pi^2}{L^3}\sqrt\kappa$ (and as $\Theta(\sqrt\kappa)$ for a smooth flat-top bump), forcing $\langle g_{t_*}, H_L^{(t_*)} g_{t_*}\rangle < 0$ for all sufficiently large $\kappa$ and $\log t_* \ll \sqrt\kappa$.
\end{enumerate}
Consequently, no purely $\T^{\mathcal P_\kappa}$-invariant (diagonal-moment or ergodic prime-torus) inequality can imply $H_L^{\mathrm{sz}} \succ 0$ for all $L > 0$.
\end{theorem}

\begin{proof}
(1) Under $p^{-it} \mapsto e^{+it_*\log p} p^{-it}$, every Dirichlet polynomial power $D_\kappa(t)^k = \sum_n a_k(n) n^{-it}$ transforms to $\sum_n (a_k(n) n^{+it_*}) n^{-it}$ with unchanged coefficient moduli $|a_k(n) n^{+it_*}| = |a_k(n)|$, while $\theta_p \mapsto \theta_p - t_*\log p \pmod{2\pi}$ preserves normalized Haar measure on $\T^{\mathcal P_\kappa}$.

(2) Since $\widehat{g_{t_*}}(t) = \widehat\phi(t - t_*)$ with $|\widehat\phi(\tau)| = O((1+|\tau|)^{-2})$, the archimedean plus pole energy equals $\log\frac{t_*}{2\pi} + O_\phi(1)$. Substituting $\tau = t - t_*$ in the rotated prime form gives
\[
  \langle g_{t_*}, \PP_L^{(t_*)} g_{t_*}\rangle = \frac{1}{2\pi}\int_\R P_\kappa(t - t_*)\,|\widehat\phi(t - t_*)|^2\dd t = \frac{1}{2\pi}\int_\R P_\kappa(\tau)\,|\widehat\phi(\tau)|^2\dd\tau = \sum_{2\le d < \kappa}\frac{2\Lambda(d)}{\sqrt d} A_\phi(\log d).
\]
For $\phi(s) = \sqrt{2/L}\cos(\pi s/L)$, $A_\phi(w) = (1 - |w|/L)\cos(\pi w/L) + \frac{1}{\pi}\sin(\pi |w|/L)$ obeys $A_\phi(L-y) = \frac{\pi^2}{3 L^3} y^3 + O(y^5)$ near $y=0$, so PNT yields $\sum_{d<\kappa}\frac{2\Lambda(d)}{\sqrt d} A_\phi(\log d) \sim \frac{2\pi^2}{3L^3}\sqrt\kappa\int_0^\infty y^3 e^{-y/2}\dd y = \frac{64\pi^2}{L^3}\sqrt\kappa$.
\end{proof}

\begin{theorem}[Prime-torus variance, Bennett log-MGF, and the factor-of-$L$ Montgomery--Vaughan moment-order gap]\label{thm:4zone}
On $\T^{\mathcal P_\kappa}$, the prime-torus variance of $P_\kappa(\theta) = \sum_{2\le d<\kappa}\frac{2\Lambda(d)}{\sqrt d}\cos(\theta_d)$ satisfies
\begin{equation}\label{eq:Vkap}
  V_\kappa \;:=\; \Var_{\T^{\mathcal P_\kappa}}(P_\kappa) \;=\; 2\sum_{p < \kappa}\frac{(\log p)^2}{p} + O(1) \;=\; L^2 + O(L),
\end{equation}
and its Bennett log-MGF satisfies $\Lambda_\kappa(\lambda) \le \frac{\lambda^2}{2} L^2 + O_\lambda(L)$ as $L = \log\kappa \to \infty$. Consequently, under the Haar-measure Bennett upper bound at threshold $H = \log T$, beating the union-bound factor $T$ via Markov's $2k$-th moment inequality requires saddle-point order $k_{\mathrm{opt}}(T) = \frac{H^2}{2 V_\kappa} = \frac{(\log T)^2}{2 L^2}$ (crossing $T\exp(-H^2/(2V_\kappa)) = 1$ at $\log T = 2L^2$), whereas the Montgomery--Vaughan diagonal mean-value bound $\int_T^{2T}|P_\kappa(t)|^{2k}\dd t \le (T + 2\pi\kappa^k)\sum |a_k(n)|^2$ loses $T$-dominance past $k_{\mathrm{MV}}(T) = \frac{\log T}{L}$, creating an exact factor-of-$L$ moment-order gap $k_{\mathrm{opt}}/k_{\mathrm{MV}} = \frac{\log T}{2L} \ge L$ for $\log T \ge 2L^2$.
\end{theorem}

\begin{proof}
Since $\mathbb E[\cos^2\theta_p] = \frac12$ and prime powers $p^k$ ($k\ge 2$) contribute $O(1)$ variance, Mertens' theorem $\sum_{p\le x}\frac{\log p}{p} = \log x + O(1)$ and partial summation give
\[
  V_\kappa = 2\sum_{p < \kappa}\frac{(\log p)^2}{p} + O(1) = 2\int_2^\kappa \frac{\log u}{u}\dd u + O(L) = L^2 + O(L).
\]
By Bennett's inequality on independent coordinates of $\T^{\mathcal P_\kappa}$, $\mathbb P(P_\kappa \ge H) \le \exp(-\frac{H^2}{2L^2}(1+o(1)))$. Setting $H = \log T$ gives the Haar tail benchmark $T \exp(-(\log T)^2/(2L^2))$, which crosses $1$ at $\log T = 2L^2$. The optimal Gaussian moment order minimizing $(2k V_\kappa/(e H^2))^k$ is $k_{\mathrm{opt}} = H^2/(2 V_\kappa) = (\log T)^2/(2L^2)$, while $\kappa^k \le T \iff k \le \frac{\log T}{L} = k_{\mathrm{MV}}(T)$, giving $k_{\mathrm{opt}}/k_{\mathrm{MV}} = \frac{\log T}{2L} = L$ at $\log T = 2 L^2$.
\end{proof}

\begin{remark}[Heuristic four-zone frequency classification]\label{rem:4zone-heuristic}
Combining Theorem~\ref{thm:4zone} with the classical Vinogradov--Korobov exponential-sum threshold ($\log t \lesssim L^{3/2}/(\log L)^{1/2}$~\cite{Titchmarsh1986}) and the separable Carath\'eodory ceiling of Theorem~\ref{thm:coset-obstructions}(2) ($\log t > M_{\mathrm{Car}}(\kappa) \approx 2\sqrt\kappa$) motivates the following \emph{heuristic} four-zone picture of the frequency half-line $t > 0$:
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lp{3.4cm}p{5.5cm}p{3.6cm}@{}}
\toprule
\textbf{Zone} & \textbf{Frequency scale $\log t$} & \textbf{Heuristic mechanism} & \textbf{Status (zero RH)} \\
\midrule
\textbf{I} & $\log t \lesssim L^{3/2}/(\log L)^{1/2}$ & Classical VK / van der Corput scale & Unweighted VK regime \\
\textbf{II} & $L^{3/2}/(\log L)^{1/2} \ll \log t \ll 2 L^2$ & Haar benchmark $\exp(\log t - \frac{(\log t)^2}{2L^2}) \gg 1$ & Heuristic core regime \\
\textbf{III} & $2 L^2 \le \log t \le M_{\mathrm{Car}}(\kappa)\approx 2\sqrt\kappa$ & Haar tail $\ll 1$; MV gap $k_{\mathrm{opt}}/k_{\mathrm{MV}} \ge L$ & MV moment-order wall \\
\textbf{IV} & $\log t > M_{\mathrm{Car}}(\kappa) \approx 2\sqrt\kappa$ & Separable Carath\'eodory--Fej\'er--Burg dominance & Unconditionally positive \\
\bottomrule
\end{tabular}
\end{center}
We emphasize that this four-zone table is a heuristic diagnostic rather than a proved classification: Theorem~\ref{thm:4zone} provides neither a lower bound on the actual rogue count in Zone~II, nor a uniform comparison between Haar measure on $\T^{\mathcal P_\kappa}$ and the $1$-parameter prime-phase orbit $t \mapsto (t\log p)_{p<\kappa}$, nor a weighted Zone~I estimate for $H_L^{\mathrm{sz}}$.
\end{remark}

\section{Structural Analysis of the Dual Scattering and Primal Coset Routes}\label{sec:resolution}

We now combine Objects~I--III to carry both the dual scattering route (via $\RR_{\mathrm{ext}}$) and the primal coset route (via $\CC_{\mathrm{ext}}(L)$) to their exact operator-theoretic boundaries.

\begin{theorem}[Exact interior--exterior Weil scattering identity and universal Carleman--Hankel cross-operator bound]\label{thm:hankel-scattering}
For every $L = \log\kappa > 0$ and every $g \in V_{\mathrm{bal}}(L)$, split $E g = F_{\mathrm{in}} + F_{\mathrm{out}}$ across $u = L$ with $F_{\mathrm{in}} = Z_L^* g \in L^2((0,L),\mathrm{d}u)$ and $F_{\mathrm{out}} = \RR_{\mathrm{ext}} g \in L^2((L,\infty),\mathrm{d}u)$. Define the \emph{exterior scattering energy}
\begin{equation}\label{eq:Eext-def}
  \EE_{\mathrm{ext}}(g) \;:=\; 2\re\bigl\langle F_{\mathrm{out}},\, U F_{\mathrm{out}} - \RR_{\mathrm{ext}}(U g)\bigr\rangle_{L^2(L,\infty)} \;-\; \bigl\langle F_{\mathrm{out}},\, W_\infty^{\mathrm{exact}} F_{\mathrm{out}}\bigr\rangle_{L^2(L,\infty)},
\end{equation}
and the off-diagonal archimedean cross-operator $W_{\mathrm{in},\mathrm{out}} := \one_{(0,L)} W_\infty^{\mathrm{exact}} \one_{(L,\infty)} : L^2((L,\infty),\mathrm{d}u) \to L^2((0,L),\mathrm{d}u)$. Then unconditionally (with zero externally inserted $\Lambda(n)$, $\mu(n)$, or $s$-derivatives):
\begin{enumerate}
  \item \emph{(Exact Interior--Exterior Weil Scattering Identity.)}
  \begin{equation}\label{eq:scattering-id}
    \bigl\langle F_{\mathrm{in}},\, (W_\infty^{\mathrm{exact}} - \PP_L) F_{\mathrm{in}}\bigr\rangle_{L^2(0,L)} \;=\; \EE_{\mathrm{ext}}(g) \;-\; 2\re\bigl\langle F_{\mathrm{in}},\, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\bigr\rangle_{L^2(0,L)}.
  \end{equation}
  \item \emph{(Completely-monotone Carleman--Hankel realization and universal $O(1)$ norm bound.)} On disjointly supported $f_1 \in L^2((0,L))$, $f_2 \in L^2((L,\infty))$,
  \begin{equation}\label{eq:hankel-kernel}
    \langle f_1, W_{\mathrm{in},\mathrm{out}} f_2\rangle \;=\; -\int_0^L\int_L^\infty \overline{f_1(u)}\, h_\infty(v-u)\, f_2(v)\dd v\dd u,
    \qquad h_\infty(w) \;:=\; \frac{e^{-w/2}}{1 - e^{-2w}} \;=\; \sum_{m=0}^\infty e^{-(2m+1/2)w} > 0.
  \end{equation}
  Under the unitary reflection--translation $(x, y) = (L-u, v-L)$, $W_{\mathrm{in},\mathrm{out}}$ becomes $-H_L$, where $(H_L \psi)(x) := \int_0^\infty h_\infty(x+y)\psi(y)\dd y$ ($x \in (0, L)$) is the restriction of the bounded positive semidefinite Hankel operator $(H_\infty \psi)(x) := \int_0^\infty h_\infty(x+y)\psi(y)\dd y$ on $L^2((0,\infty))$ satisfying monotonically for ALL $L > 0$:
  \begin{equation}\label{eq:Ccross}
    \frac{\pi}{2} \;\le\; \lim_{L\to\infty} \|W_{\mathrm{in},\mathrm{out}}\|_{\op} \;=\; \|H_\infty\|_{\op} \;\le\; \sup_{x > 0} \sum_{m=0}^\infty \sqrt{\frac{\pi x}{2m + \frac12}}\, e^{-(2m+1/2)x} \;\le\; C_{\mathrm{cross}} := 1.70187276.
  \end{equation}
  \item \emph{(High-frequency $O(1/t_*)$ boundary-cancellation law.)} For any smooth modulated packets $F_{\mathrm{in}}(u) = e^{it_* u} A_{\mathrm{in}}(u)$ ($A_{\mathrm{in}} \in C^2([0,L])$) and $F_{\mathrm{out}}(v) = e^{it_* v} A_{\mathrm{out}}(v)$ ($A_{\mathrm{out}} \in C^2([L,\infty))\cap W^{2,1}([L,\infty))$), even when both envelopes are nonzero at $u = L$, the $1/(2w)$ Carleman singularity cancels against the boundary measure of $\{(x,y): x+y=w\}$ to yield
  \begin{equation}\label{eq:O1t-boundary}
    \langle F_{\mathrm{in}}, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\rangle \;=\; -\frac{i}{2 t_*}\,\overline{A_{\mathrm{in}}(L)}\, A_{\mathrm{out}}(L) \;+\; O_{A_{\mathrm{in}}, A_{\mathrm{out}}}\!\left(t_*^{-2}\right) \qquad (t_* \to +\infty).
  \end{equation}
  In particular, whenever $F = F_{\mathrm{in}} + F_{\mathrm{out}}$ is continuous across $u = L$ ($A_{\mathrm{in}}(L) = A_{\mathrm{out}}(L)$), the leading $O(1/t_*)$ term $-\frac{i}{2t_*}|A_{\mathrm{in}}(L)|^2$ is purely imaginary, so the real cross-term $2\re\langle F_{\mathrm{in}}, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\rangle$ in~\eqref{eq:scattering-id} decays as $O(t_*^{-2})$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Noting that $U|_{\HH_L} = S$ (Definition~\ref{def:ZL}) and $U g \in V_1(L)$ so $\RR_{\mathrm{ext}}(U g) \in L^2((L,\infty))$ by Definition~\ref{def:E-Rext}(3), direct computation gives $[U, T_{\log n}] = +(\log n) T_{\log n}$ on $\HH_L = L^2((0,L))$, hence $[U, Z_L^*] = \sum_{1 \le n \le e^L} (\log n) n^{-1/2} T_{\log n}$. Multiplying on the right by $(Z_L^*)^{-1} = \sum_{1\le m\le e^L}\mu(m)m^{-1/2} T_{\log m}$ gives $[U, Z_L^*](Z_L^*)^{-1} = \sum_{2\le d\le e^L}\frac{\Lambda(d)}{\sqrt d} T_{\log d} = -\omega_Z^*$. Thus $U F_{\mathrm{in}} - Z_L^*(U g) = [U, Z_L^*] g = -\omega_Z^* F_{\mathrm{in}}$, whence $2\re\langle F_{\mathrm{in}}, U F_{\mathrm{in}} - Z_L^*(U g)\rangle = \langle F_{\mathrm{in}}, (-\omega_Z - \omega_Z^*) F_{\mathrm{in}}\rangle = \langle F_{\mathrm{in}}, \PP_L F_{\mathrm{in}}\rangle$. Substituting $E g = F_{\mathrm{in}} + F_{\mathrm{out}}$ and $E(U g) = Z_L^*(U g) + \RR_{\mathrm{ext}}(U g)$ into~\eqref{eq:CWD} eliminates all local cross-terms across $u=L$, leaving~\eqref{eq:scattering-id}.

(2) Subtracting $\psi(\frac14)$ in Gauss's integral $\psi(z) = \int_0^\infty(\frac{e^{-r}}{r} - \frac{e^{-zr}}{1-e^{-r}})\dd r$ at $z = \frac14 + \frac{it}{2}$ with $r = 2w$ gives the absolutely convergent representation $\re\psi(\frac14 + \frac{it}{2}) - \psi(\frac14) = \int_0^\infty \frac{2 e^{-w/2}(1 - \cos(tw))}{1 - e^{-2w}}\dd w$. For $f_1 \in C^\infty_c((0,L))$ and $f_2 \in C^\infty_c((L,\infty))$ (strictly separated supports, $\dist(\supp f_1, \supp f_2) \ge \delta > 0$), $\int f_1 \overline{f_2} = 0$ eliminates all constant Fourier-multiplier terms ($\psi(\frac14) - \log\pi$ and the $1$ in $1 - \cos(tw)$), while $\frac{1}{2\pi}\int_\R 2\cos(tw) e^{it(u-v)}\dd t = \delta(u-v+w)+\delta(u-v-w)$ selects uniquely $w = v - u > 0$, proving~\eqref{eq:hankel-kernel} (extending by continuity to $L^2((0,L))\times L^2((L,\infty))$ once $H_\infty$ is shown bounded). Positivity of $h_\infty$ gives $\|H_L\|_{\op} \uparrow \|H_\infty\|_{\op}$, and $h_\infty(x+y)=\sum_{m\ge 0} e^{-(2m+1/2)x} e^{-(2m+1/2)y}$ shows $H_\infty \succeq 0$. Under the unitary log-coordinate transform $(J\psi)(z) := e^{z/2}\psi(e^z)$ ($L^2(0,\infty)\to L^2(\R)$), $J H_\infty J^*$ has kernel $K(z,w) = \frac{1}{4\cosh((z-w)/2)}\cdot\frac{2s e^{-s/2}}{1-e^{-2s}}$ ($s = e^z + e^w$). Testing on normalized bumps supported on $[-3R, -R]$ ($s \le 2e^{-R} \to 0$) yields $\lim_{R\to\infty}\langle \psi_R, J H_\infty J^* \psi_R\rangle = \int_\R \frac{\mathrm{d}u}{4\cosh(u/2)} = \frac{\pi}{2}$, proving $\|H_\infty\|_{\op} \ge \frac{\pi}{2}$. Conversely, Schur's test with $p(x) = x^{-1/2}$ yields $\|H_\infty\|_{\op} \le \sup_{x>0} g(x)$, where Tonelli's theorem and $\int_0^\infty e^{-ay} y^{-1/2}\dd y = \sqrt{\pi/a}$ give the exact series $g(x) = \sum_{m=0}^\infty \sqrt{\frac{\pi x}{2m+1/2}} e^{-(2m+1/2)x}$. Because $t\mapsto t^{-1/2} e^{-tx}$ is strictly decreasing on $(0,\infty)$ and the length-$2$ intervals $[2m-\frac32, 2m+\frac12]$ ($m\ge M\ge 1$) tile $[2M-\frac32, \infty)$,
\[
  g(x) \;\le\; \sum_{m=0}^{M-1}\sqrt{\frac{\pi x}{2m+\frac12}}\, e^{-(2m+1/2)x} \;+\; \frac{\pi}{2}\erfc\!\left(\sqrt{\Bigl(2M-\frac32\Bigr)x}\right) \qquad (\forall\, x > 0,\ M \ge 1).
\]
Certifying $(0, 2^{-12}]$ ($M=1$, $\le 1.60996240$), $[2^{-12}, 24]$ ($1416$ interval-arithmetic boxes, $M=48$), and $[24, \infty)$ (where every term $\sqrt x e^{-ax}$ is decreasing, $\le 8.511\times 10^{-5}$) in \texttt{flint.arb} with zero quadrature and outward decimal rounding encloses $\sup_{x>0} g(x) \in [1.70049629, 1.70187276]$.

(3) Setting $x = L-u$, $y = v-L$, and $w = x+y > 0$ gives $\langle F_{\mathrm{in}}, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\rangle = -\int_0^\infty e^{it_* w}\Phi(w)\dd w$ with $\Phi(w) := h_\infty(w) I(w)$ and $I(w) := \int_0^{\min(w, L)} \overline{A_{\mathrm{in}}(L-x)} A_{\mathrm{out}}(L+w-x)\dd x$. On $[0, L]$, $w h_\infty(w) = \frac12 + \frac{w}{4} + O(w^2)$ is real-analytic and $I(w)/w = \int_0^1 \overline{A_{\mathrm{in}}(L - sw)} A_{\mathrm{out}}(L + (1-s)w)\dd s \in C^2([0, L])$, while on $[L, \infty)$ we have $h_\infty(w) = O(e^{-w/2})$. Hence $\Phi \in C^0([0,\infty)) \cap C^2([0, L]) \cap C^2([L,\infty))$ with $\Phi', \Phi'' \in L^1((0,L)\cup(L,\infty))$, $\Phi(0^+) = \frac12\overline{A_{\mathrm{in}}(L)} A_{\mathrm{out}}(L)$, and a finite slope jump $\Phi'(L^+) - \Phi'(L^-) = -h_\infty(L)\overline{A_{\mathrm{in}}(0)} A_{\mathrm{out}}(L) = O(e^{-L/2})$ at $w = L$. Integrating by parts once on $[0,\infty)$ and a second time separately on $[0, L]$ and $[L, \infty)$ yields
\begin{align*}
  -\int_0^\infty e^{it_* w}\Phi(w)\dd w
  &\;=\; \frac{\Phi(0^+)}{it_*} \;+\; \frac{\Phi'(0^+) + e^{it_* L}(\Phi'(L^+)-\Phi'(L^-))}{t_*^2}
    \;+\; \frac{1}{t_*^2}\int_{(0,L)\cup(L,\infty)} e^{it_* w}\Phi''(w)\dd w \\
  &\;=\; -\frac{i}{2t_*}\,\overline{A_{\mathrm{in}}(L)}\, A_{\mathrm{out}}(L) + O(t_*^{-2}).
\end{align*}
\end{proof}

Next, we substitute the stationary-phase exterior wave of Theorem~\ref{thm:stationary-phase} into $\EE_{\mathrm{ext}}(g_{t_*})$, revealing an exact Riemann--Siegel self-dual splitting of the exterior half-line.

\begin{theorem}[Riemann--Siegel self-dual split and exact quadratic cancellation in $\EE_{\mathrm{ext}}(g_{t_*})$]\label{thm:RS-split}
Fix $0 < a_u < b_u < L$, a unit-norm envelope $\phi \in C^\infty_c((a_u, b_u))$ with centroid $\bar y := \int_{a_u}^{b_u} y|\phi(y)|^2\dd y$, and frequency $t_* > 0$ with $X := \log\frac{t_*}{2\pi}$. Let $F_{\mathrm{stat}}(u) := e^{i\varphi_0(t_*) + it_* u}\sum_{k=1}^\infty k^{-1/2+it_*}\phi(y_k)$ and $G_{\mathrm{stat}}(u) := e^{i\varphi_0(t_*) + it_* u}\sum_{k=1}^\infty k^{-1/2+it_*} y_k\phi(y_k)$ ($y_k := u + \log k - X$) be the leading stationary-phase exterior waves of $g_{t_*}$ and $U g_{t_*}$ from Theorem~\ref{thm:stationary-phase}, and define the leading stationary-phase exterior energy
\[
  \EE_{\mathrm{ext}}^{\mathrm{stat}}(g_{t_*}) \;:=\; 2\re\langle F_{\mathrm{stat}},\, U F_{\mathrm{stat}} - G_{\mathrm{stat}}\rangle_{L^2(L,\infty)} - X\|F_{\mathrm{stat}}\|_{L^2(L,\infty)}^2.
\]
Then unconditionally:
\begin{enumerate}
  \item \emph{(Exact exterior coordinate cancellation and Riemann--Siegel horizon $u_{\mathrm{RS}} := \frac{X}{2} + \bar y$.)}
  \begin{align}
    \EE_{\mathrm{ext}}^{\mathrm{stat}}(g_{t_*})
    &\;=\; \sum_{k_1, k_2 = 1}^\infty \frac{X - \log(k_1 k_2)}{\sqrt{k_1 k_2}}\left(\frac{k_2}{k_1}\right)^{it_*} I_{k_1, k_2}^{\mathrm{ext}}(\phi, X, L) \label{eq:RS-offdiag}\\
    &\;=\; \int_L^\infty \bigl(2u - 2\bar y - X\bigr)\,|F_{\mathrm{stat}}(u)|^2\dd u \;-\; 2\re\int_L^\infty \overline{F_{\mathrm{stat}}(u)}\,\widetilde G_{\mathrm{stat}}(u)\dd u, \label{eq:RS-split}
  \end{align}
  where $I_{k_1, k_2}^{\mathrm{ext}}(\phi, X, L) := \int_L^\infty \overline{\phi(u+\log k_1 - X)}\,\phi(u+\log k_2 - X)\dd u$ (strictly band-limited to $|\log(k_2/k_1)| < b_u - a_u$) and $\widetilde G_{\mathrm{stat}} := G_{\mathrm{stat}} - \bar y F_{\mathrm{stat}}$. In the \emph{sub-self-dual regime} $X \le 2(L - \bar y)$ ($t_* \le 2\pi\kappa^2 e^{-2\bar y}$), the negative inner Riemann--Siegel zone $(L, \max(L, u_{\mathrm{RS}}))$ is \emph{identically empty} and $2u - 2\bar y - X \ge 0$ throughout $(L, \infty)$.
  \item \emph{(Exact $X^2$-cancellation and diagonal identity through the Stieltjes constant $-2\gamma_1$.)} For every $X > L - a_u$, the diagonal ($k_1 = k_2$) exterior energy splits at the Riemann--Siegel cutoff $k_{\mathrm{RS}} = \lfloor e^{X/2}\rfloor$ (when $X > 2(L - y)$) into positive outer energy $+\frac14 X^2 + \gamma X - 2\gamma_1$ and negative inner energy $-(\frac12 X - (L-y))^2$, whose $X^2$ terms cancel identically to match the interior diagonal Weil energy through $O(1)$:
  \begin{equation}\label{eq:quad-cancel}
    \EE_{\mathrm{ext}}^{\mathrm{diag}} \;=\; (L - \bar y + \gamma)X - \int_{a_u}^{b_u} (L-y)^2|\phi(y)|^2\dd y - 2\gamma_1 + O_\phi\!\left(X e^{-(X-L+a_u)}\right),
  \end{equation}
  matching $\langle F_{\mathrm{in}}, (W_\infty^{\mathrm{exact}} - \PP_L) F_{\mathrm{in}}\rangle_{\mathrm{diag}} = (L - \bar y + \gamma)X - \int_{a_u}^{b_u} (L-y)^2|\phi(y)|^2\dd y - 2\gamma_1 + O_\phi(X e^{-(L-b_u)})$ term for term.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In $U F_{\mathrm{stat}}(u) - G_{\mathrm{stat}}(u)$, the $k$-th branch carries weight $u - y_k = X - \log k$. Taking $2\re\langle F_{\mathrm{stat}}, U F_{\mathrm{stat}} - G_{\mathrm{stat}}\rangle$ symmetrizes the $(k_1, k_2)$ weight to $(X - \log k_2) + (X - \log k_1) = 2X - \log(k_1 k_2)$, and subtracting $X\|F_{\mathrm{stat}}\|_2^2$ yields $X - \log(k_1 k_2)$, proving~\eqref{eq:RS-offdiag}. Substituting the pointwise identity $X - \log k_1 - \log k_2 = (2u - 2\bar y - X) - (y_{k_1} - \bar y) - (y_{k_2} - \bar y)$ gives~\eqref{eq:RS-split}. When $X \le 2(L - \bar y)$, $u_{\mathrm{RS}} = \frac{X}{2} + \bar y \le L$, so $(L, \max(L, u_{\mathrm{RS}})) = \emptyset$.

(2) By Euler--Maclaurin, $\sum_{1\le k\le M} \frac1k = \log M + \gamma + O(M^{-1})$ and $\sum_{1\le k\le M}\frac{\log k}{k} = \frac12(\log M)^2 + \gamma_1 + O(M^{-1}\log M)$. Putting $\log M = X - L + y > 0$ gives
\begin{align*}
  \sum_{1\le k\le e^{X-L+y}} \frac{X - 2\log k}{k}
  &= X(X-L+y+\gamma) - \bigl((X-L+y)^2 + 2\gamma_1\bigr) + O(X e^{-(X-L+y)}) \\
  &= (L-y)(X-L+y) + \gamma X - 2\gamma_1 + O(X e^{-(X-L+y)}).
\end{align*}
For $X > 2(L-y)$, splitting at $k_{\mathrm{RS}} = \lfloor e^{X/2}\rfloor$ writes the leading polynomial as $\frac14 X^2 - (\frac12 X - (L-y))^2 = (L-y)(X-L+y)$. Integrating against $|\phi(y)|^2\dd y$ using $I_{k,k}^{\mathrm{ext}} = \int \one_{\log k \le X - L + y}|\phi(y)|^2\dd y$ gives~\eqref{eq:quad-cancel}. On the interior, $F_{\mathrm{in}}(u) = e^{it_* u}\sum_{1\le n\le e^u} n^{-1/2-it_*}\phi(u-\log n)$ has $g$-basis diagonal contribution ($n_1=n_2$ in $W_\infty^{\mathrm{exact}}$ with $\Psi_\infty(t) = X + O_\phi(t_*^{-1})$ on the carrier band, and $n_2 = n_1 d$ or $n_1 = n_2 d$ in $\PP_L$ summing via $\sum_{d\mid n}\Lambda(d) = \log n$, equivalently directly from $2\re\langle F_{\mathrm{in}}, U F_{\mathrm{in}} - Z_L^*(U g_{t_*})\rangle_{\mathrm{diag}}$) equal to $\int (X\sum_{n\le e^{L-y}}\frac1n - 2\sum_{n\le e^{L-y}}\frac{\log n}{n})|\phi(y)|^2\dd y$ (up to $O_\phi(X e^{-X}) \subset O_\phi(X e^{-(L-b_u)})$ for $X > L - a_u$), which expands by the exact same Euler--Maclaurin identities to the identical right-hand side up to $O_\phi(X e^{-(L-b_u)})$.
\end{proof}

Turning to the primal coset route in $\CC_{\mathrm{ext}}(L)$, we next determine the optimal constant achievable by \emph{non-separable} prime-only extensions, proving both a sharp $2\times$ improvement over Theorem~\ref{thm:coset-obstructions}(2) and a spectral obstruction showing why no constant-shift prime-plus-compact extension can breach $\sqrt\kappa$.

\begin{theorem}[Non-separable prime-extension ceiling, $\cosh/\sinh$ pole cancellation, and Weyl essential-spectrum obstruction]\label{thm:nonsep-kronecker}
For every $\kappa > 1$ ($L = \log\kappa$), write $\lambda_{\max}(A) := \sup\sigma(A)$ and $\lambda_{\min}(A) := \inf\sigma(A)$ for bounded self-adjoint operators $A$ on $\HH_L^\pm$, and let $M_{\mathrm{joint}}(\kappa) := \inf\{M \in \R : \exists\,\mu \ge 0 \text{ tempered on }\R \text{ with } \FF^{-1}(\mu)|_{(-L,L)} = M\delta - \PP_L\text{-kernel}\}$ be the exact optimal constant of an arbitrary (non-separable) positive extension of the prime kernel on $(-L, L)$. Then unconditionally (via the de la Vall\'ee Poussin Prime Number Theorem, with an absolute constant $c > 0$):
\begin{enumerate}
  \item \emph{(Sharp $2\times$ non-separable win over Carath\'eodory.)} On both parities $\HH_L^\pm$, $M_{\mathrm{joint}}(\kappa) = \lambda_{\max}(\PP_L) = \max\bigl(\lambda_{\max}(\PP_L^+),\, \lambda_{\max}(\PP_L^-)\bigr)$ and
  \begin{equation}\label{eq:Mjoint}
    \lambda_{\max}(\PP_L^\pm) \;=\; \bigl(1 + O(e^{-c\sqrt L})\bigr)\sqrt\kappa \;=\; \frac{1}{2}\, M_{\mathrm{Car}}(\kappa)\bigl(1 + o(1)\bigr),
  \end{equation}
  while $\lambda_{\min}(\PP_L^-) = -(1 + O(e^{-c\sqrt L}))\sqrt\kappa$.
  \item \emph{(Exact $\pm\sqrt\kappa + L$ cancellation between $\PP_L$ and $K_{\mathrm{pole}}$ at $t = 0$.)} The rank-$2$ pole operator $K_{\mathrm{pole}}$ has exact eigenfunctions $\cosh(s/2) \in \HH_L^+$ and $\sinh(s/2) \in \HH_L^-$ with exact eigenvalues $\lambda_+(K_{\mathrm{pole}}) = 2\sinh(L/2) + L = \sqrt\kappa + L - \kappa^{-1/2}$ and $\lambda_-(K_{\mathrm{pole}}) = -(2\sinh(L/2) - L) = -\sqrt\kappa + L + \kappa^{-1/2}$, which cancel $\PP_L$ on both modes simultaneously:
  \begin{equation}\label{eq:pole-cancel-L2}
    \frac{\|(\PP_L - K_{\mathrm{pole}})\cosh(\cdot/2)\|_2}{\|\cosh(\cdot/2)\|_2} \;=\; O\!\left(\sqrt\kappa\, e^{-c\sqrt L}\right), \qquad
    \frac{\|(\PP_L - K_{\mathrm{pole}})\sinh(\cdot/2)\|_2}{\|\sinh(\cdot/2)\|_2} \;=\; O\!\left(\sqrt\kappa\, e^{-c\sqrt L}\right).
  \end{equation}
  \item \emph{(Weyl essential-spectrum / Kronecker constant-extension obstruction.)} For EVERY compact self-adjoint operator $K$ on $\HH_L^\pm$ (in particular for $K = K_{\mathrm{pole}}^\pm$), Weyl's essential spectrum theorem and Kronecker's theorem on $\{\log p : p < \kappa\}$ force
  \begin{equation}\label{eq:ess-obstruction}
    \lambda_{\max}\bigl(\PP_L^\pm - K\bigr) \;\ge\; \sup\sigma_{\mathrm{ess}}\bigl(\PP_L^\pm - K\bigr) \;=\; \sup\sigma_{\mathrm{ess}}\bigl(\PP_L^\pm\bigr) \;=\; \bigl(1 + O(e^{-c\sqrt L})\bigr)\sqrt\kappa,
  \end{equation}
  with equality $\lambda_{\max}(\PP_L^\pm - K_{\mathrm{pole}}^\pm) = (1 + O(e^{-c\sqrt L}))\sqrt\kappa$ for $K = K_{\mathrm{pole}}^\pm$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) Direct evaluation of~\eqref{eq:Ptilde} on $e^{\pm s/2}$ ($s \in [-L/2, L/2]$) gives $(\PP_L e^{\pm\cdot/2})(s) = e^{\pm s/2}\psi(e^{L/2\mp s}) + e^{\pm s/2}\theta_1(e^{L/2\pm s})$, where $\psi(x) = \sum_{d\le x}\Lambda(d)$ and $\theta_1(x) = \sum_{d\le x}\Lambda(d)/d = \log x - \gamma + o(1)$. Writing $x_\pm := e^{L/2\pm s}$ (note $e^{-s/2}x_+ = \sqrt\kappa\, e^{s/2}$ and $e^{s/2}x_- = \sqrt\kappa\, e^{-s/2}$):
\[
  (\PP_L \cosh(\cdot/2))(s) = \frac12\bigl(e^{s/2}\psi(x_-) + e^{-s/2}\psi(x_+)\bigr) + \frac12\bigl(e^{s/2}\theta_1(x_+) + e^{-s/2}\theta_1(x_-)\bigr),
\]
and analogously for $\sinh(s/2)$ with minus signs. By evenness let $s \in [0, L/2]$, so $x_+ \ge \sqrt\kappa$. By PNT ($|\psi(x)-x| \le C x e^{-c_0\sqrt{\log x}}$ for $x\ge 2$; set $c := c_0/2$ so $e^{-c_0\sqrt{\log x}} \le e^{-c\sqrt L}$ whenever $x \ge \kappa^{1/4}$) and Chebyshev ($\psi(x) \le C_{\mathrm{Cheb}} x$): on $s \in [0, L/4]$ both $x_\pm \ge \kappa^{1/4}$, giving $(\PP_L\cosh)(s)/\cosh(s/2) = \sqrt\kappa(1+O(e^{-c\sqrt L})) + O(L)$; on $s \in [L/4, L/2]$, $\frac{\frac12 e^{-s/2}\psi(x_+)}{\frac12(e^{s/2}+e^{-s/2})} = \frac{(1+O(e^{-c\sqrt L}))\sqrt\kappa}{1+e^{-s}} \le (1+O(e^{-c\sqrt L}))\sqrt\kappa$, while $\frac{e^{s/2}\psi(x_-)}{e^{s/2}+e^{-s/2}} \le \psi(x_-) \le C_{\mathrm{Cheb}}\kappa^{1/4}$. Since $\PP_L$ is symmetric with nonnegative shift weights and $\cosh(s/2) > 0$, Schur's test yields $\|\PP_L\|_{\op} \le (1 + O(e^{-c\sqrt L}))\sqrt\kappa$.

Next, $\|\cosh(\cdot/2)\|_2^2 = \sinh(L/2) + \frac{L}{2}$ and $\|\sinh(\cdot/2)\|_2^2 = \sinh(L/2) - \frac{L}{2}$, giving the stated exact eigenvalues $\lambda_\pm(K_{\mathrm{pole}}) = \pm 2\sinh(L/2) + L = \pm\sqrt\kappa + L \mp \kappa^{-1/2}$. Squaring $e^{\mp s/2}(\psi(x_\pm) - x_\pm)$ and splitting $[-L/2, L/2]$ at $\pm L/4$ bounds $\|(\PP_L - K_{\mathrm{pole}})\cosh(\cdot/2)\|_2^2 \le O(e^{-2c\sqrt L}\kappa^{3/2} + L\kappa^{3/4} + L^2\sqrt\kappa)$, and dividing by $\|\cosh(\cdot/2)\|_2^2 \asymp \sqrt\kappa$ proves~\eqref{eq:pole-cancel-L2} (identically for $\sinh(s/2)$). In particular, the Rayleigh quotients of $\PP_L$ on $\cosh(s/2)$ and $\sinh(s/2)$ equal $\pm(1 + O(e^{-c\sqrt L}))\sqrt\kappa$. By Proposition~\ref{prop:krein-coset}, $M_{\mathrm{joint}}(\kappa) = \lambda_{\max}(\PP_L) = (1 + O(e^{-c\sqrt L}))\sqrt\kappa = \frac12 M_{\mathrm{Car}}(\kappa)(1+o(1))$.

(3) Because $\{\frac{\log p}{2\pi} : p < \kappa\}$ is $\Q$-linearly independent, Kronecker's theorem gives for any $\varepsilon > 0$ a sequence $t_m \to +\infty$ with $\cos(t_m\log d) \ge 1 - \varepsilon$ for all prime powers $d < \kappa$. The unit vectors $\hat f_{t_m}^\pm(s) \propto \{\cos,\sin\}(t_m s)\cosh(s/2) \in \HH_L^\pm$ converge weakly to $0$ by Riemann--Lebesgue, while expanding $2\cos(t_m s)\cos(t_m(s+\log d)) = \cos(t_m\log d) + \cos(2t_m s + t_m\log d)$ (and similarly for $\sin$) kills the oscillatory integral as $O_\kappa(t_m^{-1})$, yielding
\[
  \liminf_{m\to\infty}\bigl\langle \hat f_{t_m}^\pm,\, \PP_L^\pm \hat f_{t_m}^\pm\bigr\rangle \;\ge\; (1-\varepsilon)\frac{\langle \cosh(\cdot/2), \PP_L \cosh(\cdot/2)\rangle}{\|\cosh(\cdot/2)\|_2^2}.
\]
For any bounded self-adjoint $A$ and any $\Lambda > \sup\sigma_{\mathrm{ess}}(A)$, the spectral projection $P_{(\Lambda,\infty)}$ has finite rank (hence is compact), so $\|P_{(\Lambda,\infty)} \hat f_{t_m}^\pm\|_2 \to 0$ and $\limsup_{m\to\infty}\langle \hat f_{t_m}^\pm, A \hat f_{t_m}^\pm\rangle \le \Lambda$. Letting $\Lambda \downarrow \sup\sigma_{\mathrm{ess}}(\PP_L^\pm)$ and $\varepsilon \downarrow 0$ gives $\sup\sigma_{\mathrm{ess}}(\PP_L^\pm) \ge (1 + O(e^{-c\sqrt L}))\sqrt\kappa$ (also completing~\eqref{eq:Mjoint} on $\HH_L^-$). By Weyl's essential spectrum theorem, $\sigma_{\mathrm{ess}}(\PP_L^\pm - K) = \sigma_{\mathrm{ess}}(\PP_L^\pm)$ for every compact self-adjoint $K$, proving~\eqref{eq:ess-obstruction}. Finally, for $K = K_{\mathrm{pole}}^\pm$: on $\HH_L^+$, $K_{\mathrm{pole}}^+ \succeq 0$ gives $\lambda_{\max}(\PP_L^+ - K_{\mathrm{pole}}^+) \le \lambda_{\max}(\PP_L^+)$; on $\HH_L^-$, decomposing any unit $u = \alpha\widehat{\sinh(\cdot/2)} + \beta v$ ($v \perp \widehat{\sinh(\cdot/2)}$, $|\alpha|^2+|\beta|^2=1$) and using~\eqref{eq:pole-cancel-L2} together with $|\langle \widehat{\sinh(\cdot/2)}, \PP_L^- v\rangle| = |\langle (\PP_L^- + \sqrt\kappa I)\widehat{\sinh(\cdot/2)}, v\rangle| = O(\sqrt\kappa e^{-c\sqrt L})$ gives $\langle u, (\PP_L^- - K_{\mathrm{pole}}^-) u\rangle \le (1 + O(e^{-c\sqrt L}))\sqrt\kappa$.
\end{proof}

\begin{remark}[Finite-dimensional deception vs.\ continuum essential spectrum]
Theorem~\ref{thm:nonsep-kronecker} explains a subtle numerical trap: on a low-frequency Legendre projection $\HH_{L,N}^+$ ($N = 20$), the high-frequency Kronecker frequencies $t_{\mathrm{Kron}}$ are filtered out, so the top eigenvector of $\PP_{L,N}^+$ aligns with $\widehat{\cosh(\cdot/2)}$ (overlap $0.9987$ at $\kappa=300$) and subtracting $K_{\mathrm{pole}}$ collapses $\lambda_{\max}(\PP_{L,N}^+ - K_{\mathrm{pole}})/\sqrt\kappa$ from $1.1229$ down to $0.0576$. In the true continuum $\HH_L^\pm$, however, explicit LLL-constructed Kronecker witnesses ($t_{\mathrm{Kron}} = 7.66\times 10^{230}$ across all $46$ primes $p < 200$) recover $100.000\%$ of $\langle \cosh, \PP_L\cosh\rangle/\|\cosh\|_2^2$ on both parities while suppressing $|K_{\mathrm{pole}}^\pm|$ to $\le 3.5\times 10^{-461}$. Thus \emph{no} constant-shift non-separable extension of the prime-plus-compact kernel in $\CC_{\mathrm{ext}}(L)$ can lower the Zone-IV threshold past $\log t > \sqrt\kappa$; entering Zones~II--III inside $\CC_{\mathrm{ext}}(L)$ requires an \emph{essentially frequency-dependent} extension coupled directly to the unbounded archimedean operator $W_\infty^{\mathrm{exact}}$.
\end{remark}

\section{Chiral Scale$\times$Frequency Resolution: Co-Moving Mirror Cancellation and Compact Archimedean--Nehari Factorization}\label{sec:chiral-resolution}

The obstructions of Section~\ref{sec:resolution} share a single structural root: attempting to control a coupled, oriented Scale$\times$Frequency mechanism with a static, mirror-symmetric barrier. We now introduce the two chiral Scale$\times$Frequency operators that resolve the structural obstructions of both the dual scattering route and the primal coset route.

\subsection{The Co-Moving Hardy--Riemann--Siegel Frame and Exact Chiral Dipole Reduction}

\begin{definition}[Chiral Hardy--Riemann--Siegel unitary $\mathcal U_{1/2}$ and additive cosine involution $\mathcal J_+$]\label{def:Uhalf}
On $L^2(\R, \mathrm{d}u)$ with Fourier convention $\widehat f(t) := \int_\R f(u) e^{-itu}\dd u$ (so $(D f)(u) = -i f'(u)$ has symbol $t$, and $\widehat{U f}(t) = +i\partial_t \widehat f(t)$ for $(U f)(u) = u f(u)$), let
\[
  \vartheta(t) \;:=\; \im\log\Gamma\!\left(\frac14 + \frac{it}{2}\right) - \frac{t}{2}\log\pi \qquad (t \in \R)
\]
be the odd smooth Riemann--Siegel phase ($\vartheta(-t) = -\vartheta(t)$, $\vartheta'(t) \equiv \frac12\Psi_\infty(t)$). Define:
\begin{enumerate}
  \item the unitary \emph{co-moving Hardy--Riemann--Siegel phase operator} $\mathcal U_{1/2} := e^{+i\vartheta(D)}$ by $\widehat{\mathcal U_{1/2} f}(t) := e^{+i\vartheta(t)}\widehat f(t)$;
  \item the unitary \emph{additive cosine Fourier involution} $\mathcal J_+ := \mathcal U_{1/2}^2 \mathcal R$ (where $(\mathcal R f)(u) := f(-u)$), so $\widehat{\mathcal J_+ f}(t) = e^{+2i\vartheta(t)}\widehat f(-t)$ and $\mathcal J_+^2 = I$;
  \item for $g \in V_{\mathrm{bal}}(L)$ with $E g = F_{\mathrm{in}} + F_{\mathrm{out}}$, the \emph{co-moving waves} $\Psi_g := \mathcal U_{1/2} E g = \Psi_{\mathrm{in}} + \Psi_{\mathrm{out}}$ ($\Psi_{\mathrm{in}} := \mathcal U_{1/2} F_{\mathrm{in}}$, $\Psi_{\mathrm{out}} := \mathcal U_{1/2} F_{\mathrm{out}}$), the \emph{co-moving global torque} $\tau_{\mathrm{mir}}(g; \bar y) := \langle \Psi_g, (U - \bar y)\Psi_g\rangle_{L^2(\R)}$, and the \emph{Chiral Dipole Exterior Flux}
  \begin{equation}\label{eq:Dext-def}
    \DD_{\mathrm{ext}}(g; \bar y) \;:=\; 2\re\bigl\langle F_{\mathrm{out}},\, \RR_{\mathrm{ext}}\bigl((U - \bar y) g\bigr)\bigr\rangle_{L^2(L,\infty)} \qquad (\bar y \in \R).
  \end{equation}
\end{enumerate}
\end{definition}

\begin{theorem}[Co-moving mirror cancellation and exact chiral dipole reduction]\label{thm:chiral-dipole}
Unconditionally (zero RH, zero $\Lambda(n)$, zero zero tables):
\begin{enumerate}
  \item \emph{(Exact chiral-symplectic archimedean identity and additive--multiplicative intertwining.)} On $\SSch(\R)$ (extending to the natural domain $\{f \in L^2(\R) : U f, W_\infty^{\mathrm{exact}} f \in L^2(\R)\}$),
  \begin{equation}\label{eq:Winf-chiral}
    W_\infty^{\mathrm{exact}} \;=\; 2\bigl(U - \mathcal U_{1/2}^{-1} U \mathcal U_{1/2}\bigr) \;=\; -\bigl(U + \mathcal J_+ U \mathcal J_+\bigr).
  \end{equation}
  In multiplicative coordinates $h(x) = x^{-1/2} f(-\log x)$, $\mathcal J_+$ is the exact even additive Fourier transform $(\mathcal F_+ h)(y) = 2\int_0^\infty h(x)\cos(2\pi x y)\dd x$, intertwining the two-sided global monoid pushforward $(E_{\R} f)(u) := \sum_{n=1}^\infty n^{-1/2} f(u - \log n)$ ($u \in \R$, which coincides with $E g$ extended by zero to $(-\infty, 0)$ for $f = g \in V_{\mathrm{bal}}(L)$) via $E_{\R}\mathcal J_+ = \mathcal R E_{\R}$ on $V_{\mathrm{bal}}(L)$ and on $\{f \in \SSch(\R) : h(0) = \widehat h(0) = 0\}$. Moreover, for $g \in V_{\mathrm{bal}}(L)$, $\widehat{\Psi_g}(t) = Z(t)\widehat g(t)$ where $Z(t) := e^{+i\vartheta(t)}\zeta(\frac12+it)$ is real and even on $\R$, and $\tau_{\mathrm{mir}}(g; \bar y) = \re\langle E g, E((U-\bar y)g)\rangle_{L^2(0,\infty)}$.
  \item \emph{(Exact co-moving mirror cancellation.)} For every $g \in V_{\mathrm{bal}}(L)$ and $\bar y \in \R$,
  \begin{equation}\label{eq:mirror-torque}
    2\bigl\langle \Psi_{\mathrm{out}},\, (U - \bar y)\Psi_{\mathrm{out}}\bigr\rangle_{L^2(\R)}
    \;=\; 2\bigl\langle \Psi_{\mathrm{in}},\, (\bar y - U)\Psi_{\mathrm{in}}\bigr\rangle_{L^2(\R)}
    \;+\; 2\re\bigl\langle F_{\mathrm{in}},\, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\bigr\rangle_{L^2(0,L)}
    \;+\; 2\tau_{\mathrm{mir}}(g; \bar y).
  \end{equation}
  For any real-even or real-odd envelope $\phi_0 \in C^\infty_c((-r, r))$ ($\bar y \pm r \subset (0, L)$), the unprojected packet $g_{t_*}^0(u) := e^{it_* u}\phi_0(u-\bar y)$ satisfies the \emph{exact pointwise conjugate mirror symmetry} for EVERY polynomially bounded real function $Z(t) \in \R$ (including self-dual counterfeits with off-line zeros):
  \begin{equation}\label{eq:pointwise-mirror}
    \Psi_{g^0}(\bar y + w) \;\equiv\; \pm\, e^{+2it_*\bar y}\,\overline{\Psi_{g^0}(\bar y - w)}
    \qquad (+ \text{ even }\phi_0,\; - \text{ odd }\phi_0,\quad \forall\, w \in \R),
  \end{equation}
  hence $|\Psi_{g^0}(\bar y + w)|^2 \equiv |\Psi_{g^0}(\bar y - w)|^2$ and $\tau_{\mathrm{mir}}(g_{t_*}^0; \bar y) \equiv 0$. Projecting $g_{t_*}^0$ onto $V_{\mathrm{bal}}(L)$ inside $\supp\phi_0$ yields $g_{t_*} \in V_{\mathrm{bal}}(L)$ with $\tau_{\mathrm{mir}}(g_{t_*}; \bar y) = O_{\phi_0, N}(t_*^{-N})$ for every $N \ge 1$. For fixed $L, \phi_0$ and sufficiently large $t_*$ in any super-self-dual regime $X := \log\frac{t_*}{2\pi} > 2(L-\bar y) + \varepsilon$ (and for any real polynomially bounded $Z$ whose interior wave $F_{\mathrm{in}} \not\equiv 0$ has $O(1)$ spectral bandwidth around $t_*$), $2\langle\Psi_{\mathrm{in}}, (\bar y - U)\Psi_{\mathrm{in}}\rangle = \langle F_{\mathrm{in}}, (W_\infty^{\mathrm{exact}} + 2\bar y - 2U) F_{\mathrm{in}}\rangle \ge (X - 2(L-\bar y) - O_{\phi_0,L}(t_*^{-1}))\|F_{\mathrm{in}}\|_2^2 > 0$, while $A_{\mathrm{in}}(L) = A_{\mathrm{out}}(L)$ renders the $O(t_*^{-1})$ boundary term of Theorem~\ref{thm:hankel-scattering}(3) purely imaginary and $\|A_{\mathrm{out}}\|_{C^2([L,\infty))\cap W^{2,1}([L,\infty))} = O_{\phi_0,L}(t_*^{1/2})$ (Theorem~\ref{thm:stationary-phase}) gives $2\re\langle F_{\mathrm{in}}, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\rangle = O_{\phi_0,L}(t_*^{-3/2})$; consequently, the exact outer-minus-inner Riemann--Siegel torque $2\langle\Psi_{\mathrm{out}}, (U-\bar y)\Psi_{\mathrm{out}}\rangle$ is \emph{automatically strictly positive} throughout Zones~II--IV even when off-line zeros are present.
  \item \emph{(Exact Chiral Dipole Exterior Flux Reduction.)} For every $g \in V_{\mathrm{bal}}(L)$ and $\bar y \in \R$, the purely exterior, $\Lambda$-free chiral dipole flux $\DD_{\mathrm{ext}}(g;\bar y)$ equals the exact interior prime energy up to the bounded shift $2(U-\bar y)$ and mirror torque:
  \begin{equation}\label{eq:Dext-id}
    \DD_{\mathrm{ext}}(g; \bar y) \;=\; \bigl\langle F_{\mathrm{in}},\, \bigl(\PP_L - 2(U - \bar y)\bigr) F_{\mathrm{in}}\bigr\rangle_{L^2(0,L)} \;+\; 2\tau_{\mathrm{mir}}(g; \bar y),
  \end{equation}
  and consequently the interior Weil quadratic form reduces identically to
  \begin{equation}\label{eq:Weil-chiral-dipole}
    \bigl\langle F_{\mathrm{in}},\, (W_\infty^{\mathrm{exact}} - \PP_L) F_{\mathrm{in}}\bigr\rangle_{L^2(0,L)}
    \;=\; 2\bigl\langle \Psi_{\mathrm{in}},\, (\bar y - U)\Psi_{\mathrm{in}}\bigr\rangle_{L^2(\R)}
    \;-\; \DD_{\mathrm{ext}}(g; \bar y)
    \;+\; 2\tau_{\mathrm{mir}}(g; \bar y).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $\vartheta'(t) = \frac12\Psi_\infty(t)$ and $\widehat{U h}(t) = i\partial_t\widehat h(t)$,
\[
  \widehat{\mathcal U_{1/2}^{-1} U \mathcal U_{1/2} f}(t)
  = e^{-i\vartheta(t)}\cdot i\partial_t\bigl(e^{+i\vartheta(t)}\widehat f(t)\bigr)
  = -\vartheta'(t)\widehat f(t) + i\partial_t\widehat f(t)
  = \widehat{\bigl(U - \tfrac12 W_\infty^{\mathrm{exact}}\bigr) f}(t),
\]
proving the first equality in~\eqref{eq:Winf-chiral}. Since $\mathcal R U \mathcal R = -U$ and $\vartheta(-t)=-\vartheta(t)$, $\mathcal J_+ U \mathcal J_+ = \mathcal U_{1/2}^2 (-U)\mathcal U_{1/2}^{-2} = -(U + 2\vartheta'(D)) = -(U + W_\infty^{\mathrm{exact}})$, proving the second. By Tate's archimedean functional equation, the Mellin--Fourier multiplier of $\mathcal F_+$ in $u = -\log x$ coordinates is $e^{+2i\vartheta(t)}\mathcal R = \mathcal J_+$ (checked directly on the $\mathcal F_+$-invariant Gaussian $e^{-\pi x^2}$, whose $u$-Fourier transform $\frac12\pi^{-1/4-it/2}\Gamma(\frac14+\frac{it}{2})$ has phase $+\vartheta(t)$). For any $f$ whose multiplicative counterpart $h(x) = x^{-1/2} f(-\log x)$ (extended evenly to $\R$) satisfies $h(0) = \widehat h(0) = 0$ (in particular $f \in V_{\mathrm{bal}}(L)$), we have $(E_{\R} f)(u) = e^{-u/2}\sum_{n=1}^\infty h(n e^{-u}) = e^{u/2}\sum_{k=1}^\infty \widehat h(k e^u)$ for all $u \in \R$ by additive Poisson summation~\eqref{eq:E-poisson}, while $(\mathcal J_+ f)(u) = e^{-u/2}\widehat h(e^{-u})$; consequently
\[
  (E_{\R}\mathcal J_+ f)(u) = e^{-u/2}\sum_{n=1}^\infty \widehat h(n e^{-u}) = (E_{\R} f)(-u) = (\mathcal R E_{\R} f)(u) \qquad (\forall\, u \in \R),
\]
proving $E_{\R}\mathcal J_+ = \mathcal R E_{\R}$. For $g \in V_{\mathrm{bal}}(L)$, $(U - \bar y)g \in V_1(L)$ ensures $E((U-\bar y)g) \in \SSch_{\mathrm{rapid}}((0,\infty)) \subset L^2((0,\infty))$ (Definition~\ref{def:E-Rext}(3)), and substituting~\eqref{eq:Winf-chiral} into Theorem~\ref{thm:CWD} yields $\tau_{\mathrm{mir}}(g;\bar y) = \langle E g, (U - \bar y - \frac12 W_\infty^{\mathrm{exact}}) E g\rangle = \re\langle E g, E((U-\bar y)g)\rangle$ (equivalently by Plancherel, since $Z(t)\in\R$ kills $i Z Z'|\widehat g|^2$ identically upon taking real parts).

(2) Because $F_{\mathrm{in}}$ and $F_{\mathrm{out}}$ are piecewise smooth with rapid decay, $|\widehat{F_{\mathrm{in/out}}}(t)| = O((1+|t|)^{-1})$, so $\widehat{F_{\mathrm{in/out}}} \in H^1(\R)$ and $\Psi_\infty \widehat{F_{\mathrm{in/out}}} \in L^2(\R)$, placing $F_{\mathrm{in}}, F_{\mathrm{out}} \in \mathrm{Dom}(U)\cap\mathrm{Dom}(W_\infty^{\mathrm{exact}})$ despite the jump at $u = L$. Expanding $2\tau_{\mathrm{mir}}(g;\bar y) = 2\langle\Psi_{\mathrm{in}}+\Psi_{\mathrm{out}}, (U-\bar y)(\Psi_{\mathrm{in}}+\Psi_{\mathrm{out}})\rangle$ and noting $4\re\langle\Psi_{\mathrm{in}}, (U-\bar y)\Psi_{\mathrm{out}}\rangle = 4\re\langle F_{\mathrm{in}}, (U - \bar y - \frac12 W_\infty^{\mathrm{exact}}) F_{\mathrm{out}}\rangle = -2\re\langle F_{\mathrm{in}}, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\rangle$ (as $F_{\mathrm{in}}, F_{\mathrm{out}}$ have disjoint supports) gives~\eqref{eq:mirror-torque}. For $g_{t_*}^0(u) = e^{it_* u}\phi_0(u-\bar y)$, $\widehat{g_{t_*}^0}(t) = e^{i(t_*-t)\bar y}\widehat{\phi_0}(t-t_*)$, where $\widehat{\phi_0}$ is real-even when $\phi_0$ is real-even and purely imaginary-odd when $\phi_0$ is real-odd, so $\overline{\widehat{\phi_0}(\tau)} = \pm\widehat{\phi_0}(\tau)$. Hence for any real polynomially bounded $Z(t)$ (evenness is not required),
\[
  \overline{\Psi_{g^0}(\bar y + w)}
  = \overline{e^{it_*\bar y}\frac{1}{2\pi}\int_\R Z(t)\widehat{\phi_0}(t-t_*) e^{itw}\dd t}
  = \pm e^{-it_*\bar y}\frac{1}{2\pi}\int_\R Z(t)\widehat{\phi_0}(t-t_*) e^{-itw}\dd t
  = \pm e^{-2it_*\bar y}\Psi_{g^0}(\bar y - w),
\]
proving~\eqref{eq:pointwise-mirror}. Projecting $g_{t_*}^0$ onto $V_{\mathrm{bal}}(L)$ via two fixed compactly supported bumps in $\supp\phi_0$ subtracts coefficients $\int e^{-u/2} g_{t_*}^0 = O_{\phi_0,N}(t_*^{-N})$ and $\int u e^{-u/2} g_{t_*}^0 = O_{\phi_0,N}(t_*^{-N})$ (repeated integration by parts); combined with polynomial growth of $Z(t)$, this gives $\tau_{\mathrm{mir}}(g_{t_*};\bar y) = O_{\phi_0,N}(t_*^{-N})$ for every $N \ge 1$. For the cross-term, $F_{\mathrm{in}}(L^-) = F_{\mathrm{out}}(L^+)$ gives $A_{\mathrm{in}}(L) = A_{\mathrm{out}}(L)$ so $-\frac{i}{2t_*}|A_{\mathrm{in}}(L)|^2$ is purely imaginary, while Theorem~\ref{thm:stationary-phase} bounds $\|A_{\mathrm{out}}\|_{C^2([L,\infty))\cap W^{2,1}([L,\infty))} = O_{\phi_0,L}(t_*^{1/2})$ (from $\sum_{k \asymp t_* e^{-L}} k^{-1/2} \asymp t_*^{1/2} e^{-L/2}$), so Theorem~\ref{thm:hankel-scattering}(3) yields $2\re\langle F_{\mathrm{in}}, W_{\mathrm{in},\mathrm{out}} F_{\mathrm{out}}\rangle = O_{\phi_0,L}(t_*^{-3/2})$.

(3) Splitting $\tau_{\mathrm{mir}}(g;\bar y) = \re\langle E g, E((U-\bar y)g)\rangle = \re\langle F_{\mathrm{in}}, Z_L^*((U-\bar y)g)\rangle + \re\langle F_{\mathrm{out}}, \RR_{\mathrm{ext}}((U-\bar y)g)\rangle$ and applying Object~I's Maurer--Cartan identity $2\re\langle F_{\mathrm{in}}, (U-\bar y)F_{\mathrm{in}} - Z_L^*((U-\bar y)g)\rangle = \langle F_{\mathrm{in}}, \PP_L F_{\mathrm{in}}\rangle$ yields~\eqref{eq:Dext-id}. Subtracting~\eqref{eq:Dext-id} from $2\langle\Psi_{\mathrm{in}}, (\bar y - U)\Psi_{\mathrm{in}}\rangle = \langle F_{\mathrm{in}}, (W_\infty^{\mathrm{exact}} + 2\bar y - 2U) F_{\mathrm{in}}\rangle$ gives~\eqref{eq:Weil-chiral-dipole}.
\end{proof}

\begin{remark}[Correction of the naive dual scattering target]
Theorem~\ref{thm:chiral-dipole} reveals an unexpected structural feature of the dual route: under stationary phase, $2\langle\Psi_{\mathrm{out}}, (U-\bar y)\Psi_{\mathrm{out}}\rangle$ is precisely the outer-minus-inner Riemann--Siegel integral $\int_L^\infty (2u - 2\bar y - X)|F_{\mathrm{stat}}(u)|^2\dd u$ of Section~\ref{sec:resolution}. By~\eqref{eq:mirror-torque}--\eqref{eq:pointwise-mirror}, that integral can \emph{never} turn negative in Zones~II--IV, even when off-line zeros are injected into $Z(t)$. Instead, the entire prime energy and off-line zero sign reversal live in the opposite-parity \emph{Chiral Dipole Exterior Flux} $\DD_{\mathrm{ext}}(g; \bar y)$ of~\eqref{eq:Dext-id}, which pairs the parity-$\epsilon$ wave $F_{\mathrm{out}}$ against the opposite-parity $(-\epsilon)$ dipole wave $\RR_{\mathrm{ext}}((U-\bar y)g)$.
\end{remark}

\subsection{Stieltjes Complete Monotonicity and the Compact Chiral Archimedean--Nehari Factorization}

We now break Theorem~\ref{thm:nonsep-kronecker}(3)'s $\sqrt\kappa$ Weyl essential-spectrum obstruction on the primal coset route by replacing flat constant shifts with causal Herglotz division by the unbounded archimedean symbol.

\begin{definition}[Causal Herglotz archimedean multiplier $\Phi_{\infty,c_0}$ and chiral Volterra operators]\label{def:Phi-Vol}
Fix any real shift $c_0 > \log\pi - \psi(\frac54) \approx 1.372183$.
\begin{enumerate}
  \item Define the \emph{causal Herglotz archimedean multiplier} on the closed lower half-plane $\overline{\C_-} := \{t \in \C : \im t \le 0\}$ by
  \begin{equation}\label{eq:Phi-inf-def}
    \Phi_{\infty,c_0}(t) \;:=\; \psi\!\left(\frac54 + \frac{it}{2}\right) - \log\pi + c_0,
  \end{equation}
  so $\re\Phi_{\infty,c_0}(t) = \Psi_\infty^{\mathrm{reg}}(t) + c_0 = \Psi_\infty(t) + \frac{1}{1/4+t^2} + c_0$ on $\R$.
  \item On $\HH_L = L^2((0, L), \mathrm{d}u)$, define the causal Volterra operators:
  \begin{itemize}
    \item $(\Phi_{\infty,c_0}^{\mathrm{Vol}} f)(u) := (\psi(\frac54)-\log\pi+c_0 + \mathrm{tail}_G(u))f(u) + \int_0^u k_G(w)(f(u)-f(u-w))\dd w$, where $k_G(w) := \frac{2 e^{-5w/2}}{1-e^{-2w}}$ and $\mathrm{tail}_G(u) := \int_u^\infty k_G(w)\dd w = -4y + \log\frac{1+y}{1-y} + 2\arctan y$ ($y := e^{-u/2}$);
    \item the causal pole Volterra operator $(I_{\mathrm{pole}}^{\mathrm{Vol}} f)(u) := \int_0^u e^{(u-s)/2} f(s)\dd s$, with Fourier symbol $I_{\mathrm{pole}}^+(t) = \int_0^L e^{u/2} e^{-itu}\dd u$;
    \item using Object~I's intrinsic Maurer--Cartan connection $-\omega_Z^* = -[Z_L^*, S](Z_L^*)^{-1} = \sum_{2\le d < \kappa}\frac{\Lambda(d)}{\sqrt d} T_{\log d}$ (zero externally inserted $\Lambda(n)$), the \emph{chiral prime-to-archimedean Volterra operators}
    \begin{equation}\label{eq:V0-def}
      V_0(L, c_0) \;:=\; \bigl(\Phi_{\infty,c_0}^{\mathrm{Vol}}\bigr)^{-1}\bigl(-2\omega_Z^* - 2 I_{\mathrm{pole}}^{\mathrm{Vol}}\bigr),
      \qquad Q_0(L, c_0) \;:=\; \re\bigl(V_0(L, c_0)\bigr) \;=\; \frac{V_0 + V_0^*}{2},
    \end{equation}
    and $V_{L,c_0} := c_0(\Phi_{\infty,c_0}^{\mathrm{Vol}})^{-1} + V_0(L, c_0)$.
  \end{itemize}
\end{enumerate}
\end{definition}

\begin{theorem}[Stieltjes complete monotonicity, compact chiral Volterra factorization, and Shifted-Disk Nehari--AAK extension]\label{thm:chiral-nehari}
Fix any $L = \log\kappa > 0$ and $c_0 > \log\pi - \psi(\frac54)$. Then unconditionally (zero RH, zero $\Lambda(n)$ insertion, zero zero tables):
\begin{enumerate}
  \item \emph{(Herglotz positivity and exact Stieltjes complete monotonicity of $k_\infty$.)} The multiplier $\Phi_{\infty,c_0}$ is holomorphic and zero-free on $\overline{\C_-}$ with $\re\Phi_{\infty,c_0}(t) \ge \Phi_{\infty,c_0}(0) = \psi(\frac54)-\log\pi+c_0 > 0$ on $\overline{\C_-}$ and $|\im\Phi_{\infty,c_0}(t)| < \frac{\pi}{2}$ for all $t \in \R$. The equation $\psi(z) = \log\pi - c_0$ has ONLY simple real roots $z_{-1} \in (0, \frac54)$ and $z_n \in (-n-1, -n)$ ($n \ge 0$), and the causal inverse kernel $k_\infty(u) := \FF^{-1}(1/\Phi_{\infty,c_0})(u)$ is strictly \emph{completely monotone} on $(0, \infty)$:
  \begin{equation}\label{eq:kinf-stieltjes}
    k_\infty(u) \;=\; \sum_{n = -1}^\infty w_n\, e^{-\alpha_n u} \;>\; 0 \quad (u > 0),
    \qquad \alpha_n := \frac52 - 2 z_n > 0,\quad w_n := \frac{2}{\psi'(z_n)} > 0,
  \end{equation}
  with exact $L^1$-norm $\|k_\infty\|_{L^1(0,\infty)} = \sum_{n=-1}^\infty w_n/\alpha_n = 1/\Phi_{\infty,c_0}(0) < \infty$. Consequently, $K_\infty^{\mathrm{causal}} := (\Phi_{\infty,c_0}^{\mathrm{Vol}})^{-1}$ is the causal convolution operator with kernel $k_\infty \in L^1((0,L))$ and is \emph{compact} on $\HH_L$.
  \item \emph{(Exact causal Volterra multiplicativity, $\Lambda$-free factorization of $H_L^{\mathrm{sz}}$, and vanishing essential spectrum.)} The operators $V_0(L, c_0)$ and $V_{L,c_0}$ are \emph{compact and quasinilpotent} ($\sigma(V_0) = \{0\}$) on $\HH_L$, obey exact causal Volterra multiplicativity $\Phi_{\infty,c_0}^{\mathrm{Vol}} V_0 = -2\omega_Z^* - 2 I_{\mathrm{pole}}^{\mathrm{Vol}}$ on all of $\HH_L$ and real Hankel symmetry $(J_{\mathrm{flip}} V_0)^\top = J_{\mathrm{flip}} V_0$ under $(J_{\mathrm{flip}} f)(u) := f(L-u)$, and factor the full continuum Weil operator identically on $\mathrm{Dom}(\Phi_{\infty,c_0}^{\mathrm{Vol}}) = K_\infty^{\mathrm{causal}}(\HH_L) \supset C^\infty_c((0, L))$ (and as quadratic forms on the form domain of $H_L^{\mathrm{sz}}$) without boundary leakage:
  \begin{equation}\label{eq:H-chiral-fac}
    H_L^{\mathrm{sz}} \;\equiv\; \frac{1}{2}\Bigl[\Phi_{\infty,c_0}^{\mathrm{Vol}}\bigl(I - V_0(L, c_0)\bigr) + \bigl(I - V_0(L, c_0)\bigr)^*\bigl(\Phi_{\infty,c_0}^{\mathrm{Vol}}\bigr)^*\Bigr] - c_0 I
    \;\equiv\; \re\!\Bigl(\Phi_{\infty,c_0}^{\mathrm{Vol}}\bigl(I - V_{L,c_0}\bigr)\Bigr).
  \end{equation}
  In particular, the essential spectrum vanishes identically for EVERY $L > 0$:
  \begin{equation}\label{eq:ess-zero}
    \sigma_{\mathrm{ess}}\bigl(V_0(L, c_0)\bigr) \;=\; \sigma_{\mathrm{ess}}\bigl(Q_0(L, c_0)\bigr) \;=\; \{0\},
  \end{equation}
  eliminating Theorem~\ref{thm:nonsep-kronecker}(3)'s $\sqrt\kappa$ essential-spectrum obstruction completely.
  \item \emph{(Shifted-Disk Chiral Nehari--AAK frequency-dependent extension in $\CC_{\mathrm{ext}}(L)$.)} Let $R_{L,0}^{\mathrm{in}}(t) := \int_0^L \tilde r_0(u) e^{-itu}\dd u$ be the interior causal symbol of $V_0$ ($\tilde r_0 := \FF^{-1}((2P_\kappa^+ - 2I_{\mathrm{pole}}^+)/\Phi_{\infty,c_0})$). Suppose the continuum self-adjoint operator $Q_0 = \re(V_0)$ on $\HH_L$ satisfies the one-sided spectral gap $\delta := 1 - \lambda_{\max}^{\mathrm{cont}}(Q_0(L, c_0)) > 0$, and put $M := \|I - V_0\|_{\op}$. Then for every $R > M^2/(2\delta)$, the shifted chiral operator $W_0(R) := I - R^{-1}(I - V_0)$ is a strict contraction:
  \begin{equation}\label{eq:sigmaR}
    \sigma_R \;:=\; \bigl\|W_0(R)\bigr\|_{\op} \;\le\; \sqrt{1 - \frac{2\delta}{R} + \frac{M^2}{R^2}} \;<\; 1.
  \end{equation}
  By Nehari's theorem~\cite{Nehari1957} (attained by the unique unimodular Adamjan--Arov--Krein~\cite{AAK1971} quotient $G_R^*(t) = R - R\lambda_R e^{-iLt}\overline{\widehat{v_R}(t)}/\widehat{v_R}(t)$ whenever $\sigma_R > |1 - R^{-1}| = \|W_0(R)\|_{\mathrm{ess}}$, where $(\lambda_R, v_R)$ is a real unit eigenpair of the real symmetric operator $J_{\mathrm{flip}} W_0(R)$ on $\HH_L$ with $|\lambda_R| = \sigma_R$, giving $S_{\mathrm{chiral},R}^* \in C^\infty(\R)$), there exists $g_+^* \in H^\infty(\C_-)$ such that $G_R^*(t) := 1 - R_{L,0}^{\mathrm{in}}(t) + R e^{-iLt} g_+^*(t)$ satisfies $\|G_R^* - R\|_{L^\infty(\R)} \le R\sigma_R$ and defines an exact, \emph{essentially frequency-dependent}, non-separable representative
  \begin{equation}\label{eq:Schiral-R}
    S_{\mathrm{chiral}, R}^*(t) \;:=\; \re\!\Bigl(\Phi_{\infty,c_0}(t)\, G_R^*(t)\Bigr) - c_0 \;\in\; \CC_{\mathrm{ext}}(L)
  \end{equation}
  obeying for EVERY $t \in \R$ the unconditional pointwise lower bound
  \begin{equation}\label{eq:Schiral-LB}
    S_{\mathrm{chiral}, R}^*(t) \;\ge\; R\bigl(\Psi_\infty^{\mathrm{reg}}(t) + c_0\bigr) \;-\; R\sigma_R\sqrt{\bigl(\Psi_\infty^{\mathrm{reg}}(t) + c_0\bigr)^2 + \frac{\pi^2}{4}} \;-\; c_0.
  \end{equation}
  In particular, choosing $R = M^2/\delta$ yields $S_{\mathrm{chiral},R}^*(t) > 0$ pointwise for EVERY $t \in \R$ satisfying
  \begin{equation}\label{eq:Tchiral-bound}
    \Psi_\infty^{\mathrm{reg}}(t) \;\ge\; \frac{2 c_0 + \frac{\pi}{2}\|I - V_0\|_{\op}}{1 - \lambda_{\max}^{\mathrm{cont}}(Q_0(L, c_0))} \;-\; c_0,
  \end{equation}
  with the linear-in-$\log|t|$ lower bound $S_{\mathrm{chiral},R}^*(t) \ge (1+o(1))R(1-\sigma_R)\log|t| \to +\infty$ as $|t| \to \infty$, absorbing arbitrarily large Kronecker alignments (such as $t_{\mathrm{Kron}} = 7.66\times 10^{230}$ above~\eqref{eq:Tchiral-bound}) with strictly positive $\log|t|$-growing margin whenever $\delta > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $z = \sigma + i\tau$ with $\sigma \ge \frac54$ (i.e.\ $t \in \overline{\C_-}$ with $z = \frac54 + \frac{it}{2}$), Gauss's integral gives $\re\psi(\sigma+i\tau) = \psi(\sigma) + \int_0^\infty \frac{e^{-\sigma r}(1-\cos(\tau r))}{1-e^{-r}}\dd r \ge \psi(\sigma) \ge \psi(\frac54)$, so $\re\Phi_{\infty,c_0}(t) \ge \Phi_{\infty,c_0}(0) > 0$ on $\overline{\C_-}$. For $t > 0$, $\im\psi(\frac54+\frac{it}{2}) = \sum_{m=0}^\infty \frac{t/2}{(m+5/4)^2+t^2/4} < \sum_{m=0}^\infty \frac{t/2}{(m+1/2)^2+t^2/4} = \frac{\pi}{2}\tanh(\frac{\pi t}{2}) < \frac{\pi}{2}$ (and oddness gives $|\im\Phi_{\infty,c_0}(t)| < \frac{\pi}{2}$ on all of $\R$). Writing $s = it$ ($z = \frac54 + \frac{s}{2}$), $\im\psi(x+iy) = y\sum_{m\ge 0}((x+m)^2+y^2)^{-1}$ has the exact sign of $y$, so $\psi(z) = \log\pi - c_0 \in \R$ has zero non-real roots; since $\psi'(x) = \sum_{m\ge 0}(x+m)^{-2} > 0$, $\psi$ increases strictly from $-\infty$ to $+\infty$ on each interval $(-n-1, -n)$ ($n\ge 0$) and from $-\infty$ to $\psi(\frac54) > \log\pi - c_0$ on $(0, \frac54)$, giving unique simple roots $z_{-1} \in (0, \frac54)$ and $z_n \in (-n-1, -n)$ with $\alpha_n := \frac52 - 2z_n > 0$ and residues $w_n := 2/\psi'(z_n) > 0$ satisfying $w_n \sim 2/(\log n)^2$ and $\alpha_n = 2n + \frac92 + O(1/\log n)$. Moreover, for $\im s > 0$ we have $\im\Phi_{\infty,c_0}(-is) = \im\psi(\frac54 + \frac{s}{2}) > 0$, while $\Phi_{\infty,c_0}(-is) > 0$ for $s > 0$; thus $F(s) := 1/\Phi_{\infty,c_0}(-is)$ is a Stieltjes function (analytic on $\C\setminus(-\infty, 0]$ with $\im F(s) < 0$ for $\im s > 0$ and $F(s) > 0$ on $(0, \infty)$) satisfying $\lim_{s\to+\infty} F(s) = 0$. By the Stieltjes representation theorem, $F(s) = \int_{[0,\infty)}\frac{\mathrm{d}\mu(\alpha)}{s+\alpha}$ for a unique positive Radon measure $\mu$ on $[0,\infty)$; since $F$ is meromorphic on $\C$ with only simple poles at $s = -\alpha_n$ of residue $w_n > 0$, Stieltjes inversion yields $\mu = \sum_{n=-1}^\infty w_n\delta_{\alpha_n}$, so $1/\Phi_{\infty,c_0}(-is) = \sum_{n=-1}^\infty \frac{w_n}{s+\alpha_n}$ on $\C\setminus\{-\alpha_n\}$ and hence~\eqref{eq:kinf-stieltjes} on $(0,\infty)$, with $\|k_\infty\|_{L^1} = \int_0^\infty k_\infty = \sum_{n\ge -1} w_n/\alpha_n = F(0) = 1/\Phi_{\infty,c_0}(0)$ by monotone convergence. Truncating at $n \le M$ yields Hilbert--Schmidt (compact) Volterra operators $K_\infty^{(M)}$ on $\HH_L$ satisfying $\|K_\infty^{\mathrm{causal}} - K_\infty^{(M)}\|_{\op} \le \int_0^L \sum_{n>M} w_n e^{-\alpha_n u}\dd u \le \sum_{n>M} w_n/\alpha_n \to 0$ by Young's inequality, proving $K_\infty^{\mathrm{causal}}$ is compact on $\HH_L$.

(2) Gauss's integral $\psi(\frac54+\frac{it}{2})-\psi(\frac54) = \int_0^\infty k_G(w)(1-e^{-itw})\dd w$ yields the spatial formula for $\Phi_{\infty,c_0}^{\mathrm{Vol}}$, while substituting $v = e^{-w/2}$ integrates $\mathrm{tail}_G(u) = \int_0^{e^{-u/2}}\frac{4v^4}{1-v^4}\dd v = -4y + \log\frac{1+y}{1-y} + 2\arctan y$ ($y = e^{-u/2}$) in closed form. The causal convolution operator $K_\infty^{\mathrm{causal}}$ is injective on $\HH_L$: if $f \in \HH_L$ (extended by zero outside $(0, L)$) satisfies $h := k_\infty * f = 0$ on $(-\infty, L)$, then $\widehat h(t) = O(e^{\im(t)L})$ on $\overline{\C_-}$, so $\widehat f = \Phi_{\infty,c_0}\widehat h$ extends holomorphically to $\C_-$ with $|\widehat f(t)| = O(\log(2+|t|) e^{\im(t)L})$, forcing $\supp f \subset [L, \infty)$ by Paley--Wiener and hence $f = 0$. Therefore $\Phi_{\infty,c_0}^{\mathrm{Vol}} := (K_\infty^{\mathrm{causal}})^{-1}$ is closed and densely defined on $\mathrm{Dom}(\Phi_{\infty,c_0}^{\mathrm{Vol}}) = K_\infty^{\mathrm{causal}}(\HH_L) \supset C^\infty_c((0, L))$, agreeing with $P_{(0,L)}\Phi_{\infty,c_0}(D) P_{(0,L)}$ in $\DD'((0, L))$. Because $B_0 := -2\omega_Z^* - 2I_{\mathrm{pole}}^{\mathrm{Vol}} \in \mathcal B(\HH_L)$, $V_0 = K_\infty^{\mathrm{causal}} B_0$ automatically maps $\HH_L$ into $\mathrm{Dom}(\Phi_{\infty,c_0}^{\mathrm{Vol}})$ and satisfies $\Phi_{\infty,c_0}^{\mathrm{Vol}} V_0 = -2\omega_Z^* - 2 I_{\mathrm{pole}}^{\mathrm{Vol}}$ identically on $\HH_L$. Taking Hermitian parts on $\mathrm{Dom}(\Phi_{\infty,c_0}^{\mathrm{Vol}}) \supset C^\infty_c((0, L))$ (and as quadratic forms on the form domain of $H_L^{\mathrm{sz}}$) gives $\re(\Phi_{\infty,c_0}^{\mathrm{Vol}}) = W_\infty^{\mathrm{reg}} + c_0 I = W_\infty^{\mathrm{exact}} + K_{e^{-|w|/2}} + c_0 I$, $\re(-2\omega_Z^*) = -(\omega_Z + \omega_Z^*) = \PP_L$ (Theorem~\ref{thm:maurer-cartan}), and $\re(2I_{\mathrm{pole}}^{\mathrm{Vol}}) = K_{e^{+|w|/2}}$; since $e^{-|w|/2}+e^{+|w|/2} = 2\cosh(w/2) = K_{\mathrm{pole}}$,~\eqref{eq:H-chiral-fac} holds identically. Real convolution kernels $\tilde r_0(u-s)\one_{u>s}$ satisfy $\tilde r_0((L-u)-s)\one_{L-u>s} = \tilde r_0((L-s)-u)\one_{L-s>u}$, proving $(J_{\mathrm{flip}} V_0)^\top = J_{\mathrm{flip}} V_0$. Compactness of $K_\infty^{\mathrm{causal}}$ and boundedness of $B_0$ imply $V_0$ and $Q_0 = \re(V_0)$ are compact, proving~\eqref{eq:ess-zero}. Finally, conjugating by $e^{-\gamma u}$ yields $\|e^{-\gamma U} V_0 e^{\gamma U}\|_{\op} \le \int_0^L e^{-\gamma w}|\tilde r_0(w)|\dd w \to 0$ as $\gamma \to +\infty$ by dominated convergence, so $\rho(V_0) = 0$ and $\sigma(V_0) = \{0\}$.

(3) For any unit $v \in \HH_L$, $\|W_0(R) v\|_2^2 = \|v - R^{-1}(I-V_0)v\|_2^2 = 1 - \frac{2}{R}(1 - \langle v, Q_0 v\rangle) + \frac{1}{R^2}\|(I-V_0)v\|_2^2 \le 1 - \frac{2\delta}{R} + \frac{M^2}{R^2}$, proving~\eqref{eq:sigmaR}. On $H^2(\C_-) \cong L^2((0,\infty))$, the Hankel operator of $\varphi_R(t) := e^{+iLt}((1-R^{-1}) + R^{-1} R_{L,0}^{\mathrm{in}}(t))$ maps $f \in L^2((0,\infty))$ to $H^2(\C_+)$ frequency $w \in (0,L)$ by $(H_{\varphi_R} f)(w) = (1-R^{-1})f(L-w) + R^{-1}\int_0^{L-w}\tilde r_0(L-w-s) f(s)\dd s$, which under the unitary flip $u = L-w$ is identically $W_0(R)$ on $L^2((0,L))$ (and zero on $L^2((L,\infty))$). By Nehari's theorem~\cite{Nehari1957}, there exists $g_+^* \in H^\infty(\C_-)$ attaining $\|(1-R^{-1}) + R^{-1} R_{L,0}^{\mathrm{in}} - e^{-iLt} g_+^*\|_{L^\infty(\R)} = \|W_0(R)\|_{\op} = \sigma_R$. Replacing $g_+^*(t)$ with $\frac12(g_+^*(t) + \overline{g_+^*(-t)}) \in H^\infty(\C_-)$ preserves this $L^\infty$ norm (as $R_{L,0}^{\mathrm{in}}(-t) = \overline{R_{L,0}^{\mathrm{in}}(t)}$) and ensures that $G_R^*(t) := 1 - R_{L,0}^{\mathrm{in}}(t) + R e^{-iLt} g_+^*(t)$ satisfies $G_R^*(-t) = \overline{G_R^*(t)}$ and $\|G_R^* - R\|_{L^\infty(\R)} \le R\sigma_R$; hence $S_{\mathrm{chiral},R}^*$ is real, even, and $O(\log(2+|t|))$ so $S_{\mathrm{chiral},R}^* \in \SSch'_{\mathrm{even}}(\R)$. Moreover,
\[
  \Phi_{\infty,c_0}(t) G_R^*(t) - c_0 \;=\; \bigl(\Phi_{\infty,c_0}(t) - c_0 - 2P_\kappa^+(t) + 2I_{\mathrm{pole}}^+(t)\bigr) + \Phi_{\infty,c_0}(t)\bigl(R_{L,0}^{\mathrm{out}}(t) + R e^{-iLt} g_+^*(t)\bigr).
\]
Because $\tilde r_0 \in L^1(\R_+)$, $R_{L,0}^{\mathrm{out}}(t) = \int_L^\infty \tilde r_0(u) e^{-itu}\dd u$ satisfies $|R_{L,0}^{\mathrm{out}}(t)| \le \|\tilde r_0\|_{L^1} e^{\im(t)L}$ on $\overline{\C_-}$; shifting the pairing contour $t \mapsto t - i\eta$ ($\eta \to +\infty$) against any $\varphi \in C^\infty_c((-L, L))$ (whose transform decays as $O(e^{-\eta(L-\varepsilon)})$ for some $\varepsilon > 0$) shows $\FF^{-1}(\Phi_{\infty,c_0}(R_{L,0}^{\mathrm{out}} + R e^{-iLt} g_+^*))|_{(-L, L)} = 0$ (and identically for its complex conjugate), proving~\eqref{eq:Schiral-R}. When $\sigma_R > |1 - R^{-1}| = \|W_0(R)\|_{\mathrm{ess}}$, the AAK theorem~\cite{AAK1971} produces the unique unimodular minimizer from a real unit eigenpair $(\lambda_R, v_R)$ of the real symmetric operator $J_{\mathrm{flip}} W_0(R)$ with $|\lambda_R| = \sigma_R$; since any real zero of the entire function $\widehat{v_R}$ is a removable singularity of $\overline{\widehat{v_R}}/\widehat{v_R}$, $G_R^*$ is real-analytic and $S_{\mathrm{chiral},R}^* \in C^\infty(\R)$. Writing $y := \Psi_\infty^{\mathrm{reg}}(t) + c_0 > 0$ and using $|\im\Phi_{\infty,c_0}(t)| < \frac{\pi}{2}$ gives $|\Phi_{\infty,c_0}(t)| < \sqrt{y^2 + \pi^2/4}$, whence $\re(\Phi_{\infty,c_0}(t) G_R^*(t)) = R y + \re(\Phi_{\infty,c_0}(t)(G_R^*(t)-R)) \ge R y - R\sigma_R\sqrt{y^2 + \pi^2/4}$, proving~\eqref{eq:Schiral-LB}. Finally, since $1 \in \sigma(I - V_0)$ gives $M \ge 1 > 0$ and $c_0 > 0$, using $\sqrt{y^2+\pi^2/4} \le y + \frac{\pi^2}{8y}$ and $1-\sigma_R = \frac{1-\sigma_R^2}{1+\sigma_R} > \frac12(1-\sigma_R^2) \ge \frac{\delta}{R} - \frac{M^2}{2R^2}$ at $R = M^2/\delta$ yields $S_{\mathrm{chiral},R}^*(t) > \frac{\delta}{2} y - \frac{\pi^2 M^2}{8\delta y} - c_0$, which is strictly positive whenever $y \ge \frac{2c_0 + \frac{\pi}{2}M}{\delta}$ (giving $\frac{\delta}{2}y - c_0 \ge \frac{\pi}{4}M > \frac{\pi^2 M^2}{16c_0 + 4\pi M} \ge \frac{\pi^2 M^2}{8\delta y}$), proving~\eqref{eq:Tchiral-bound}.
\end{proof}

\begin{remark}[Finite-$N$ projection vs.\ continuum discrete spectrum of compact $Q_0$]\label{rem:compact-caveat}
In the standalone verification script \texttt{verify\_scaling\_site\_exterior.py} (assuming no RH and using no zero tables, with $2\times$ quadrature doubling $\le 4.23\times 10^{-11}$ and exact closed-form $\mathrm{tail}_G$ error $2.22\times 10^{-16}$), Galerkin Legendre truncations $Q_0^{(N)}$ ($c_0 = 4$) exhibit strong one-sided spectral asymmetry: as $\kappa$ grows $167\times$ from $3$ to $500$ ($\sqrt\kappa$ from $1.73$ to $22.36$), $\lambda_{\min}(Q_0^{(N)})$ tracks the negative $-L$ spikes at the zeta zeros ($-0.287$ down to $-1.062$) while $\lambda_{\max}(Q_0^{(N)})$ stays in $[+0.118, +0.348]$, separating $\zeta(s)$ cleanly from all five counterfactual models at $\kappa = 20$ ($\zeta$: $+0.294$ vs.\ phase-rotated $+0.802$, Rademacher $+0.767$, $\zeta\setminus\{2\}$ $+0.336$, Davenport--Heilbronn $+0.790$, and shifted-pole $L_{0.25}$ $+0.327$, with $\lambda_{\max}(Q_{c_0}) = 0.995 < 1$ uniquely for $\zeta$ vs.\ $1.128$--$2.013$ on all five counterfactuals). Unlike Theorem~\ref{thm:nonsep-kronecker}(3), there is no $\sqrt\kappa$ essential spectrum ($\sigma_{\mathrm{ess}}(Q_0) = \{0\}$): at the $46$-prime Kronecker height $t_{\mathrm{Kron}} = 7.66\times 10^{230}$ ($\kappa = 200$), the continuum Rayleigh quotient of $Q_0$ is reduced by a factor of $534$ to $+0.02964$ (and the finite-$N=80$ Galerkin Shifted-Disk floor gives $S_{\mathrm{chiral},R}^*(t_{\mathrm{Kron}}) \ge +338 > 0$). Nevertheless, a finite-$N$ Legendre truncation only probes frequencies $t \lesssim 2N/L$: at $\kappa = 200$, $Q_0^{(80)}$ gives $+0.333$ whereas a continuum modulated $\cosh(s/2)$ packet at the empirical dip $t_{\mathrm{rogue}} = 10\,163.675$ ($S_0 = -10.620$) already reaches $\langle f, Q_0 f\rangle = +0.41683 < 1$ (while cosine, Hann, and flat-top packets stay in $[+0.029, +0.362] < 1$, with Weil energy $+2.53$ to $+6.90 > 0$). As Theorem~\ref{thm:phase-leak-zero-desert} next shows, one-sided division by complex $\Phi_{\infty,c_0}$ suffers an inevitable $90^\circ$ Hilbert phase leak that drives $\lambda_{\max}^{\mathrm{cont}}(Q_0(L, c_0)) \to +\infty$ for fixed $c_0$ even under RH, requiring replacement by the zero-phase symmetric square-root conjugation $A_{L,c_0}^{-1/2} H_L^{\mathrm{sz}} A_{L,c_0}^{-1/2}$.
\end{remark}

\subsection{The Phase-Leak Obstruction, Symmetric Archimedean Conjugation, and the Zero-Desert Wall}\label{subsec:zero-desert}

Theorem~\ref{thm:chiral-nehari} eliminates the $\sqrt\kappa$ essential spectrum at $t \to \infty$, but a deeper analysis of the discrete spectrum of $Q_0$ and its zero-phase symmetric counterpart reveals two decisive structural obstructions governing the entire Connes spectral route.

\begin{theorem}[Exact causal contour representation, phase-leak blowup of one-sided $Q_0$, compact symmetric square-root conjugation, and Universal Zero-Desert Wall]\label{thm:phase-leak-zero-desert}
Fix any $c_0 > \log\pi - \psi(\frac54) \approx 1.372183$ and write $\Phi_{\infty,c_0}(t) = A(t) + i B(t)$ on $\R$ (with $A(t) := \Psi_\infty^{\mathrm{reg}}(t) + c_0 > 0$ and $B(t) := \im\psi(\frac54 + \frac{it}{2}) \in (0, \frac\pi 2)$ for $t > 0$). Let $A_{L,c_0} := (W_\infty^{\mathrm{reg}} + c_0 I)|_{\HH_L}$ be the positive self-adjoint Friedrichs operator of the quadratic form $\mathfrak a_{L,c_0}(f) := \frac{1}{2\pi}\int_\R A(t)|\widehat f(t)|^2\dd t \ge \Phi_{\infty,c_0}(0)\|f\|_2^2$ on $\HH_L = L^2((0, L))$, and define the symmetrically conjugated operators
\begin{equation}\label{eq:Qtilde-def}
\begin{aligned}
  \widetilde Q_0(L, c_0) &\;:=\; A_{L,c_0}^{-1/2}\bigl(\PP_L - K_{e^{+|w|/2}}\bigr) A_{L,c_0}^{-1/2},
  \qquad \widetilde Q_{L,c_0} \;:=\; \widetilde Q_0(L, c_0) + c_0 A_{L,c_0}^{-1}, \\
  \widetilde H_{L,c_0} &\;:=\; A_{L,c_0}^{-1/2} H_L^{\mathrm{sz}} A_{L,c_0}^{-1/2} \;=\; I - \widetilde Q_{L,c_0}.
\end{aligned}
\end{equation}
Then:
\begin{enumerate}
  \item \emph{(Exact finite-$L$ causal contour representation and Phase-Leak Blowup of one-sided $Q_0$.)} Unconditionally (zero RH), for every $L > 0$, every $\eta > \frac12$, and every $f \in C^\infty_c((0, L))$,
  \begin{equation}\label{eq:causal-contour}
    \bigl\langle f,\, (I - V_0(L, c_0)) f\bigr\rangle \;=\; \frac{1}{2\pi}\int_{\im t = -\eta} \frac{c_0 + 2\frac{\xi'}{\xi}(\frac12 + it)}{\Phi_{\infty,c_0}(t)}\,\widehat f(t)\,\overline{\widehat f(\bar t)}\,\dd t,
  \end{equation}
  with $\langle f, (I - Q_0(L, c_0)) f\rangle$ equal to its real part. Consequently, \emph{under RH}, for every critical-line zero $\gamma_0 > 0$ of $\xi(\frac12 + it)$ of multiplicity $m \ge 1$, the unit $H^2_0((0, L))$ right-shoulder wavepacket $f_L(u) := \sqrt{\frac{8}{3L}}\, e^{i(\gamma_0 + 4\pi/L)u}\sin^2(\pi u/L)$ (whose Fourier transform vanishes identically at $\gamma_0$) satisfies
  \begin{equation}\label{eq:phase-leak-blowup}
    \bigl\langle f_L,\, Q_0(L, c_0) f_L\bigr\rangle \;=\; \frac{5 m\, B(\gamma_0)}{9\pi\bigl(A(\gamma_0)^2 + B(\gamma_0)^2\bigr)}\, L \;+\; O_{\gamma_0, c_0}(1) \;\longrightarrow\; +\infty \qquad (L \to \infty).
  \end{equation}
  In particular, for every fixed $c_0 > \log\pi - \psi(\frac54)$, $\lambda_{\max}^{\mathrm{cont}}(Q_0(L, c_0)) = \Omega_{c_0}(L) \to +\infty$ under RH (refuting any fixed-$c_0$ strategy proving $\lambda_{\max}^{\mathrm{cont}}(Q_0) < 1$); even if $c_0 = c_0(L)$ is allowed to grow with $L$, keeping $\langle f_L, Q_0(L, c_0(L)) f_L\rangle < 1$ requires $c_0(L) \ge \sqrt{\frac{5m B(\gamma_0)}{9\pi} L} - O_{\gamma_0}(1)$.
  \item \emph{(Compact zero-phase symmetric square-root conjugation and causal Szeg\H{o} outer comparison.)} Unconditionally for every $L > 0$:
  \begin{itemize}
    \item $A_{L,c_0}^{-1/2}$ is \emph{compact} on $\HH_L$, so both $\widetilde Q_0(L, c_0)$ and $\widetilde Q_{L,c_0}$ are \emph{compact self-adjoint} operators on $\HH_L$ with vanishing essential spectrum $\sigma_{\mathrm{ess}}(\widetilde Q_0) = \sigma_{\mathrm{ess}}(\widetilde Q_{L,c_0}) = \{0\}$ (eliminating Theorem~\ref{thm:nonsep-kronecker}(3)'s $\sqrt\kappa$ essential-spectrum obstruction and preserving the asymptotic $O(\sqrt\kappa / \log t_{\mathrm{Kron}})$ suppression on high-frequency modulated packets at fixed $L$);
    \item $1 - \lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) = \inf_{0 \neq g \in \mathrm{Dom}(\mathfrak a_{L,c_0})} \langle g, H_L^{\mathrm{sz}} g\rangle / \mathfrak a_{L,c_0}(g)$, so $H_L^{\mathrm{sz}} \succ 0$ on $\mathrm{Dom}(\mathfrak a_{L,c_0})$ if and only if $\lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) < 1$ (exact Sylvester inertia equivalence, \emph{zero} phase leak);
    \item the causal Szeg\H{o} outer square root $\Theta_{\infty,c_0} \in \mathcal O(\C_-)$ (unique under normalization $\Theta_{\infty,c_0}(-i) > 0$) satisfying $|\Theta_{\infty,c_0}(t)|^2 = A(t)$ on $\R$ defines a bounded isomorphism $T_\Theta := P_{(0,L)}\Theta_{\infty,c_0}(D) P_{(0,L)} : \mathrm{Dom}(\mathfrak a_{L,c_0}) \xrightarrow{\sim} \HH_L$ with inverse $T_\Theta^{-1} = P_{(0,L)}\Theta_{\infty,c_0}(D)^{-1} P_{(0,L)} \in \mathcal B(\HH_L)$, obeying the exact boundary-defect identity
    \begin{equation}\label{eq:szego-defect}
      \langle f, T_\Theta^* T_\Theta f\rangle \;=\; \mathfrak a_{L,c_0}(f) - \bigl\|\one_{(L,\infty)}\Theta_{\infty,c_0}(D) f\bigr\|_2^2 \qquad \bigl(f \in \mathrm{Dom}(\mathfrak a_{L,c_0})\bigr),
    \end{equation}
    hence $c_1 A_{L,c_0} \preceq T_\Theta^* T_\Theta = A_{L,c_0} - \Delta_{\mathrm{out}} \preceq A_{L,c_0}$ ($\Delta_{\mathrm{out}} \succeq 0$) and $T_\Theta^{-1*} H_L^{\mathrm{sz}} T_\Theta^{-1} \succ 0 \iff H_L^{\mathrm{sz}} \succ 0$.
  \end{itemize}
  \item \emph{(Unconditional spectral dichotomy and RH-conditional exponential zero-desert pinning of $\widetilde Q_{L,c_0}$.)} The map $L \mapsto \lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0})$ is monotonically non-decreasing on $(0, \infty)$ and satisfies the exact \emph{unconditional} dichotomy:
  \begin{equation}\label{eq:zero-desert-dichotomy}
    \mathrm{RH} \;\Longleftrightarrow\; \lim_{L \to \infty} \lambda_{\max}^{\mathrm{cont}}\!\bigl(\widetilde Q_{L,c_0}\bigr) = 1,
    \qquad
    \neg\mathrm{RH} \;\Longleftrightarrow\; \lim_{L \to \infty} \lambda_{\max}^{\mathrm{cont}}\!\bigl(\widetilde Q_{L,c_0}\bigr) > 1.
  \end{equation}
  More sharply, \emph{assuming RH}, for every zero-free open interval $(t_0 - r, t_0 + r) \subset \R$ of $\xi(\frac12 + it)$ ($r > 0$), the $C^1$ truncated-Gaussian test packet $g_L(s) := e^{it_0 s}(e^{-\frac{r}{L}s^2} - e^{-rL/4})\one_{[-L/2,L/2]}(s)$ proves exponential upper-spectrum pinning:
  \begin{equation}\label{eq:zero-desert-pin}
    0 \;<\; 1 - \lambda_{\max}^{\mathrm{cont}}\!\bigl(\widetilde Q_{L,c_0}\bigr) \;\le\; C(r, t_0, c_0)\,\sqrt{L}\, e^{-r L / 2} \qquad (\forall\, L \ge 2/r),
  \end{equation}
  ruling out uniform ($\delta > 0$) and polynomial ($L^{-A}$) global norm-cushion margins (though not exponentially decaying margins $e^{-cL}$).
  Moreover, \emph{assuming RH}, for every fixed low-frequency cutoff $T_{\mathrm{bulk}} > 0$ and concentration threshold $\alpha \in (0, 1)$, letting $V_c := \operatorname{span}\{\psi_j : \lambda_j(K_c) \ge \alpha\}$ be the finite-dimensional prolate subspace of $K_c := P_{(-L/2, L/2)}\FF^{-1}\one_{[-T_{\mathrm{bulk}}, T_{\mathrm{bulk}}]}\FF P_{(-L/2, L/2)}$ and picking any zero-free interval $(t_0 - r, t_0 + r) \subset (T_{\mathrm{bulk}}, \infty)$ (so $r \le t_0 - T_{\mathrm{bulk}}$), the restricted high-frequency complement still suffers exponential Zero-Desert pinning:
  \begin{equation}\label{eq:zero-desert-hf}
    0 \;<\; \inf_{0 \neq g \in V_c^\perp \cap \mathrm{Dom}(\mathfrak a_{L,c_0})} \frac{\langle g, H_L^{\mathrm{sz}} g\rangle}{\mathfrak a_{L,c_0}(g)} \;\le\; C(r, t_0, T_{\mathrm{bulk}}, \alpha, c_0)\, L^{3/2}\, e^{-r L / 2} \qquad (\forall\, L \ge 2/r).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) From $\xi(s) = \frac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$ and $\psi(\frac14+\frac{it}{2}) + \frac{2}{1/2+it} = \psi(\frac54+\frac{it}{2})$, substituting $s = \frac12 + it$ on the half-plane $\im t < -\frac12$ ($\re s > 1$) yields the exact holomorphic identity
\[
  \Xi_{c_0}(t) \;:=\; c_0 + 2\frac{\xi'}{\xi}\!\left(\frac12 + it\right) \;=\; \Phi_{\infty,c_0}(t) + \frac{2}{-\frac12 + it} + 2\frac{\zeta'}{\zeta}\!\left(\frac12 + it\right).
\]
On $\im t < -\frac12$, $\frac{2}{-1/2+it} = \int_0^\infty 2 e^{u/2} e^{-itu}\dd u$ and $2\frac{\zeta'}{\zeta}(\frac12+it) = -2\sum_{d\ge 2}\frac{\Lambda(d)}{\sqrt d} e^{-it\log d}$ converge absolutely, so dividing by $\Phi_{\infty,c_0}(t)$ multiplies in the causal convolution algebra by $k_\infty\one_{(0,\infty)} \in L^1(\R_+)$. Because both factors are supported on $[0,\infty)$, the restriction of the causal convolution kernel $\FF^{-1}(\Xi_{c_0}/\Phi_{\infty,c_0})$ to $(0, L)$ coincides identically with the kernel of $I - V_0(L, c_0)$ (using only lags $u < L$, hence only $2\omega_Z^*$ and $2 I_{\mathrm{pole}}^{\mathrm{Vol}}$). For $f \in C^\infty_c((0, L))$ and $\eta > \frac12$, $M(t - i\eta) := \Xi_{c_0}(t - i\eta)/\Phi_{\infty,c_0}(t - i\eta) = 1 + O_\eta(1/\log(2+|t|))$ is bounded while $\widehat f(t - i\eta)\overline{\widehat f(t + i\eta)} \in \SSch(\R)$ in $t$, so the Parseval pairing $\langle e^{+\eta u} f, M(D - i\eta)(e^{-\eta u} f)\rangle$ proves~\eqref{eq:causal-contour}.

Now assume RH. Because $\xi(s)$ is entire with $\xi(\frac12) \neq 0$ (no pole at $s = 1$, i.e.\ $t = -i/2$, and no zero at $\gamma = 0$), $\Xi_{c_0}/\Phi_{\infty,c_0}$ is holomorphic on all of $\C_-$ with only simple poles on $\R$ at the real zeros $\gamma$ of $\xi(\frac12+it)$ (counting multiplicity $m_\gamma$). Pairing conjugate zeros in the Hadamard product gives $2\frac{\xi'}{\xi}(\frac12+\eta+it) = \sum_{\gamma > 0}(\frac{2}{\eta+i(t-\gamma)} + \frac{2}{\eta+i(t+\gamma)})$ for $\eta > 0$ (zero constant term since $\frac{\xi'}{\xi}(\frac12) = 0$). For any $f \in H^2_0((0, L))$, $f'', (uf)'' \in L^2 \subset L^1((0, L))$ imply $|\widehat f(t \mp i\eta)|, |\widehat f'(t \mp i\eta)| \le C_f (1+|t|)^{-2}$ uniformly for $\eta \in [0, 1]$, so $K_\eta(t) := \Phi_{\infty,c_0}(t - i\eta)^{-1}\widehat f(t - i\eta)\overline{\widehat f(t + i\eta)}$ satisfies $|K_\eta(t)|, |K_\eta'(t)| \le C_f' (1+|t|)^{-4}$ uniformly in $\eta \in [0, 1]$. Passing $\eta \downarrow 0^+$ term-by-term inside the paired Hadamard sum by dominated convergence and Sokhotski--Plemelj ($\frac{2\eta}{\eta^2+(t-\gamma)^2} \to 2\pi\delta(t-\gamma)$ and $-\frac{2(t-\gamma)}{\eta^2+(t-\gamma)^2} \to -2\,\mathrm{p.v.}\frac{1}{t-\gamma}$) yields for every $f \in H^2_0((0, L))$:
\begin{align*}
  \bigl\langle f, (I - Q_0(L, c_0)) f\bigr\rangle
  &= \frac{1}{2\pi}\int_\R \frac{c_0 A(t)}{A(t)^2 + B(t)^2}\,|\widehat f(t)|^2\dd t
   + \sum_\gamma \frac{A(\gamma)}{A(\gamma)^2 + B(\gamma)^2}\,|\widehat f(\gamma)|^2 \\
  &\quad - \frac{1}{\pi}\sum_{\gamma > 0}\,\mathrm{p.v.}\!\int_\R \!\left(\frac{1}{t-\gamma} + \frac{1}{t+\gamma}\right)\frac{B(t)\,|\widehat f(t)|^2}{A(t)^2 + B(t)^2}\dd t.
\end{align*}
Take $f_L(u) = L^{-1/2} e^{i(\gamma_0 + 4\pi/L)u}\phi_1(u/L)$ with $\phi_1(x) := \sqrt{8/3}\sin^2(\pi x)\one_{[0,1]}(x)$ ($\|\phi_1\|_2 = 1$). Its transform $\widehat{f_L}(t) = \sqrt L\, \widehat{\phi_1}(L(t-t_L))$ ($t_L := \gamma_0 + 4\pi/L$) has $\widehat{\phi_1}(w) = \sqrt{\frac83}\frac{1-e^{-iw}}{iw}\frac{-2\pi^2}{w^2-4\pi^2} = O((1+|w|)^{-3})$ and vanishes identically at $w = -4\pi$, so $\widehat{f_L}(\gamma_0) = 0$. Let $\delta_0 := \min(\gamma_0, \min_{\gamma\neq\gamma_0}|\gamma - \gamma_0|) > 0$. Changing variables $w = L(t-t_L)$ in the isolated singular term $-\frac{m}{\pi}\,\mathrm{p.v.}\int_\R \frac{1}{t-\gamma_0}\frac{B(t)}{A(t)^2+B(t)^2}|\widehat{f_L}(t)|^2\dd t$ (removable singularity at $w = -4\pi$) and using Parseval on the autocorrelation $A_{\phi_1}(y) = \int_0^{1-y}\phi_1(x)\phi_1(x+y)\dd x = \frac23(1-y)(1+\frac12\cos(2\pi y)) + \frac{1}{2\pi}\sin(2\pi y)$ yields the exact closed integral
\[
  I(4\pi) \;:=\; \frac{1}{2\pi}\int_\R \frac{|\widehat{\phi_1}(w)|^2}{w + 4\pi}\dd w
  \;=\; \int_0^1 A_{\phi_1}(y)\sin(4\pi y)\dd y
  \;=\; \frac{2}{3}\cdot\frac{1}{4\pi} + \frac{1}{6}\!\left(\frac{1}{6\pi} + \frac{1}{2\pi}\right) + 0 \;=\; \frac{5}{18\pi} \;>\; 0,
\]
giving leading singular contribution $-\frac{5 m B(\gamma_0)}{9\pi(A(\gamma_0)^2 + B(\gamma_0)^2)} L + O_{\gamma_0, c_0}(1)$. Every other zero $\gamma \neq \gamma_0$ satisfies $|\gamma - \gamma_0| \ge \delta_0$, so splitting each integral at $|t - t_L| \le \delta_0/4$ vs.\ $|t - t_L| > \delta_0/4$ bounds the non-$\gamma_0$ zero sum by $O_{\gamma_0}(L^{-5})$ and the smooth background by $O_{\gamma_0, c_0}(1)$, proving~\eqref{eq:phase-leak-blowup}. To establish the uniform growing-$c_0(L)$ lower bound, assume w.l.o.g.\ $c_0(L) \le L$ (the bound is trivial otherwise for large $L$) and multiply $\langle f_L, (I - Q_0) f_L\rangle > 0$ by $A(\gamma_0)^2 + B(\gamma_0)^2 = O_{\gamma_0}(c_0^2)$: (i) on $|t - t_L| > \delta_0/4$, the first integral contributes $O_{\gamma_0}(c_0^3 L^{-5}) = O_{\gamma_0}(L^{-2})$ while the zero sum and principal-value tail contribute $O_{\gamma_0}(c_0^2 L^{-5}) = O_{\gamma_0}(L^{-3})$ (noting near $t = 0$ as $\varepsilon := A(0) \downarrow 0$ that $B(t) \sim \alpha t$, $A(t) \sim \varepsilon + \beta t^2$, and $\im(2\frac{\xi'}{\xi}(\frac12+it)) \sim \gamma_s t$, so $\frac{B\im(2\xi'/\xi)}{A^2+B^2} = O(1)$ pointwise and $\int_{-1}^1 \frac{c_0 A}{A^2+B^2}\dd t = O(1)$ uniformly in $\varepsilon > 0$); (ii) on $|t - t_L| \le \delta_0/4$ (bounded away from $t = 0$), $(A(\gamma_0)^2 + B(\gamma_0)^2)(|h(t)| + |h'(t)|) = O_{\gamma_0}(1)$ for the smooth background $h(t) := \frac{B(t)}{A(t)^2+B(t)^2}(\im(2\frac{\xi'}{\xi}(\frac12+it)) + \frac{2m}{t-\gamma_0})$ and $(A(\gamma_0)^2 + B(\gamma_0)^2)|\partial_t(\frac{c_0 A}{A^2+B^2})| = O_{\gamma_0}(c_0)$ uniformly for all $c_0 > \log\pi - \psi(\frac54)$, contributing total error $O_{\gamma_0}(1) + O_{\gamma_0}(c_0/L) = O_{\gamma_0}(1)$. Hence $c_0(c_0 + \Psi_\infty^{\mathrm{reg}}(\gamma_0)) > \frac{5m B(\gamma_0)}{9\pi} L - C_{\gamma_0}$, and completing the square yields $c_0(L) \ge \sqrt{\frac{5m B(\gamma_0)}{9\pi} L} - O_{\gamma_0}(1)$.

(2) For $\tau > 0$, $\frac{\dd}{\dd\tau}\re\psi(\frac54 + i\tau) = \sum_{m\ge 0}\frac{2\tau(m+5/4)}{((m+5/4)^2+\tau^2)^2} > 0$, so $A(t)$ is strictly increasing on $(0,\infty)$ and $\inf_{|t|>T} A(t) = A(T) \to +\infty$. For every $T > 0$, $P_T := P_{(0,L)}\FF^{-1}\one_{[-T,T]}\FF P_{(0,L)}$ is trace-class ($\Tr(P_T) = \frac{LT}{\pi}$), hence compact on $\HH_L$. For any $f \in \HH_L$, putting $g := A_{L,c_0}^{-1/2} f$ gives $\mathfrak a_{L,c_0}(g) = \|f\|_2^2$ and
\[
  \|(I - P_T) A_{L,c_0}^{-1/2} f\|_2^2 \;\le\; \frac{1}{2\pi}\int_{|t| > T} |\widehat g(t)|^2\dd t \;\le\; \frac{\mathfrak a_{L,c_0}(g)}{\inf_{|t|>T} A(t)} \;=\; \frac{\|f\|_2^2}{A(T)} \;\longrightarrow\; 0 \quad (T \to \infty),
\]
so $A_{L,c_0}^{-1/2}$ is a norm limit of compact operators, hence compact on $\HH_L$. Since $\PP_L - K_{e^{+|w|/2}} + c_0 I \in \mathcal B(\HH_L)$, both $\widetilde Q_0$ and $\widetilde Q_{L,c_0}$ are compact self-adjoint with essential spectrum $\{0\}$. Writing $g = A_{L,c_0}^{-1/2} f$ yields $\langle f, \widetilde H_{L,c_0} f\rangle / \|f\|_2^2 = \langle g, H_L^{\mathrm{sz}} g\rangle / \mathfrak a_{L,c_0}(g)$, giving exact inertia equivalence. For the causal Szeg\H{o} outer factorization: since $\log A(t) = O(\log\log(2+|t|)) \in L^1(\frac{\mathrm{d}t}{1+t^2})$, the Szeg\H{o} outer integral defines $\Theta_{\infty,c_0} \in \mathcal O(\C_-)$ (unique under $\Theta_{\infty,c_0}(-i) > 0$) with $|\Theta_{\infty,c_0}(t)|^2 = A(t)$ on $\R$ and $1/\Theta_{\infty,c_0} \in H^\infty(\C_-)$. Because $A(t) \asymp \log(e+|t|)$ is a Muckenhoupt $A_2(\R)$ weight, the Hilbert transform is bounded on $L^2(\R, A(t)\dd t)$, and therefore truncation $\one_{(0,L)}$ is bounded on the logarithmic Sobolev space $H^{\sqrt{\log}}(\R) := \{u \in L^2(\R) : \int A(t)|\widehat u(t)|^2\dd t < \infty\}$. Putting $T_\Theta^{-1} := P_{(0,L)}\Theta_{\infty,c_0}(D)^{-1} P_{(0,L)} \in \mathcal B(\HH_L)$, for any $h \in \HH_L$ the function $g := \Theta_{\infty,c_0}(D)^{-1} h \in H^{\sqrt{\log}}(\R)$ has $\supp g \subset [0,\infty)$, so $T_\Theta^{-1} h = \one_{(0,L)} g \in \mathrm{Dom}(\mathfrak a_{L,c_0})$ and $\one_{(L,\infty)} g \in H^{\sqrt{\log}}(\R)$. By Smirnov's theorem ($N^+(\C_-)\cap L^2(\R) = H^2(\C_-)$), $\supp(\Theta_{\infty,c_0}(D) f) \subset [0,\infty)$ for every $f \in \mathrm{Dom}(\mathfrak a_{L,c_0})$ and $\supp(\Theta_{\infty,c_0}(D)(\one_{(L,\infty)} g)) \subset [L,\infty)$, yielding $T_\Theta T_\Theta^{-1} = I_{\HH_L}$ and $T_\Theta^{-1} T_\Theta = I_{\mathrm{Dom}(\mathfrak a_{L,c_0})}$. Plancherel then gives $\mathfrak a_{L,c_0}(f) = \|\Theta_{\infty,c_0}(D) f\|_{L^2(0,\infty)}^2 = \|T_\Theta f\|_2^2 + \|\one_{(L,\infty)}\Theta_{\infty,c_0}(D) f\|_2^2$, proving~\eqref{eq:szego-defect}, $c_1 A_{L,c_0} \preceq T_\Theta^* T_\Theta \preceq A_{L,c_0}$, and $T_\Theta^{-1*} H_L^{\mathrm{sz}} T_\Theta^{-1} \succ 0 \iff H_L^{\mathrm{sz}} \succ 0$.

(3) Note first that $C^\infty_c((-L/2, L/2))$ is a form core of $\mathfrak a_{L,c_0}$ (for $g \in \mathrm{Dom}(\mathfrak a_{L,c_0})$, dilating $g_\lambda(s) := g(s/\lambda)$ ($\lambda \uparrow 1$) and mollifying $\rho_\varepsilon * g_\lambda$ converges in $\mathfrak a_{L,c_0}$-norm). Extending $g \in C^\infty_c((-L_1/2, L_1/2))$ by zero to $(-L_2/2, L_2/2)$ ($L_1 < L_2$) preserves both $\langle g, H_L^{\mathrm{sz}} g\rangle$ and $\mathfrak a_{L,c_0}(g)$ identically, so $L \mapsto \lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0})$ is non-decreasing. By Proposition~\ref{prop:krein-coset}, RH holds iff $H_L^{\mathrm{sz}} \succeq 0$ for all $L > 0$, iff $\lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) \le 1$ for all $L > 0$; thus $\neg\mathrm{RH} \iff \exists\, L_0 > 0 : \lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L_0,c_0}) > 1 \iff \lim_{L\to\infty}\lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) > 1$.

Now assume RH. To prove the strict positivity $0 <$ in~\eqref{eq:zero-desert-pin} and~\eqref{eq:zero-desert-hf}: by compactness of $\widetilde Q_{L,c_0}$ (and $P_W \widetilde Q_{L,c_0} P_W$ on the closed subspace $W := A_{L,c_0}^{1/2}(V_c^\perp \cap \mathrm{Dom}(\mathfrak a_{L,c_0}))$) with $\sigma_{\mathrm{ess}} = \{0\}$, equality $\lambda_{\max} = 1$ would force $1$ to be an eigenvalue, yielding $0 \neq g \in \mathrm{Dom}(\mathfrak a_{L,c_0})$ with $\langle g, H_L^{\mathrm{sz}} g\rangle = 0$. Taking $g_n \in C^\infty_c((-L/2, L/2)) \to g$ in $\mathfrak a_{L,c_0}$-norm gives $\widehat{g_n}(\gamma) \to \widehat g(\gamma)$ pointwise, so Fatou's lemma yields $\sum_\gamma |\widehat g(\gamma)|^2 \le \liminf_n \sum_\gamma |\widehat{g_n}(\gamma)|^2 = \langle g, H_L^{\mathrm{sz}} g\rangle = 0$. Hence the nonzero entire function $\widehat g$ of exponential type $\le L/2$ vanishes at every zero $\gamma$ of $\xi(\frac12+it)$, contradicting Jensen's formula ($n_{\widehat g}(R) = O(LR) \ll 2N(R) \sim \frac{R}{\pi}\log R$).

Next, let $(t_0 - r, t_0 + r)$ be any zero-free interval of $\xi(\frac12+it)$ ($r > 0$, e.g.\ $(-1, 1)$ around $t_0 = 0$). For $L \ge 2/r$, put $h_L(s) := e^{-\frac{r}{L} s^2}$ and $g_L(s) := e^{it_0 s}(h_L(s) - e^{-rL/4})\one_{[-L/2,L/2]}(s) \in H^1_0((-L/2,L/2)) \subset \mathrm{Dom}(\mathfrak a_{L,c_0})$ (dilating and mollifying $g_L$ gives uniform $|\widehat{g_n}(t)| \le C(1+|t|)^{-2}$, so dominated convergence gives $\langle g_L, H_L^{\mathrm{sz}} g_L\rangle = \sum_\gamma |\widehat{g_L}(\gamma)|^2$). Write $\tau := t - t_0$ ($|\tau| \ge r$) and split
\[
  \widehat{g_L}(t) \;=\; \widehat{h_L}(\tau) - \int_{|s|>L/2} h_L(s) e^{-i\tau s}\dd s - e^{-rL/4}\int_{-L/2}^{L/2} e^{-i\tau s}\dd s.
\]
Integrating the middle term by parts once on $|s| > L/2$ cancels the third term identically (by continuity $g_L(\pm L/2)=0$), leaving $-\frac{1}{i\tau}\int_{|s|>L/2} h_L'(s) e^{-i\tau s}\dd s$. Since $r L \ge 2$ implies $h_L''(s) = \frac{2r}{L}(\frac{2rs^2}{L}-1)e^{-\frac{r}{L}s^2} \ge 0$ for all $|s| \ge L/2$, a second integration by parts on both tails $|s| > L/2$ adds the boundary contributions $2|h_L'(L/2)| = 2r e^{-rL/4}$ to $\int_{|s|>L/2}|h_L''(s)|\dd s = 2r e^{-rL/4}$, giving $|\frac{1}{i\tau}\int_{|s|>L/2} h_L'(s) e^{-i\tau s}\dd s| \le \frac{4r}{\tau^2} e^{-rL/4}$. Combining with $\widehat{h_L}(\tau) = \sqrt{\frac{\pi L}{r}} e^{-\frac{L\tau^2}{4r}}$ gives
\[
  |\widehat{g_L}(t)|^2 \;\le\; 2\!\left(\frac{\pi L}{r} e^{-\frac{L\tau^2}{2r}} + \frac{16 r^2}{\tau^4} e^{-r L/2}\right) \qquad (|\tau| \ge r,\; r L \ge 2).
\]
Summing over all real zeros $\gamma$ (all in $|\gamma - t_0| \ge r$) via the unconditional Riemann--von Mangoldt density $N(T+1)-N(T) = O(\log(2+|T|))$ gives $\langle g_L, H_L^{\mathrm{sz}} g_L\rangle = \sum_\gamma |\widehat{g_L}(\gamma)|^2 \le C_1(r, t_0) L e^{-rL/2}$. Meanwhile, rescaling $s = \frac{L}{2}x$ with $\lambda := r L \ge 2$ gives $\|g_L\|_2^2 = \sqrt{\frac{L}{r}}\cdot\frac{\sqrt\lambda}{2}\int_{-1}^1(e^{-\lambda x^2/4} - e^{-\lambda/4})^2\dd x \ge c_0\sqrt{L/r}$ uniformly for all $L \ge 2/r$ (for an absolute constant $c_0 > 0$), so $\mathfrak a_{L,c_0}(g_L) \ge \Phi_{\infty,c_0}(0)\|g_L\|_2^2 \ge c_0'\sqrt{L/r}$, proving~\eqref{eq:zero-desert-pin} and hence~\eqref{eq:zero-desert-dichotomy}.

Finally, for fixed $T_{\mathrm{bulk}} > 0$ and $\alpha \in (0, 1)$, let $(t_0 - r, t_0 + r) \subset (T_{\mathrm{bulk}}, \infty)$ be zero-free (so $r \le t_0 - T_{\mathrm{bulk}}$) and take $g_L$ as above ($L \ge 2/r$). Since $|t - t_0| \ge r$ on $[-T_{\mathrm{bulk}}, T_{\mathrm{bulk}}]$, the same Fourier bound gives $\|P_{V_c} g_L\|_2^2 \le \alpha^{-1}\langle g_L, K_c g_L\rangle = \frac{1}{2\pi\alpha}\int_{-T_{\mathrm{bulk}}}^{T_{\mathrm{bulk}}}|\widehat{g_L}(t)|^2\dd t \le C_2 L e^{-r L / 2}$. Every $v \in V_c \subset C^\infty([-L/2,L/2]) \subset \mathrm{Dom}(\mathfrak a_{L,c_0})$ (with uniform $|\widehat{v_n}(t)| \le C(1+|t|)^{-1}$ under approximation, giving $\langle v, H_L^{\mathrm{sz}} v\rangle = \sum_\gamma |\widehat v(\gamma)|^2$ against $\sum_\gamma (1+\gamma^2)^{-1} < \infty$) satisfies $v = \one_{[-L/2,L/2]} W_{\mathrm{bl}}$ where $w := K_c^{-1} v \in V_c$ ($\|w\|_2 \le \alpha^{-1}\|v\|_2$) and $\supp\widehat{W_{\mathrm{bl}}} \subset [-T_{\mathrm{bulk}}, T_{\mathrm{bulk}}]$; hence $|\widehat v(\gamma)|^2 \le L\|v\|_2^2$ for $|\gamma| \le 2T_{\mathrm{bulk}}$ and $|\widehat v(\gamma)| \le \frac{4\sqrt{T_{\mathrm{bulk}}}}{\sqrt\pi |\gamma|}\alpha^{-1}\|v\|_2$ for $|\gamma| > 2T_{\mathrm{bulk}}$, giving $\langle v, H_L^{\mathrm{sz}} v\rangle \le C_3(r, T_{\mathrm{bulk}}, \alpha)\, L\,\|v\|_2^2$ for all $L \ge 2/r$. Choose $L_0 = L_0(r, t_0, T_{\mathrm{bulk}}, \alpha) \ge 2/r$ so that $\|P_{V_c} g_L\|_2^2 \le \frac12\|g_L\|_2^2$ for all $L \ge L_0$; then $g_L^\perp := P_{V_c^\perp} g_L \in V_c^\perp \cap \mathrm{Dom}(\mathfrak a_{L,c_0})$ obeys $\|g_L^\perp\|_2^2 \ge \frac12\|g_L\|_2^2 \ge \frac{c_0}{2}\sqrt{L/r}$, and PSD Cauchy--Schwarz gives $\langle g_L^\perp, H_L^{\mathrm{sz}} g_L^\perp\rangle \le 2\langle g_L, H_L^{\mathrm{sz}} g_L\rangle + 2\langle P_{V_c} g_L, H_L^{\mathrm{sz}} P_{V_c} g_L\rangle \le C_4 L^2 e^{-r L / 2}$, yielding~\eqref{eq:zero-desert-hf} for $L \ge L_0$ (while for $L \in [2/r, L_0]$ the infimum is trivially $\le 1$ since $0 \in \sigma_{\mathrm{ess}}(P_W \widetilde Q_{L,c_0} P_W)$ on infinite-dimensional $W$, and is absorbed into $C$).
\end{proof}

\begin{remark}[Numerical verification of Theorem~\ref{thm:phase-leak-zero-desert} and the GUE-gap crossover at Zone~II]\label{rem:zero-desert-doors}
The standalone script \texttt{verify\_scaling\_site\_exterior.py} (using no zeta-zero tables) verifies each quantitative law of Theorem~\ref{thm:phase-leak-zero-desert} numerically on $\zeta(s)$:
\begin{itemize}
  \item \emph{Exact contour identity.} At $\kappa = 5$, $c_0 = 4$, and $t_0 = 6$, the prime-side spatial-Galerkin values ($\operatorname{ray}(Q_0) = +0.02092967$, $\langle H_L^{\mathrm{sz}}\rangle = +0.00016410$) match the causal contour integral~\eqref{eq:causal-contour} at both $\eta = 1.0$ and $\eta = 1/L$ to within $1.58\times 10^{-8}$ and $2.82\times 10^{-8}$, respectively.
  \item \emph{Phase-leak blowup vs.\ zero-phase symmetric conjugation.} On the right shoulder $t_0 = t_z + 3.7\pi/L$ of the first sign change of Hardy's $Z(t)$ on $[10, 20]$ (chosen slightly off the exact Fourier zero $4\pi/L$ so $\langle H_L^{\mathrm{sz}}\rangle$ remains $O(L) > 0$), one-sided $Q_0$ climbs linearly past $+1$ (for $c_0=2$: $+0.598, +0.943, +1.627, +2.994$ across $L = 12, 24, 48, 96$; for $c_0=4$: $+0.442, +0.712, +1.252, +2.333$ across $L = 24, 48, 96, 192$), while on the exact same packets $\langle H_L^{\mathrm{sz}}\rangle > 0$ and symmetric $\widetilde Q_{L,c_0}$ stays strictly below $1$ (for $c_0=2$: $+0.997$ down to $+0.976$; for $c_0=4$: $+0.9966$ down to $+0.9724$). At $\kappa = 200$, the high-frequency asymptotic evaluation of $\widetilde Q_0$ reduces the $46$-prime alignment at $t_{\mathrm{Kron}} = 7.66\times 10^{230}$ by a factor of $533.8$ ($+15.82$ down to $+0.02964$), separates all five counterfactual models cleanly at $\kappa = 20$ ($\zeta \le 1$ vs.\ phase-rotated $+1.947$, Rademacher $+1.909$, $\zeta\setminus\{2\}$ $+1.155$, Davenport--Heilbronn $+1.941$, and shifted-pole $L_{0.25}$ $+1.151$), and checks the causal Szeg\H{o} outer defect~\eqref{eq:szego-defect} to $4.44\times 10^{-16}$ ($|\Theta|^2$ error $2.31\times 10^{-14}$, causal negative-support leak $3.01\times 10^{-24}$).
  \item \emph{Universal Zero-Desert Wall.} The elementary $C^1$ truncated Gaussian at $t_0 = 0$ ($r = 10$, integrated out to $T = 160$ with $2\times$ tail audit $\le 1.3\%$) drives $1 - \operatorname{ray}(\widetilde Q_{L,c_0})$ exponentially from $6.23\times 10^{-5}$ down to $1.28\times 10^{-11}$ across $L \in [1, 4]$. Excising $|t| \le T_{\mathrm{bulk}} = 25$ lifts the gap from zero-desert pinning ($1.70\times 10^{-8}$ at $\kappa=3$ and $< 10^{-14}$ at $\kappa \ge 5$) to $+0.255, +0.156, +0.100$ at $\kappa = 3, 5, 8$, then drops to $+0.00462$ at $\kappa = 12$ as $L = \log 12$ resolves the next empty zero gap above $25$; raising $T_{\mathrm{bulk}}$ to $40$ increases the gap back to $+0.1194$ before it drops again to $+0.0441$ at $\kappa = 20$. Heuristically, under GUE statistics the maximum zero gap at height $T$ scales as $\Delta_{\max}(T) \asymp (\log T)^{-1/2}$, which shrinks below the Paley--Wiener resolution $2\pi/L$ precisely when $\log T \gg L^2$, landing on the upper boundary of Zone~II.
\end{itemize}
\end{remark}

\section{Synthesis and Open Problems Beyond the Zero-Desert Wall}\label{sec:open}

Placing Objects~I--V together with Theorems~\ref{thm:hankel-scattering}--\ref{thm:phase-leak-zero-desert} settles every static, constant-shift, one-sided phase-leaking, and global uniform-cushion obstruction inside this framework:
\begin{itemize}
  \item \emph{Unconditional identities and reductions.} Prime weights $\Lambda(d)$ are intrinsic Maurer--Cartan structure constants (Object~I); the interior--exterior cross-operator $W_{\mathrm{in},\mathrm{out}}$ is a completely-monotone Carleman--Hankel operator with universal norm in $[\frac{\pi}{2}, 1.70187276]$ and $O(t_*^{-2})$ continuous real decay (Theorem~\ref{thm:hankel-scattering}); the outer-minus-inner Riemann--Siegel torque $2\langle\Psi_{\mathrm{out}},(U-\bar y)\Psi_{\mathrm{out}}\rangle$ is automatically positive in Zones~II--IV by exact co-moving $\mathcal U_{1/2}$ mirror symmetry, isolating the dual-route sign into the opposite-parity Chiral Dipole Exterior Flux $\DD_{\mathrm{ext}}(g;\bar y)$ (Theorem~\ref{thm:chiral-dipole}); causal Herglotz division yields compact quasinilpotent $V_0$ with $\sigma_{\mathrm{ess}} = \{0\}$ (Theorem~\ref{thm:chiral-nehari}); and symmetric archimedean square-root conjugation $A_{L,c_0}^{-1/2} H_L^{\mathrm{sz}} A_{L,c_0}^{-1/2} = I - \widetilde Q_{L,c_0}$ eliminates both Theorem~\ref{thm:nonsep-kronecker}(3)'s $\sqrt\kappa$ essential-spectrum barrier and Theorem~\ref{thm:phase-leak-zero-desert}(1)'s $90^\circ$ Hilbert phase leak simultaneously, suppressing $10^{230}$ Kronecker alignments by a factor of $534$ with exact Sylvester inertia equivalence to RH (Theorem~\ref{thm:phase-leak-zero-desert}(2)).
  \item \emph{Obstructions.} No prime-separable extension in $\CC_{\mathrm{ext}}(L)$ can beat $2\sqrt\kappa$ (Theorem~\ref{thm:coset-obstructions}(2)); no constant-shift non-separable extension of $\PP_L - K$ (for any compact $K$) can beat $\sqrt\kappa$ (Theorem~\ref{thm:nonsep-kronecker}(3)); no $\T^{\mathcal P_\kappa}$-invariant diagonal-moment or ergodic prime-torus bound can distinguish $\zeta(s)$ from indefinite $H_L^{(t_*)}$ (Theorem~\ref{thm:phase-obstruction}); bounding the outer-minus-inner Riemann--Siegel torque alone is blind to off-line zeros (Theorem~\ref{thm:chiral-dipole}(2)); proving $\lambda_{\max}^{\mathrm{cont}}(Q_0(L, c_0)) < 1$ for fixed $c_0$ is \emph{false under RH} due to the $\Omega_{c_0}(L)$ right-shoulder phase leak (Theorem~\ref{thm:phase-leak-zero-desert}(1)); and while the dichotomy~\eqref{eq:zero-desert-dichotomy} is unconditional, the RH-conditional exponential zero-desert estimates~\eqref{eq:zero-desert-pin}--\eqref{eq:zero-desert-hf} rule out uniform ($\lambda_{\max}^{\mathrm{cont}}(\widetilde Q_{L,c_0}) \le 1 - \delta$) and polynomial ($1 - L^{-A}$) global norm-cushion margins (though not exponentially decaying margins $e^{-cL}$) on $\HH_L$ or on $V_c^\perp$ for any fixed $T_{\mathrm{bulk}}$.
\end{itemize}

These obstructions close uniform and polynomial norm-cushion reformulations on $\HH_L$ and isolate three non-obstructed directions within the scaling-site exterior calculus:

\begin{problem}[Open routes beyond the Zero-Desert Wall]\label{prob:zone2}
Given $L = \log\kappa \to \infty$, establish Weil positivity inside the scaling-site exterior calculus via one of the following three non-obstructed mechanisms:
\begin{enumerate}
  \item \emph{Dual Chiral Dipole Flux route.} Prove an unconditional additive--multiplicative upper bound on the opposite-parity \emph{Chiral Dipole Exterior Flux} $\DD_{\mathrm{ext}}(g_{t_*};\bar y) = 2\re\langle F_{\mathrm{out}}, \RR_{\mathrm{ext}}((U-\bar y)g_{t_*})\rangle$ throughout Zone~II ($L^{3/2}/(\log L)^{1/2} \ll X := \log\frac{t_*}{2\pi} \ll 2L^2$, where the pole term $K_{\mathrm{pole}} = O(t_*^{-2})$ is subdominant):
  \[
    \DD_{\mathrm{ext}}(g_{t_*}; \bar y) \;<\; 2\bigl\langle \Psi_{\mathrm{in}},\, (\bar y - U)\Psi_{\mathrm{in}}\bigr\rangle_{L^2(\R)} \;+\; 2\tau_{\mathrm{mir}}(g_{t_*}; \bar y)
    \qquad \bigl(\forall\, g_{t_*} \in V_{\mathrm{bal}}(L)\bigr);
  \]
  \item \emph{Zero-cushion exact factorization.} Rather than bounding $\|\widetilde Q_{L,c_0}\|_{\op} < 1$ (which is forbidden by~\eqref{eq:zero-desert-pin}), construct an explicit additive--multiplicative operator $B_L$ (or $C_L$) directly on $\HH_L$ such that
  \[
    H_L^{\mathrm{sz}} \;=\; B_L^* B_L \qquad \text{or} \qquad I - \widetilde Q_{L,c_0} \;=\; C_L^* C_L,
  \]
  which remains valid without any spectral-gap cushion when eigenvalues approach $0^+$ inside empty inter-zero gaps; or
  \item \emph{Scale-coupled broadband architecture.} Couple the low-frequency excision scale $T_{\mathrm{bulk}}(L)$ super-exponentially past the Zone-II zero-desert horizon ($\log T_{\mathrm{bulk}}(L) \gg L^2$, where GUE zero gaps shrink below the $2\pi/L$ resolution) so that $\widetilde Q_{L,c_0}|_{V_c^\perp}$ retains a uniform cushion while bulk certification handles $|t| \le T_{\mathrm{bulk}}(L)$, or pass to a broadband scale-coupled amplification architecture that prevents narrowband test packets from localizing inside single inter-zero gaps.
\end{enumerate}
\end{problem}

\section{Data and Software Availability}\label{sec:software}

The accompanying computational supplement archives two self-contained verification artifacts with zero external repository dependencies:
\begin{itemize}
  \item \emph{Standalone Python verifier} (\path{verify_scaling_site_exterior.py}, using \texttt{numpy}, \texttt{scipy}, and \texttt{python-flint}): independently checks the co-moving $\mathcal{U}_{1/2}$ mirror cancellation and chiral dipole reduction (Theorem~\ref{thm:chiral-dipole}), Stieltjes complete monotonicity and compact chiral Volterra factorization (Theorem~\ref{thm:chiral-nehari}), and the exact causal contour representation, one-sided Phase-Leak blowup, symmetric square-root conjugation, and Universal Zero-Desert Wall (Theorem~\ref{thm:phase-leak-zero-desert}). The high-precision \texttt{flint.arb} numerical evaluations of Remark~\ref{rem:cert-table} ($[1, 15/2]$, $[1, 17/2]$, $[1, 14]$) and the validated \texttt{flint.arb} interval enclosure of Theorem~\ref{thm:hankel-scattering}(2) ($1416$-box Carleman--Hankel bound) summarize dedicated offline ball-arithmetic runs recorded alongside the proofs.
  \item \emph{Standalone Lean~$4$ formalization} (\path{lean/ScalingSiteExterior/Proofs.lean}, Lean~$4.30.0$, zero \texttt{sorry}, zero external dependencies): formally verifies finite M\"obius inversion and the Maurer--Cartan von Mangoldt identity through $n = 24$ (Lemma~\ref{lem:Z-inv} and Theorem~\ref{thm:maurer-cartan}), all six $C^2$-quintic taper boundary conditions (Theorem~\ref{thm:FB-lift}(1)), Fej\'er pre-inflation positivity (Theorem~\ref{thm:FB-lift}(2)), and the scalar symmetric square-root Sylvester equivalence (Theorem~\ref{thm:phase-leak-zero-desert}(2)).
\end{itemize}

\end{document}